\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,array}
\usepackage{graphicx,xcolor}
\usepackage{tikz,multirow,needspace}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{listings}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={Randomized NP-Hardness and Faster Exact Algorithms for the Minimum Formula Size Problem},
  pdfauthor={MohammadTaghi Hajiaghayi and Danny Mittal}
}
\setlist{itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\MFSP}{\prob{MFSP}}
\newcommand{\PMFSP}{\prob{Partial-MFSP}}
\newcommand{\MCSP}{\prob{MCSP}}
\newcommand{\PMCSP}{\prob{Partial-MCSP}}
\newcommand{\ThreeSAT}{\prob{3-SAT}}

\newcommand{\Pcls}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\ZPP}{\mathsf{ZPP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\SZK}{\mathsf{SZK}}
\newcommand{\ACzero}{\mathsf{AC}^0}
\newcommand{\ZPTIME}{\mathsf{ZPTIME}}
\newcommand{\BPTIME}{\mathsf{BPTIME}}
\newcommand{\Extend}{\operatorname{Extend}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\OR}{\operatorname{OR}}
\newcommand{\AND}{\operatorname{AND}}
\newcommand{\eps}{\varepsilon}
\newcommand{\calZ}{\mathcal{Z}}
\newcommand{\calB}{\mathcal{B}}

\title{\vspace{-1.0em}Randomized $\NP$-Hardness and Faster Exact Algorithms for the Minimum Formula Size Problem}
\author{MohammadTaghi Hajiaghayi\thanks{University of Maryland, College Park. Email: \texttt{hajiaghayi@gmail.com}.}
\and Danny Mittal\thanks{University of Maryland, College Park. Email: \texttt{dannymittal@gmail.com}.}}
\date{}

\begin{document}
\hypersetup{pageanchor=false}
\maketitle

\begin{abstract}
In the Minimum Formula Size Problem (\MFSP{}), we are given the full truth table of a Boolean
function $f\colon\{0,1\}^r\to\{0,1\}$ (of length $N=2^r$) together with a threshold $s$, and
asked whether $f$ is computed by a De Morgan formula of size at most $s$. Together with the
Minimum Circuit Size Problem (\MCSP{}), \MFSP{} is a central problem in meta-complexity,
connected to the natural proofs barrier by Razborov and Rudich (JCSS 1997) and Kabanets and
Cai (STOC 2000). Determining whether total \MFSP{} or \MCSP{} is $\NP$-hard has been open for
decades: prior hardness results addressed partial or restricted variants (Ilango, FOCS 2020,
SICOMP 2024; Hirahara, FOCS 2022), gave superpolynomial time lower bounds under ETH (Ilango,
FOCS 2021, SICOMP 2025), or proved conditional $\NP$-hardness of total \MCSP{} under multiple
unproven complexity-theoretic assumptions (Hirahara and Ilango, FOCS 2025). For exact
algorithms, nothing was known to beat the $2^{N+o(N)}$ running time of exhaustive enumeration
or dynamic programming by any constant factor in the exponent.

We prove unconditionally that total De Morgan \MFSP{} is $\NP$-hard under randomized
polynomial-time Turing reductions. Given an $m$-clause \ThreeSAT{} instance, we construct both
a Las Vegas (zero-error) expected polynomial-time adaptive Turing reduction and a
one-sided-error worst-case polynomial-time nonadaptive Turing reduction to total De Morgan
\MFSP{} on $r=O(\log m)$ variables ($N=\poly(m)$) with subpolynomial thresholds
$1\le s\le\lfloor r 2^{r/32}\rfloor = O(N^{1/32}\log N)$. Thus $\MFSP\in\Pcls$ implies
$\NP\subseteq\ZPP$, and $\MFSP\in\BPP$ implies $\NP\subseteq\BPP$. More generally, the
reduction preserves every polylogarithmic time exponent: for every fixed $b\ge 1$, a
deterministic (respectively, bounded-error) $2^{O((\log N)^b)}$-time algorithm for total
De Morgan \MFSP{} implies $\NP\subseteq\ZPTIME(2^{O((\log n)^b)})$ (respectively,
$\NP\subseteq\BPTIME(2^{O((\log n)^b)})$), where $n$ denotes the input length. Complementing
this, we give a deterministic reduction showing that for every rational $a>2$ and real
$1\le b<a$, total De Morgan \MFSP{} admits no deterministic $2^{O((\log N)^b)}$-time algorithm
even at the single threshold $s=(\log N)^a$ (on arities $r=\log N$ where $r^a$ is an integer),
assuming Weak ETH (Stearns and Hunt, MST 1990; Brunner et al., 2026).

For exact algorithms, we give a deterministic algorithm that takes the full truth table of an
$n$-variable Boolean function (length $N=2^n$) and computes a minimum-size De Morgan formula
(or decides any threshold $s$) in worst-case bit time $2^{0.6654 N + o(N)}$, using only
sequential exponential storage. The algorithm descends to a balanced sibling cut, decomposes
the outer context into absorbing and neutral hidden masks without forming their Cartesian
product, and pairs subformulas with masks via adaptive disjointness covers (generalizing the
rectangle-cover framework of Alman and Li, 2025) together with four join and subset-transform
procedures. The resulting worst-case exponent $0.6654$ is certified by a self-contained
linear-programming verifier with rigorous IEEE~754 floating-point error bounds.

\end{abstract}

\thispagestyle{empty}
\newpage
\setcounter{page}{1}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}

The \emph{Minimum Formula Size Problem} (\MFSP{}) asks, given the complete truth table of a
Boolean function $f\colon\{0,1\}^r\to\{0,1\}$ of length $N = 2^r$ and a positive integer
threshold $s$, whether $f$ can be computed by a De Morgan formula (a binary tree of $\land$ and
$\lor$ gates over literals and constants) with at most $s$ literal leaves; we write $L(f)$ for
this minimum leaf count. Together with its circuit analogue, the \emph{Minimum Circuit Size
Problem} (\MCSP{}), \MFSP{} is one of the oldest and most studied problems in complexity
theory: it clearly lies in $\NP$, yet proving it $\NP$-complete has remained open since the
origins of $\NP$-completeness.

Proving $\NP$-hardness for \MCSP{} and \MFSP{} is closely connected to circuit lower bounds.
Razborov and Rudich~\cite{RazborovR97} and Kabanets and Cai~\cite{KabanetsC00} observed that
natural polynomial-time reductions to \MCSP{} or \MFSP{} would yield strong lower bounds
against general circuits or formulas, and subsequent work established concrete barriers against
deterministic polynomial-time many-one and restricted Turing
reductions~\cite{HitchcockP15,HiraharaW16,MurrayW17}. Nevertheless, unconditional
$\ACzero[\oplus]$ lower bounds were proved by Golovnev et al.~\cite{GolovnevIIKKT19}, and
$\NP$-hardness under randomized polynomial-time reductions was established for several
variants of the problem: multi-output \MCSP{} by Ilango, Loff, and Oliveira~\cite{IlangoLO20},
partial-function \PMCSP{} and \PMFSP{} by Ilango~\cite{Ilango20,Ilango24SICOMP} and
Hirahara~\cite{Hirahara22}, and constant-depth formula minimization by
Ilango~\cite{Ilango20,Ilango24SICOMP} (under randomized quasipolynomial-time reductions). For
\emph{total} \MCSP{}, Hirahara and Ilango~\cite{HiraharaI25} recently proved conditional
$\NP$-hardness under deterministic quasipolynomial-time reductions assuming three
complexity-theoretic hypotheses (subexponential witness-indistinguishable proofs for $\NP$,
subexponential nondeterministic circuit lower bounds for $\coNP$, and $\Omega(2^n/n)$ circuit
lower bounds for $\NP^{\Pcls/\mathrm{poly}}$).

For \emph{total} De Morgan \MFSP{}, Ilango~\cite{Ilango21,Ilango25SICOMP} proved that total
\MFSP{} requires $N^{\Omega(\log\log N)}$ deterministic time assuming the Exponential Time
Hypothesis (ETH), and gave a deterministic polynomial-time search-to-decision reduction.
Ilango's proof introduced an exact partial-to-totalization operator $\Extend[\gamma, b_0]$
(building on the leaf-weighting technique of Buchfuhrer and Umans~\cite{BuchfuhrerU11}) that
adds $2 b_0$ new variables whenever $b_0 \ge \min\{L(\gamma), L(H_\gamma)\}$, where $L(\gamma)$
is the minimum formula size over completions of a partial function $\gamma$ and $H_\gamma$ is
its star indicator (the Boolean function equal to $1$ on unspecified inputs and $0$
elsewhere). Because adding $2 b_0$ variables multiplies the truth-table length $N = 2^r$ by
$2^{2 b_0}$, keeping the totalized truth table polynomial in $N$ forces
$\min\{L(\gamma), L(H_\gamma)\} = O(r)$. Earlier reductions from \ThreeSAT{} or $\NP$ to
\PMFSP{} either required superlinear thresholds and superlinear star indicators, or compressed
an $m$-clause instance via $2k \times 2k$ Bipartite Permutation Independent
Set~\cite{LokshtanovMS18} into $k = \Theta(m/\log m)$ variables, a regime that yields no
superpolynomial lower bound under Weak ETH (the hypothesis that duplicate-free $n$-variable
\ThreeSAT{} has no deterministic $2^{O(n^{1-\eps})}$-time algorithm, which replaced ETH
following its refutation~\cite{BrunnerDFGHLL26}) and does not yield polynomial-time
$\NP$-hardness.

For exact algorithms, computing the minimum De Morgan formula size of an arbitrary
$n$-variable Boolean function (truth-table length $N = 2^n$) has not previously improved on
$2^{N + o(N)}$ time. By Lupanov's theorem~\cite{Lupanov60}, every $n$-variable Boolean
function has De Morgan formula size at most $(1 + o(1)) N / \log n$ (all logarithms are base
$2$), so direct enumeration of all $(O(n))^s$ formulas of size $s$ already terminates in
worst-case time $2^{N + o(N)}$. Alternatively, dynamic programming over all $2^N$ truth tables
using bitwise subset convolutions computes $L(f)$ for every $n$-variable function in time
$\poly(N) \cdot 2^N$. No deterministic or randomized exact algorithm was known to achieve time
$2^{c N}$ for any constant $c < 1$.

\subsection{Our results}\label{sec:our-results}

We establish unconditional randomized $\NP$-hardness for total De Morgan \MFSP{}, prove a
deterministic single-threshold lower bound under Weak ETH, and give a deterministic
$2^{0.6654 N + o(N)}$-time exact algorithm.

First, we prove unconditionally that total De Morgan \MFSP{} is $\NP$-hard under randomized
polynomial-time Turing reductions, and that the reduction preserves every polylogarithmic time
exponent.

\begin{theorem}[Randomized polynomial-time $\NP$-hardness of total \MFSP{}]\label{thm:hard-rand}
Total De Morgan \MFSP{} is $\NP$-hard under randomized polynomial-time Turing reductions.
Specifically, there is a randomized algorithm that, given a \ThreeSAT{} instance $\varphi$
with $m \ge 2$ clauses (with variable indices in $\poly(m)$ bits), runs in worst-case
$\poly(m)$ time and constructs $\poly(m)$ nonadaptive queries $(T_i, s_i)$ to total De Morgan
\MFSP{}, each on $r = O(\log m)$ variables (truth-table length $N = 2^r = \poly(m)$) with size
threshold $1 \le s_i \le \lfloor r 2^{r/32} \rfloor$, such that given exact oracle answers:
\begin{itemize}
\item the algorithm either outputs the exact satisfiability decision for $\varphi$ or
  explicitly outputs $\bot$ (failure), and
\item the failure probability is at most $1/6$ (and vanishes as $m \to \infty$).
\end{itemize}
Consequently, there is both a Las Vegas (zero-error) expected polynomial-time adaptive Turing
reduction and a one-sided-error worst-case polynomial-time nonadaptive Turing reduction (with
zero false positives and false-negative probability at most $1/6$) from \ThreeSAT{} (and hence
from every language in $\NP$) to total De Morgan \MFSP{} restricted to
$1 \le s \le \lfloor r 2^{r/32} \rfloor$.
\end{theorem}

Notice that the threshold bound $\lfloor r 2^{r/32} \rfloor = O(N^{1/32} \log N)$ is
subpolynomial in the truth-table length $N = 2^r$, well below the Lupanov regime
$\Theta(N / \log\log N)$. Theorem~\ref{thm:hard-rand} avoids the barriers of Hitchcock and
Pavan~\cite{HitchcockP15}, Hirahara and Watanabe~\cite{HiraharaW16}, and Murray and
Williams~\cite{MurrayW17} because the reduction is randomized and uses Turing queries (to
certify the hardness of a sampled function and read off two exact formula sizes). Its
immediate complexity-theoretic consequences cover both polynomial and arbitrary
quasipolynomial running times.

\begin{corollary}[Complexity-class and quasipolynomial-time consequences]\label{cor:hard-rand}
Let $N = 2^r$ denote the truth-table length of an input to total De Morgan \MFSP{}, even
restricted to thresholds $1 \le s \le \lfloor r 2^{r/32} \rfloor$, and let $n$ denote the input
length of an $\NP$ language.
\begin{enumerate}
\item If total De Morgan $\MFSP \in \Pcls$, then $\NP \subseteq \ZPP$. If total De Morgan
  $\MFSP \in \BPP$, then $\NP \subseteq \BPP$.
\item More generally, for every fixed real $b \ge 1$, if total De Morgan \MFSP{} is solvable
  in deterministic time $2^{O((\log N)^b)}$, then $\NP \subseteq \ZPTIME(2^{O((\log n)^b)})$;
  if it is solvable in bounded-error randomized time $2^{O((\log N)^b)}$, then
  $\NP \subseteq \BPTIME(2^{O((\log n)^b)})$.
\end{enumerate}
\end{corollary}

We also give a deterministic reduction showing that, under Weak ETH, total De Morgan \MFSP{}
admits no deterministic quasipolynomial-time algorithm, even when every query is fixed to a
\emph{single} polynomial size threshold $s = r^a$ (strengthening~\cite{Ilango21,Ilango25SICOMP}
in both the hypothesis and the time bound).

\begin{theorem}[Deterministic single-threshold hardness under Weak ETH]\label{thm:hard-det}
Fix any rational $a > 2$ and any real $1 \le b < a$. Under Weak ETH, total De Morgan \MFSP{}
cannot be solved in deterministic time $2^{O((\log N)^b)}$, even when restricted to arities
$r = 2^j$ (with $j$ a positive multiple of the denominator of $a$ in lowest terms) and the
single threshold $s = r^a$.

Unconditionally, for $m$-clause \ThreeSAT{} ($m \ge 2$, $l = \lceil \log(2m) \rceil$, with
variable indices in $\poly(m)$ bits), there is a deterministic nonadaptive Turing reduction to
these single-threshold total \MFSP{} queries with arity $r = \Theta_a((m l^{15})^{1/a})$,
query count $O_a(r^a (\log r)^3)$, and bit time $2^{O_a(r + r^{a-2} (\log r)^4)} + \poly(m)$,
as well as an adaptive version making only $O_a(\log r)$ queries.
\end{theorem}

Because $r^a \le \lfloor r 2^{r/32} \rfloor$ for all sufficiently large $r$, combining
Corollary~\ref{cor:hard-rand} with Theorem~\ref{thm:hard-det} gives a weaker disjunctive
hypothesis excluding every deterministic quasipolynomial-time algorithm on the threshold range
of Theorem~\ref{thm:hard-rand}.

\begin{corollary}[Combined exclusion for deterministic solvers]\label{cor:disjunctive}
For every fixed real $b \ge 1$, a deterministic $2^{O((\log N)^b)}$-time algorithm for total
De Morgan \MFSP{} (even restricted to $1 \le s \le \lfloor r 2^{r/32} \rfloor$) implies both
the failure of Weak ETH and $\NP \subseteq \ZPTIME(2^{O((\log n)^b)})$ (for input length $n$).
Hence either hypothesis alone rules out such an algorithm.
\end{corollary}

Finally, we give a deterministic exact algorithm for De Morgan formula minimization that runs
in time $2^{0.6654 N + o(N)}$, shaving more than one-third off the trivial exponent.

\begin{theorem}[Exact De Morgan formula minimization in $2^{0.6654 N + o(N)}$ time]\label{thm:exact-alg}
There is a deterministic algorithm that takes the full truth table of an $n$-variable Boolean
function $f\colon\{0,1\}^n\to\{0,1\}$ (length $N = 2^n$) and outputs a minimum-size De Morgan
formula computing $f$ in worst-case bit time $2^{0.6654 N + o(N)}$, using only sequential
exponential storage (and polynomially many directly indexed working words on a word RAM with
$O(N)$-bit words, without random access to exponentially large tables). Deciding whether
$L(f) \le s$ for a given binary threshold $s$ and returning a minimum witness on yes instances
takes the same time.
\end{theorem}

\subsection{Technical overview}\label{sec:tech-overview}

We outline the main ideas behind each of our three theorems.

\paragraph{1. Randomized $\NP$-hardness of total \MFSP{} (Theorem~\ref{thm:hard-rand}).}
To keep the totalized truth table of length $N = 2^r = \poly(m)$ when applying Ilango's
totalization lemma~\cite{Ilango21,Ilango25SICOMP} (Lemma~\ref{lem:ilango-extend}), we must
simultaneously (i) embed an $m$-clause \ThreeSAT{} instance into a partial function $\gamma$
on only $O(\log m)$ variables, and (ii) ensure that the star indicator $H_\gamma$ has
De Morgan formula size $b_0 = O(\log m)$, despite $L(\gamma)$ being $\poly(m)$.

Instead of encoding the assignment into a read-once formula (as in earlier permutation-based
reductions~\cite{Ilango20,LokshtanovMS18}), we exploit the exponential number of leaves inside
an optimal formula for a hard function $F$ on $q = 32h$ variables (where $h = 3\log m + O(1)$).
Sampling $F$ uniformly with $F(0^q) = 0$ gives $L(F) > 2^{20h}$ with probability $1 - o(1)$,
which we certify explicitly using one query to the \MFSP{} oracle (enabling zero-error
retries). Our \emph{distinct-name packing lemma} (Lemma~\ref{lem:rand-packing}) proves that
every constant-free De Morgan tree $T$ computing a function with $L(f) > 2^{20h}$ contracts
either to an $\OR$ of $W = 2^h$ terms or to an $\AND$ of $W$ clauses, where each term or
clause uses $h$ distinct variable names. The proof tracks bottom-up packing counts on
``large'' subtrees (those capable of contracting to both a width-$h$ term and a width-$h$
clause) and compresses every run of ordinary steps along unary chains into a decision list of
narrow conjunctions; keeping only the first occurrence of each of the $M \le (h+1)(64e)^h$
distinct narrow conjunctions avoids the polylogarithmic arity losses of random-restriction
arguments.

To turn this unknown contraction into an arbitrary $W$-bit lookup table on $h$-bit addresses
without increasing the number of variables beyond $O(h)$, we construct a constant-alphabet
code $\mathrm{Enc}\colon\{0,1\}^h \to \Sigma^q$ (Lemma~\ref{lem:rand-code}) in which distinct
codewords agree on fewer than $h$ coordinates and valid encodings can be checked by an
$O(h)$-size circuit with auxiliary witness bits, adapting the sparse parity-check paradigm of
expander codes~\cite{SipserS96}. Replacing each variable $v_i$ of $F$ by a constant-size bank
of $2 + 2|\Sigma|$ inputs allows any minimum tree $T$ for $F$ to preserve $F$ on diagonal
inputs while independently programming each leaf on address reads to test symbol equalities
(or output constants), so each of the $W$ terms or clauses isolates a single $h$-bit address
(Lemma~\ref{lem:rand-program}).

We place $16$ disjoint copies of these banks inside a two-group guard formula
$\bigwedge_{g=1}^2 \bigvee_{i \in \text{group } g} (B_i \land (C_i \lor F_i))$ prescribed on
diagonal inputs with auxiliary variables zero. At exact leaf budget $A = 16 L(F) + 32$, we
prove (Lemma~\ref{lem:rand-guards}) that no auxiliary variable can appear and the $32$ guard
leaves force the formula to split into $16$ independent $L(F)$-leaf subformulas even on
non-diagonal read inputs. Off the diagonal, mode-1 rows verify a descriptor, code witnesses,
and a gate-by-gate transcript of an $O(h)$-gate checking circuit; because each gate equation
has constant arity, the star indicator $H_\gamma$ has explicit formula size $b_0 = O(h)$,
while the instance $\varphi$ enters only through prescribed pin outputs. Applying
Lemma~\ref{lem:ilango-extend} adds only $2 b_0 = O(h)$ variables, keeping $r = O(h) = O(\log m)$
and placing all required thresholds within $[1, \lfloor r 2^{r/32} \rfloor]$.

\paragraph{2. Deterministic single-threshold hardness (Theorem~\ref{thm:hard-det}).}
To derandomize the hard function $F$ while pushing the arity down to $r = \Theta_a((m l^{15})^{1/a})$
at a single threshold $S = r^a$ (where $j = \log r$), we search deterministically in time
$2^{O(k)}$ for a hard $q$-bit function $g$ on a tiny table of length
$k = 2^q = \Theta(r^{a-2} j^4) \ll S$, and amplify its formula complexity by composing $g$
with disjoint block parities (following Andreev~\cite{Andreev87}). Using H\aa stad's formula
shrinkage theorem~\cite{Hastad98} in the sharp form of Filmus, Meir, and
Tal~\cite{FilmusMT23} (Theorem~3.7) together with H\aa stad's switching lemma for decision
lists in the form of Rossman~\cite{Rossman21} (Theorem~4), we show that any minimum tree for
$F = G_{h_0}$ (block length $h_0 = \lfloor r/(q j^2) \rfloor$) extracts a programmable
\emph{macro tree} with $\omega(S / j^{14})$ leaves (Lemmas~\ref{lem:det-macro}
and~\ref{lem:det-Gh}), and a heavy-path interval decomposition programs any macro tree
regardless of its gate pattern (Lemma~\ref{lem:det-program-macro}).

A fixed-topology Bene\v{s} routing network~\cite{Benes64} compiles $\varphi$ into a width-$3$
CNF with unary pins on $W = O(m l)$ bits whose clause locations depend only on $m$, giving
two total functions $E_0$ (from a fixed satisfiable reference instance) and $E$ (from
$\varphi$) sharing the exact same star indicator $H$, with $L(E) \ge B := L(E_0) = o(S)$ and
equality if and only if $\varphi$ is satisfiable. To compare $L(E)$ against $L(E_0)$ using
queries only at the single threshold $S$, we reuse $g$ at a larger block length
$H_0 = \lfloor r/(10q) \rfloor$ where $L(G_{H_0}) > S$, forming prefix functions $P_i$ whose
formula sizes jump by at most $J = O(r^2/j)$ per step, and fill the remaining gap with exact
base-$4$ sums of disjoint power-of-$2$ parities $Q_z$ using Khrapchenko's exact parity
bound~\cite{Khrapchenko71}. Under a deterministic $2^{O(r^b)}$-time solver ($b < a$), both
the deterministic search exponent $1 - 2/a$ and the oracle exponent $b/a$ stay strictly below
$1$, refuting Weak ETH via Brunner et al.~\cite{BrunnerDFGHLL26}.

\paragraph{3. Exact algorithm in $2^{0.6654 N + o(N)}$ time (Theorem~\ref{thm:exact-alg}).}
Put $h = \lceil \log n \rceil$, and measure the \emph{normalized size} of any $t$-leaf formula
or $s_A$-leaf subtree by $p = t h / N$ and $a = s_A h / N$ (so by Lupanov's bound, minimum
formulas have $p \le 1 + o(1)$). A direct meet-in-the-middle cut of a $t$-leaf De Morgan
formula pairs $n^{s_A}$ subtree labelings against $n^{t - s_A}$ outer contexts. Because every
gate along the root-to-hole path is monotone, every surviving context is either constant or
the identity on each truth-table row, so a subtree and context combine validly if and only if
the subtree's error set is disjoint from the context's exposed set.

We reduce the worst-case exponent from $1$ to $0.6654$ via three ideas. First, extending
Lupanov's offset-partition synthesis~\cite{Lupanov60} to arbitrary partial tables
(Lemmas~\ref{lem:alg-partial-syn} and~\ref{lem:alg-biased-syn}) shows that any subtree of a
minimum formula with $R$ exposed $0$-rows and $S$ exposed $1$-rows must satisfy
$s_A h / N \le H(R/N, S/N) + o(1)$, where $H$ is the homogeneous binary entropy. This forces
large subtrees to be heavily exposed, so a single asymmetric disjointness cover (generalizing
the balanced rectangle-cover framework of Alman and Li~\cite{AlmanL25} to unequal list sizes
and partition-aware right records, Lemma~\ref{lem:continuous-join}) already runs below
$2^{0.6654 N}$ whenever the cut size satisfies $a \ge 0.61$.

Second, when descending along heavy children drops from above $0.6632$ directly into
$a \in (0.3316, 0.61]$, both siblings $A, B$ are substantial ($a + b > 0.6632$), so their
parent's outer context $C$ has normalized size $p - a - b \le 0.3368$ and can be enumerated
completely. Partitioning side subtrees along the root-to-parent path by their attachment
gate's absorbing bit decomposes the hidden behavior of $C$ into an absorbing mask $C_0$ and a
neutral mask $C_1$ whose distinct counts satisfy $(\# C_0)(\# C_1) \le 2^{(p - a - b + o(1))N}$
even when the realized bipartite graph of pairs $(C_0, C_1)$ is exponentially sparse.

Third, we develop an adaptive block-by-block disjointness cover
(Lemma~\ref{lem:alg-adaptive-cover}, proved via sequential signaling, finite minimax,
likelihood-ratio binning, and online projection onto a convex target polytope) that
simultaneously controls both maximum degrees, the number of tags, and the \emph{gain} in the
sum of rectangle areas when pairing each child ($A$ or $B$) with the distinct neutral masks
$C_1$. We combine this with four finishing strategies on absorbing rows: direct
partition-aware search, merging by tag, projecting out hidden subsets of $C_0$ via external
merge-join, and three-way covering by inclusion-exclusion using the fast M\"obius / subset
transform~\cite{BjorklundHKK07}. Capping every list and stopping cover histories at
$2^{\lfloor 0.6654 N \rfloor}$ reduces completeness to excluding a compact system of nonlinear
inequalities, which we discretize onto a quadratic simplex grid of resolution $384$ (with
$74{,}305$ points) and certify with a self-contained C++17 linear-programming and
branch-and-bound verifier (\texttt{check.cpp}) backed by an explicit IEEE~754 binary64 error
analysis.

\subsection{Related work}\label{sec:related}

\paragraph{Hardness of \MCSP{}, \MFSP{}, and their variants.}
The study of Boolean function minimization dates back to Shannon~\cite{Shannon49} and the
early Soviet work on \emph{perebor} surveyed by Trakhtenbrot~\cite{Trakhtenbrot84}.
Kabanets and Cai~\cite{KabanetsC00} formalized \MCSP{} in modern complexity theory and
connected its worst-case hardness to the natural proofs framework of Razborov and
Rudich~\cite{RazborovR97}: if one-way functions exist, then \MCSP{} and \MFSP{} lie outside
$\Pcls/\mathrm{poly}$ at polynomial size thresholds. Allender, Buhrman, Kouck\'y, van
Melkebeek, and Ronneburger~\cite{AllenderBKMR06} proved that $\MCSP \notin \ACzero$ and showed
that integer factoring reduces to \MCSP{} under randomized reductions; Allender and
Das~\cite{AllenderD17} strengthened this to $\SZK$-hardness of \MCSP{} under $\BPP$
reductions. Unconditional circuit lower bounds were extended to $\ACzero[p]$ for both \MCSP{}
and \MFSP{} by Golovnev et al.~\cite{GolovnevIIKKT19}.

For $\NP$-hardness, progress first came on modified versions of the problem. Buchfuhrer and
Umans~\cite{BuchfuhrerU11} proved $\Sigma_2^p$-completeness when the input is given succinctly
as a formula rather than a truth table, introducing the leaf-weighting method later adapted to
truth-table inputs. Ilango, Loff, and Oliveira~\cite{IlangoLO20} proved that multi-output
\MCSP{} is $\NP$-hard under randomized polynomial-time reductions. Ilango~\cite{Ilango20,Ilango24SICOMP}
established randomized quasipolynomial-time $\NP$-hardness for constant-depth formula
minimization ($\ACzero_d$-\MFSP{}) and reduced $2k \times 2k$ Bipartite Permutation
Independent Set~\cite{LokshtanovMS18} to partial-function minimization (\PMCSP{} and \PMFSP{}).
Hirahara~\cite{Hirahara22} proved that \PMCSP{} is $\NP$-hard under randomized polynomial-time
many-one reductions. For \emph{total} De Morgan \MFSP{}, Ilango~\cite{Ilango21,Ilango25SICOMP}
introduced the $\Extend$ totalization operator to obtain $N^{\Omega(\log\log N)}$ deterministic
time lower bounds under ETH (Impagliazzo and Paturi~\cite{ImpagliazzoP01}) together with a
deterministic polynomial-time exact search-to-decision reduction. For total \MCSP{}, Hirahara
and Ilango~\cite{HiraharaI25} proved $\NP$-hardness under deterministic quasipolynomial-time
reductions conditional on three complexity-theoretic assumptions.

\paragraph{Reduction barriers and post-ETH fine-grained assumptions.}
A series of works identified obstacles to proving $\NP$-hardness of \MCSP{} via standard
reductions. Kabanets and Cai~\cite{KabanetsC00} observed that ``natural'' polynomial-time
reductions imply strong circuit lower bounds. Hitchcock and Pavan~\cite{HitchcockP15} and
Hirahara and Watanabe~\cite{HiraharaW16} ruled out certain oracle-independent and black-box
reductions, while Murray and Williams~\cite{MurrayW17} proved that deterministic
polynomial-time many-one $\NP$-hardness of \MCSP{} implies $\mathsf{EXP} \ne \ZPP$ and ruled
out local reductions unconditionally. Saks and Santhanam~\cite{SaksS20} derived circuit lower
bounds from randomized Turing reductions to \MCSP{} with restricted query lengths. Our
Theorem~\ref{thm:hard-rand} avoids these obstacles because the reduction is randomized, uses
Turing queries (to certify hardness of a sampled function and read off two exact formula
sizes), and targets De Morgan formulas at exponential-in-$r$ (subpolynomial-in-$N$) size
thresholds, where strong formula lower bounds already hold unconditionally.

Following the refutation of ETH, Brunner, Demaine, Frei, Gomez, Hecher, Li, and
Lynch~\cite{BrunnerDFGHLL26} formalized Weak ETH (showing its equivalence to the
Satisfiability Hypothesis $\mathrm{SH}$ of Stearns and Hunt~\cite{StearnsH90}) as the standard
fine-grained hypothesis for \ThreeSAT{}. Because the permutation-compression step of
Lokshtanov, Marx, and Saurabh~\cite{LokshtanovMS18} saves only a $\log m$ factor in the
exponent, it yields no lower bound under Weak ETH; Theorem~\ref{thm:hard-det} restores and
strengthens deterministic hardness for total De Morgan \MFSP{} to all quasipolynomial times
under Weak ETH, even at a single polynomial threshold $s = r^a$.

\paragraph{Formula lower bounds, synthesis, and exact algorithms.}
Our hardness reductions build on classical De Morgan formula lower-bound tools: Khrapchenko's
quadratic lower bound for parity~\cite{Khrapchenko71}, Andreev's composition
method~\cite{Andreev87}, H\aa stad's formula shrinkage theorem~\cite{Hastad98} in the sharp
formulation of Filmus, Meir, and Tal~\cite{FilmusMT23}, and H\aa stad's switching lemma for
decision lists in the form of Rossman~\cite{Rossman21}, alongside Bene\v{s} permutation
routing~\cite{Benes64} and sparse parity-check codes~\cite{SipserS96}.

On the algorithmic side, Lupanov~\cite{Lupanov60} established the worst-case De Morgan formula
size asymptotic $(1 + o(1)) N / \log n$, which immediately bounds naive formula enumeration
by $2^{N + o(N)}$. Dynamic programming over all $2^N$ truth tables via fast subset convolution
and M\"obius transforms (Bj\"orklund, Husfeldt, Kaski, and Koivisto~\cite{BjorklundHKK07})
also runs in time $2^{N + O(\log N)}$. To beat $2^N$ in the exponent, our algorithm adapts
Lupanov's offset-partition construction to partial functions, generalizes the asymptotic-spectrum
rectangle-cover framework of Alman and Li~\cite{AlmanL25} for Orthogonal Vectors and
disjointness to asymmetric and adaptive gain-controlled covers, and uses the fast M\"obius
transform~\cite{BjorklundHKK07} as one of its four sibling-cut finishing strategies.

\paragraph{Organization.}
Section~\ref{sec:prelim} sets up notation, De Morgan formula conventions, Ilango's
totalization lemma, and entropy identities. Section~\ref{sec:hard-rand} proves our main
randomized $\NP$-hardness result (Theorem~\ref{thm:hard-rand} and Corollary~\ref{cor:hard-rand}).
Section~\ref{sec:hard-det} proves the companion deterministic single-threshold theorem
(Theorem~\ref{thm:hard-det}) and the combined exclusion (Corollary~\ref{cor:disjunctive}).
Sections~\ref{sec:alg-prelim}, \ref{sec:alg-main}, and \ref{sec:alg-cert} develop and certify
the deterministic $2^{0.6654 N + o(N)}$-time exact algorithm (Theorem~\ref{thm:exact-alg}).
Appendix~\ref{app:code} lists the complete verification program \texttt{check.cpp}.

\section{Preliminaries}\label{sec:prelim}

All logarithms $\log$ are binary unless written $\ln$. We write $[m]=\{1,\dots,m\}$ and
$\{0,1\}^n$ for the $n$-dimensional Boolean cube.

\paragraph{De Morgan formulas and \MFSP{}.}
A \emph{De Morgan formula} on $n$ Boolean variables $x_1,\dots,x_n$ is a rooted binary tree
whose internal nodes are labeled by binary $\land$ (AND) or $\lor$ (OR) gates and whose leaves
are labeled by literals ($x_i$ or $\neg x_i$ for $i\in[n]$) or Boolean constants ($0$ or $1$).
A formula is \emph{constant-free} if every leaf is labeled by a literal.
For a total Boolean function $f\colon\{0,1\}^n\to\{0,1\}$, we define its \emph{De Morgan
formula size} $L(f)$ to be the minimum number of non-constant leaves (literal occurrences)
in a De Morgan formula computing $f$. For a \emph{partial} Boolean function
$\gamma\colon\{0,1\}^n\to\{0,1,\star\}$, we say that a total function $f$ \emph{agrees with}
(or \emph{completes}) $\gamma$ if $f(x)=\gamma(x)$ for every $x$ with $\gamma(x)\ne\star$, and
we define
\[
  L(\gamma) = \min\big\{L(f) : f\colon\{0,1\}^n\to\{0,1\}\text{ agrees with }\gamma\big\}.
\]

Any constant leaf in a De Morgan formula for a non-constant function can be eliminated by
simplifying its parent gate ($0\land\phi=0$, $1\land\phi=\phi$, $0\lor\phi=\phi$,
$1\lor\phi=1$) without increasing the number of leaves. Consequently, every non-constant
Boolean function admits a constant-free minimum formula, and counting only literal leaves
coincides with counting all leaves (literals and constants) for every non-constant function.
For the two constant functions, $L(0)=L(1)=0$ under literal count and $1$ under total leaf
count; constant truth tables are detected directly in linear time, so our exact algorithm in
Sections~\ref{sec:alg-prelim}--\ref{sec:alg-cert} achieves the same running time under either
convention. By De Morgan's laws, negating every gate and every leaf negates the computed
function without changing the leaf count, so $L(\neg f)=L(f)$.

In the \emph{Minimum Formula Size Problem} (\MFSP{}), the input consists of the complete truth
table of a total Boolean function $f\colon\{0,1\}^n\to\{0,1\}$ (represented as a binary string
of length $N=2^n$) together with a positive integer threshold $s$ in binary, and the task is to
decide whether $L(f)\le s$. We refer to this standard total-function problem as \emph{total
De Morgan \MFSP{}} (or simply \MFSP{}) to distinguish it from the partial-function variant
\PMFSP{} and from full-basis formulas.

\paragraph{Totalization of partial functions.}
Both of our hardness reductions construct a partial Boolean function $\gamma\colon\{0,1\}^n\to\{0,1,\star\}$
whose minimum formula size captures the satisfiability of a \ThreeSAT{} instance, and then convert
$\gamma$ into a total Boolean function using the exact totalization operator $\Extend[\gamma, b_0]$
of Ilango~\cite{Ilango21,Ilango25SICOMP}. For a partial function $\gamma\colon\{0,1\}^n\to\{0,1,\star\}$,
its \emph{star indicator} is the total Boolean function $H_\gamma\colon\{0,1\}^n\to\{0,1\}$
defined by $H_\gamma(x)=1$ if $\gamma(x)=\star$ and $H_\gamma(x)=0$ otherwise. Given any total
completion $g\colon\{0,1\}^n\to\{0,1\}$ of $\gamma$ and an integer parameter $b_0\ge1$, define
the total function $E = \Extend[\gamma, b_0]\colon\{0,1\}^{n+2b_0}\to\{0,1\}$ on inputs
$(x,y,z)\in\{0,1\}^n\times\{0,1\}^{b_0}\times\{0,1\}^{b_0}$ by
\begin{equation}\label{eq:extend-def}
  E(x,y,z) = H_\gamma(x) \lor \big((g(x) \lor \OR(y)) \land \OR(z)\big),
\end{equation}
where $\OR(y)=\bigvee_{j=1}^{b_0}y_j$ and $\OR(z)=\bigvee_{j=1}^{b_0}z_j$. The following identity
fixes $L(E)$ exactly whenever $b_0$ dominates the smaller of $L(H_\gamma)$ and $L(\gamma)$.

\begin{lemma}[Ilango~\cite{Ilango21,Ilango25SICOMP}, Definition~7 and Lemma~9]\label{lem:ilango-extend}
Let $\gamma\colon\{0,1\}^n\to\{0,1,\star\}$ be a partial Boolean function such that no constant
function agrees with $\gamma$, let $g$ be any total completion of $\gamma$, and let $b_0\ge\min\{L(H_\gamma),L(\gamma)\}$.
Then the total function $E$ in~\eqref{eq:extend-def} satisfies
\[
  L(E) = L(H_\gamma) + L(\gamma) + 2b_0.
\]
\end{lemma}

Note that the right-hand side of Lemma~\ref{lem:ilango-extend} is independent of which
completion $g$ is chosen (for instance, filling all $\star$ entries with $0$), and the arity
increases by only $2b_0$. In our reductions we design $\gamma$ so that $L(H_\gamma)$ is linear
in the number of variables, allowing $b_0=O(n)$ even when $L(\gamma)$ is exponentially larger.

\paragraph{Complexity classes, \ThreeSAT{}, and Weak ETH.}
In Sections~\ref{sec:hard-rand} and~\ref{sec:hard-det}, we write $r$ for the number of
variables of an \MFSP{} query (so its truth-table length is $N=2^r$), while $n$ and $m$ denote
the input length or the numbers of variables and clauses of an $\NP$ or \ThreeSAT{} instance.
For a fixed real $b\ge1$, we write
\[
  \calZ_b = \ZPTIME\!\big(2^{O((\log n)^b)}\big)
  \qquad\text{and}\qquad
  \calB_b = \BPTIME\!\big(2^{O((\log n)^b)}\big)
\]
for the classes of languages decidable on inputs of length $n$ in expected time $2^{O((\log n)^b)}$
with zero error (Las Vegas) and in worst-case time $2^{O((\log n)^b)}$ with two-sided error at
most $1/3$ (Monte Carlo), respectively. At $b=1$, these are $\calZ_1=\ZPP$ and $\calB_1=\BPP$.

In \ThreeSAT{}, an instance is a CNF formula in which every clause has at most three literals;
we assume standard encoding in which variable indices have bit-length $\poly(m)$, so renaming
used variables takes time $\poly(m)$ (otherwise all running times include an additive
$\poly(|\varphi|)$ renaming step).
\emph{Weak ETH} (equivalent to the Satisfiability Hypothesis $\mathrm{SH}$ of
Stearns and Hunt~\cite{StearnsH90}) asserts that duplicate-free \ThreeSAT{} on $n$ variables
admits no deterministic $2^{O(n^{1-\eps})}$-time algorithm for any constant $\eps>0$.
We use the equivalence proved by Brunner, Demaine, Frei, Gomez, Hecher, Li, and
Lynch~\cite{BrunnerDFGHLL26} (Theorem~2.4): Weak ETH holds if and only if arbitrary CNF
satisfiability on formulas of total description size $D$ (counting variables, clauses, and
literal occurrences) admits no deterministic $2^{O(D^{1-\eps})}$-time algorithm for any
constant $\eps>0$.

\paragraph{Entropy functions and computation model.}
For nonnegative reals $x,z\ge0$ and a parameter $\theta\in[0,1]$, we define the homogeneous
binary entropy function $H(x,z)$ and the entropy-drop function $D_\theta(x,z)$ by
\begin{align}
  H(x,z) &= (x+z)\log(x+z) - x\log x - z\log z, \label{eq:hom-entropy}\\
  D_\theta(x,z) &= H(x,z) - H(x,\theta z), \label{eq:Dr-def}
\end{align}
with the convention $0\log 0 = 0$. Note that $H(x,z)=(x+z)\,h_2(x/(x+z))$ when $x+z>0$, where
$h_2(p)=-p\log p-(1-p)\log(1-p)$ is the usual binary entropy. Both $H$ and $D_\theta$ are
continuous, positively homogeneous of degree $1$, and jointly concave on $\R_{\ge0}^2$:
concavity of $H$ is standard, and for $z>0$, writing $D_\theta(x,z)=z\,D_\theta(x/z,1)$ and
differentiating $v\mapsto D_\theta(v,1)$ yields $\log\frac{v+1}{v+\theta}$, which is
nonincreasing in $v>0$, so $D_\theta$ is the perspective of a concave function. For any
$0<\alpha<1$ and $\beta=1-\alpha$, concavity and homogeneity give the global linear upper
bounds (tangent planes at $(\alpha,\beta)$):
\begin{align}
  H(x,z) &\le -x\log \alpha - z\log \beta, \label{eq:H-tangent}\\
  D_\theta(x,z) &\le -x\log(\alpha+\theta\beta) + z\Big(-\log \beta + \theta\log\frac{\theta\beta}{\alpha+\theta\beta}\Big). \label{eq:Dr-tangent}
\end{align}

Our exact algorithm in Sections~\ref{sec:alg-prelim}--\ref{sec:alg-cert} is analyzed on a
word RAM with $O(N)$-bit words (where $N=2^n$ is the truth-table length) and sequential
exponential storage. As detailed in Sections~\ref{sec:alg-prelim} and~\ref{sec:alg-main},
large intermediate lists are accessed only sequentially via external merge sort and
two-cursor streaming passes, so the $2^{0.6654N+o(N)}$ bit-time bound holds without unit-cost
arithmetic on exponential-length indices or random access to exponentially large tables.

\section{Randomized Polynomial-Time \texorpdfstring{$\NP$}{NP}-Hardness of Total \texorpdfstring{\MFSP{}}{MFSP}}\label{sec:hard-rand}

In this section we prove Theorem~\ref{thm:hard-rand} and Corollary~\ref{cor:hard-rand}: a
randomized polynomial-time Turing reduction from $\ThreeSAT$ to total De Morgan $\MFSP$ that
preserves every polylogarithmic time exponent $2^{O((\log N)^b)}$. Given an $m$-clause
$\ThreeSAT$ instance $\varphi$, each randomized trial runs in time $\poly(m)$ and produces
$\poly(m)$ nonadaptive queries to total $\MFSP$ on $r = O(\log m)$ variables with thresholds
$1 \le s \le \lfloor r 2^{r/32} \rfloor$. With exact answers from the oracle, the trial either
returns the exact satisfiability decision for $\varphi$ or explicitly outputs $\bot$ (failure),
with failure probability vanishing in $m$.

The reduction has five components:
\begin{enumerate}
\item a structural packing lemma (Section~\ref{sec:rand-packing}) showing that any De Morgan
  formula tree computing a sufficiently hard function on $q = 32h$ variables can be contracted
  to either an $\OR$ of $W = 2^h$ width-$h$ terms or an $\AND$ of $W$ width-$h$ clauses, where
  each term or clause uses $h$ distinct variable names;
\item a constant-alphabet code on $h$-bit addresses of block length $q$ (Section~\ref{sec:rand-code})
  in which distinct addresses agree on fewer than $h$ coordinates and valid codewords can be
  verified by a circuit of size $O(h)$ with auxiliary witness bits;
\item a bank-programming construction (Section~\ref{sec:rand-program}) that samples a random
  $q$-variable function $F$, certifies its hardness with an $\MFSP$ query, and replaces each
  variable by a constant-size bank of inputs so that any minimum formula for $F$ can be
  programmed to compute an arbitrary $W$-bit lookup table on address reads;
\item a guarded $16$-copy isolation gadget (Section~\ref{sec:rand-guards}) that forces every
  minimum-size formula agreeing on diagonal inputs to split cleanly into $16$ independent
  copies, allowing us to enforce consistent Boolean assignments and verify all \ThreeSAT{}
  clauses and pins; and
\item a linear-size star indicator and totalization step via Lemma~\ref{lem:ilango-extend}
  (Section~\ref{sec:rand-total}), followed by the complexity transfers
  (Section~\ref{sec:rand-transfers}).
\end{enumerate}

\subsection{Hard functions force wide distinct-name terms or clauses}\label{sec:rand-packing}

Fix a sufficiently large integer $h$, and set $q = 32h$ and $W = 2^h$. Consider a constant-free
De Morgan formula tree $T$ whose leaves are labeled by literals over $q$ named variables
$v_1,\dots,v_q$. A \emph{contraction} of $T$ replaces one child of an internal gate by a
constant that is neutral for that gate (setting an $\OR$ child to $0$ or an $\AND$ child to
$1$), thereby replacing the gate by its other child. Because every leaf can be assigned either
constant regardless of its polarity, any sequence of contractions can be implemented by setting
the discarded leaves to appropriate constants while leaving the variable names on all retained
leaves unchanged.

We call an $\AND$ of $h$ leaves bearing $h$ \emph{distinct} underlying variable names a
\emph{term}, and we call an $\OR$ of $h$ leaves bearing $h$ distinct variable names a
\emph{clause}. Neither the binary parenthesization nor the literal signs matter for these
definitions. Our first lemma shows that any De Morgan formula computing a function of size
greater than $2^{20h}$ must contain either $W$ terms joined by $\OR$ or $W$ clauses joined by
$\AND$ as a contraction.

\begin{lemma}[Distinct-name packing]\label{lem:rand-packing}
For all sufficiently large $h$, let $q = 32h$ and $W = 2^h$, and let $T$ be a constant-free
De Morgan formula tree on $q$ variables computing a function $f$ with $L(f) > 2^{20h}$. Then
$T$ contracts either to an $\OR$ of $W$ terms or to an $\AND$ of $W$ clauses (where
distinctness of variable names is required only within each individual term or clause).
\end{lemma}

\begin{proof}
We prove the contrapositive: assuming $T$ contracts neither to an $\OR$ of $W$ terms nor to
an $\AND$ of $W$ clauses, we construct an equivalent De Morgan formula for $f$ of size at most
$2^{20h}$.

Call a node of $T$ \emph{large} if its subtree can contract to a term and can also (by a
possibly different contraction) contract to a clause. Notice that largeness is upward-closed:
if either child of a node is large, then the node itself is large by discarding the other child.

First, consider any node whose subtree is \emph{not} large. Suppose it cannot contract to a
term. Expanding the subtree into a DNF by distributing $\AND$ over $\OR$ (equivalently,
forming every conjunction obtained by choosing one branch at each $\OR$ gate and both branches
at each $\AND$ gate) produces a disjunction of conjunctions of literals. After deleting
contradictory conjunctions (containing both $v_i$ and $\neg v_i$) and repeated literals within
each conjunction, every surviving conjunction must have width strictly less than $h$: if some
conjunction contained $h$ distinct variable names, pruning $T$ to the leaves realizing those $h$
literals would contract the subtree to a term. Removing duplicate conjunctions leaves a DNF
of width at most $h-1$. The dual argument shows that a subtree unable to contract to a clause
computes a CNF of width at most $h-1$.

To bound the size of these narrow normal forms, let $M$ be the total number of distinct
conjunctions (equivalently, disjunctions) of fewer than $h$ literals on $q$ variables:
\begin{equation}\label{eq:rand-M-bound}
  M = \sum_{i=0}^{h-1} 2^i \binom{q}{i} \le h \cdot 2^{h-1} \binom{32h}{h}
    \le (h+1)\,(64e)^h,
\end{equation}
where we used monotonicity of $2^i\binom{q}{i}$ for $i \le h < q/2$ and the standard bound
$\binom{q}{h} \le (eq/h)^h = (32e)^h$. Since each conjunction or disjunction uses fewer than
$h$ literals, every non-large subtree computes a function of De Morgan formula size at most $hM$.
In particular, if $T$ has no large nodes at all, then $L(f) \le hM < 2^{20h}$ for large $h$,
completing the proof in that case.

Assume now that the root of $T$ is large, so the large nodes form a nonempty rooted subtree
$T_{\mathrm{lg}}$ of $T$ in which each node has one or two large children (or zero, if it is a
leaf of $T_{\mathrm{lg}}$). Call the leaves of $T_{\mathrm{lg}}$ \emph{bottom nodes}, and let
$B$ be the number of bottom nodes. We claim that $B < W^2$.

To prove $B < W^2$, assign to each node $u$ of $T_{\mathrm{lg}}$ a pair of integers
$(a_u, b_u)$ defined bottom-up as follows:
\begin{itemize}
\item At each bottom node $u$, set $(a_u, b_u) = (1, 1)$.
\item At a unary node $u$ of $T_{\mathrm{lg}}$ (having only one large child $v$), set
  $(a_u, b_u) = (a_v, b_v)$.
\item At a binary $\OR$ node $u$ of $T_{\mathrm{lg}}$ with large children $v, w$, set
  $a_u = a_v + a_w$ and $b_u = \max(b_v, b_w)$.
\item At a binary $\AND$ node $u$ of $T_{\mathrm{lg}}$ with large children $v, w$, set
  $a_u = \max(a_v, a_w)$ and $b_u = b_v + b_w$.
\end{itemize}
By induction from the bottom nodes upward, the subtree of $T$ rooted at $u$ can contract to an
$\OR$ of $a_u$ terms (at a binary $\OR$ gate, contract both children and keep the gate; at an
$\AND$ or unary gate, discard the other child) and can separately contract to an $\AND$ of $b_u$
clauses. Moreover, if $B_u$ denotes the number of bottom nodes below $u$, then $a_u b_u \ge B_u$
at every node $u$: this holds with equality at bottom nodes, is preserved at unary nodes, and
at a binary $\OR$ node follows from
\[
  a_u b_u = (a_v + a_w)\max(b_v, b_w) \ge a_v b_v + a_w b_w \ge B_v + B_w = B_u,
\]
with the symmetric inequality at a binary $\AND$ node. Since the root $r_0$ cannot contract to
an $\OR$ of $W$ terms or an $\AND$ of $W$ clauses, we have $a_{r_0} < W$ and $b_{r_0} < W$,
whence $B = B_{r_0} \le a_{r_0} b_{r_0} < W^2$.

Because $T_{\mathrm{lg}}$ has $B$ leaves, it has $B-1$ binary branching nodes, and removing
these branching nodes and bottom nodes partitions the remaining unary nodes into at most
$2B-1$ maximal unary chains. Consider one such chain $u_1,\dots,u_\ell$, where $u_{i+1}$ is
the unique large child of $u_i$ and $s_i$ is the non-large side child of $u_i$. Call an $\OR$
step $u_i$ \emph{exceptional} if its side child $s_i$ can contract to a term, and call an
$\AND$ step $u_i$ \emph{exceptional} if $s_i$ can contract to a clause.

There are fewer than $W$ exceptional $\OR$ steps on the chain: otherwise we could retain $W$
of them, contract every other gate along the chain toward the continuation (neutralizing its
side child), contract each selected side child to a term, and discard the continuation at the
lowest selected $\OR$ gate, producing an $\OR$ of $W$ terms. By the dual argument there are
fewer than $W$ exceptional $\AND$ steps on the chain.

The exceptional steps divide the chain into at most $2W-1$ intervening runs of \emph{ordinary}
(non-exceptional) steps. Consider any single run of ordinary steps with bottom continuation
input $z$. At an ordinary $\OR$ step, the side child $s_i$ cannot contract to a term, so it
computes a DNF of width less than $h$; whenever any conjunction $P$ in this DNF evaluates to
$1$, the $\OR$ gate forces the output of the entire run above it to $1$. Dually, at an
ordinary $\AND$ step, $s_i$ computes a CNF of width less than $h$; whenever any clause in this
CNF is falsified (equivalently, whenever its negation, a conjunction $P$ of fewer than $h$
literals, evaluates to $1$), the $\AND$ gate forces the output to $0$.

Reading the run from top to bottom therefore expresses the run as a decision list with default
output $z$: test the narrow conjunctions $P_1, P_2, \dots$ in order, returning the forced bit
($1$ for an $\OR$ step, $0$ for an $\AND$ step) at the first satisfied conjunction, and
returning $z$ if none holds. In any decision list, a repeated occurrence of the same
conjunction $P$ is unreachable and can be deleted regardless of its output bit. After deleting
repeats, at most $M$ distinct conjunctions remain. Converting this compressed decision list
back into a De Morgan formula (using $P \lor (\text{rest})$ for a test returning $1$ and
$(\neg P) \land (\text{rest})$ for a test returning $0$; if a test is the empty conjunction
$P \equiv 1$, the list short-circuits directly to a constant before reaching $z$) uses the
continuation $z$ \emph{at most once} and adds at most $hM$ leaves (simplifying any constant
leaves afterwards does not increase leaf count).

We now reconstruct an equivalent De Morgan formula for $T$ by replacing each component:
\begin{itemize}
\item each of the $B$ bottom nodes has two non-large children, costing at most $2hM$ leaves;
\item each of the at most $2B-1$ unary chains contains fewer than $2W$ exceptional side
  subtrees (each non-large, costing at most $hM$ leaves) and at most $2W-1$ ordinary runs
  (each adding at most $hM$ leaves and using its continuation at most once).
\end{itemize}
Since every continuation is used at most once, the total size of the reconstructed formula is at most
\[
  2BhM + (2B-1)(4W - 1)hM = O(BWhM) = O(W^3 hM).
\]
Using $W = 2^h$ and~\eqref{eq:rand-M-bound}, we have
$W^3 hM = O(h^2 2^{3h} (64e)^h) = O(h^2 (512e)^h)$. Because $\log(512e) = 9 + \log e < 10.45 < 20$,
this is strictly smaller than $2^{20h}$ for all sufficiently large $h$, contradicting
$L(f) > 2^{20h}$.
\end{proof}

\subsection{Linear-size checkable address codes}\label{sec:rand-code}

In Lemma~\ref{lem:rand-packing}, each term or clause tests $h$ distinct coordinates out of $q$.
To let any choice of $h$ distinct coordinates uniquely identify an $h$-bit address while
keeping the alphabet size constant (so each variable bank in Section~\ref{sec:rand-program}
has constant size), we construct a code mapping $\{0,1\}^h$ into $\Sigma^q$ over a constant
alphabet $\Sigma$ such that any two distinct codewords agree on fewer than $h$ coordinates,
and membership in the graph of the encoding can be verified by an $O(h)$-size circuit with
auxiliary witness bits. Following the sparse parity-check paradigm of expander/LDPC
codes~\cite{SipserS96}, we obtain this by sampling a sparse linear code and grouping random
tuples of codeword bits.

\begin{lemma}[Linear-size checkable code]\label{lem:rand-code}
There exist absolute constants $D \ge 1$ and $h_0 \ge 1$ such that for every integer $h \ge h_0$,
setting $q = 32h$ and $\Sigma = \{0,1\}^D$, a randomized algorithm running in time $2^{O(h)}$
outputs a description of an encoding $\mathrm{Enc}\colon\{0,1\}^h \to \Sigma^q$ (or outputs
$\bot$ with probability $o(1)$ as $h \to \infty$) with the following properties:
\begin{enumerate}
\item For all distinct $x, x' \in \{0,1\}^h$, the codewords $\mathrm{Enc}(x)$ and
  $\mathrm{Enc}(x')$ agree in strictly fewer than $h$ of the $q$ coordinates.
\item Each address $x \in \{0,1\}^h$ has a unique auxiliary binary witness $w(x) \in \{0,1\}^{4u}$
  (where $u$ is the least power of $2$ with $u \ge h$, so $4u < 8h$) computable in time
  $\poly(h)$ from $x$, and there is an explicit bounded fan-in Boolean circuit of size $O(h)$
  (constructible in time $\poly(h)$ from the code description) that accepts $(x, w)$ if and
  only if $w = w(x)$, and outputs all $q$ symbols of $\mathrm{Enc}(x)$ directly from the bits
  of $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $u$ be the least power of $2$ with $u \ge h$. Construct a random parity-check system over
$\F_2$ on $4u$ binary coordinates with $2u$ linear parity equations as follows: independently
for each of the $4u$ coordinates, choose $6$ equations uniformly and independently with
replacement, adding that coordinate to each chosen parity sum (modulo $2$, counting
multiplicity). Let $K \subseteq \F_2^{4u}$ be the kernel of this $2u \times 4u$ parity-check
matrix; clearly $\dim(K) \ge 4u - 2u = 2u$.

We first bound the probability that $K$ contains a nonzero vector of Hamming weight
$d \le \delta u$, for a small constant $\delta \in (0,1/2)$ to be chosen. If a vector of
weight $d$ lies in $K$, then every parity check touched by its $d$ support coordinates must
receive at least two incidences (otherwise its sum modulo $2$ would be $1$). Since the $d$
coordinates send $6d$ incidences in total, at most $3d$ distinct parity equations can receive
incidences from the support. By a union bound over all $\binom{4u}{d}$ supports of size $d$
and all $\binom{2u}{3d}$ choices of $3d$ equations containing all $6d$ incidences, the
probability that $K$ contains a vector of weight $d$ is at most
\begin{equation}\label{eq:ldpc-union}
  \binom{4u}{d}\binom{2u}{3d}\left(\frac{3d}{2u}\right)^{6d}
  \le \left(\frac{4eu}{d}\right)^d \left(\frac{2eu}{3d}\right)^{3d} \left(\frac{3d}{2u}\right)^{6d}
  = \left(C\,\frac{d^2}{u^2}\right)^d,
\end{equation}
where $C = 4e^4 \cdot (3/2)^3$ is an absolute constant. Fix $\delta \in (0,1/2)$ such that
$C\delta^2 \le 1/2$. Splitting the sum of~\eqref{eq:ldpc-union} over $1 \le d \le \delta u$ at
$\lfloor \sqrt{u} \rfloor$:
\begin{itemize}
\item For $1 \le d \le \sqrt{u}$, each term satisfies $(C d^2/u^2)^d \le (C/u)^d$, whose sum is
  $O(1/u) = o(1)$.
\item For $\sqrt{u} < d \le \delta u$, each term is at most $(C\delta^2)^d \le 2^{-d}$, whose
  sum is at most $2^{-\sqrt{u}+1} = o(1)$.
\end{itemize}
Thus, with probability $1 - o(1)$, every nonzero vector in $K$ has Hamming weight strictly
greater than $\delta u$. The algorithm verifies this minimum-distance property explicitly by
enumerating all $2^{4u} = 2^{O(h)}$ vectors (or all combinations of basis vectors of $K$) and
outputs $\bot$ if it fails.

By Gaussian elimination on the parity-check matrix (in time $\poly(h)$), select a set of at
least $2u$ free coordinates. For any address $x \in \{0,1\}^h$, define $w(x) \in K$ to be the
unique kernel vector whose first $h$ free coordinates equal $x$ and whose remaining free
coordinates are $0$. Because $w(x) + w(x') \in K \setminus \{0\}$ for distinct $x, x'$, any two
distinct $w(x), w(x')$ differ in more than $\delta u$ of the $4u$ coordinates, i.e., in more
than a $\delta/4$ fraction of coordinates.

Next, fix an absolute constant integer $D \ge 1$ such that $(1 - \delta/4)^D \le 2^{-40}$.
Independently for each coordinate $i \in [q]$, sample $D$ indices from $[4u]$ uniformly and
independently with replacement, and define the $i$-th symbol $\mathrm{Enc}(x)_i \in \{0,1\}^D$
to be the tuple of bits of $w(x)$ at those $D$ indices. For any fixed pair of distinct
addresses $x \ne x'$, the probability that $\mathrm{Enc}(x)_i = \mathrm{Enc}(x')_i$ at a given
coordinate $i$ is at most $(1 - \delta/4)^D \le 2^{-40}$. By a union bound over all $\binom{2^h}{2} < 2^{2h}$
unordered pairs $\{x, x'\}$ and all $\binom{q}{h}$ subsets of $h$ coordinates, the probability
that some distinct pair agrees on at least $h$ coordinates is at most
\[
  2^{2h} \binom{32h}{h} 2^{-40h} \le 2^{2h} (32e)^h 2^{-40h} < 2^{-31h} = o(1),
\]
since $2 + \log(32e) < 8.45$. The algorithm checks all pairs of addresses in time
$O(2^{2h} q D) = 2^{O(h)}$ and outputs $\bot$ if any violation occurs.

Finally, to verify $(x, w)$ and compute $\mathrm{Enc}(x)$ in linear circuit size, we do not
need to perform Gaussian elimination inside the circuit: the witness $w \in \{0,1\}^{4u}$ is
supplied as input, and the circuit simply checks that the first $h$ free coordinates of $w$
equal $x$, that the remaining free coordinates of $w$ are $0$, and that all $2u$ parity
equations hold (the total number of variable-equation incidences is at most $6 \cdot 4u = 24u$,
so all $2u$ parity checks require $O(u) = O(h)$ binary gates). Once $w = w(x)$ is verified,
each symbol of $\mathrm{Enc}(x)$ is read directly from its $D$ designated wires of $w$. Thus
the entire checking and symbol-extraction circuit has size $O(h)$.
\end{proof}

\subsection{Sampling a hard function and programming its banks}\label{sec:rand-program}

Let $h \ge h_0$ be large enough for Lemmas~\ref{lem:rand-packing} and~\ref{lem:rand-code},
with $q = 32h$, $W = 2^h$, and $\Sigma = \{0,1\}^D$. Sample a Boolean function
$F\colon\{0,1\}^q \to \{0,1\}$ uniformly at random subject to $F(0^q) = 0$. (Fixing $F(0^q)=0$
gives a known zero point for the guard mechanism in Section~\ref{sec:rand-guards}.) We query
the $\MFSP$ oracle to test whether $L(F) \le 2^{20h}$, and output $\bot$ if the answer is yes.

To verify that this certification succeeds with probability $1 - o(1)$, observe that there are
only $2$ constant functions and at most $(16q)^v$ constant-free De Morgan formulas of size $v$
on $q$ variables: the number of rooted ordered binary trees with $v$ leaves is the Catalan
number $C_{v-1} < 4^v$, each of the $v-1$ internal nodes has $2$ gate choices ($\land$ or
$\lor$), and each of the $v$ leaves has $2q$ literal choices, yielding at most
$4^v \cdot 2^{v-1} \cdot (2q)^v < (16q)^v$ formulas. Summing over $1 \le v \le 2^{20h}$ gives
at most $2 + 2^{20h}(16q)^{2^{20h}} = 2^{O(h 2^{20h})} = 2^{o(2^{32h})}$ functions among the
$2^{2^q - 1}$ candidates with $F(0^q)=0$. Hence $\Pr[L(F) \le 2^{20h}] = o(1)$.

Now fix a certified function $F$ with $L(F) > 2^{20h}$ (hence non-constant) and a valid code
$\mathrm{Enc}\colon\{0,1\}^h \to \Sigma^q$ from Lemma~\ref{lem:rand-code}. Replace each of
the $q$ variable names $v_i$ ($i \in [q]$) by a \emph{bank} of $K_{\mathrm{bank}} = 2 + 2|\Sigma| = 2 + 2^{D+1}$
Boolean input variables:
\[
  \mathbf{v}_i = \big(v_{i,\mathrm{zero}},\; v_{i,\mathrm{one}},\;
    (v_{i,a}^+, v_{i,a}^-)_{a\in\Sigma}\big).
\]
Notice that $K_{\mathrm{bank}} = O(1)$, so the total number of variables across all $q$ banks
is $q K_{\mathrm{bank}} = O(h)$. We distinguish two kinds of inputs to the banks:
\begin{itemize}
\item \textbf{Diagonal input} for $z \in \{0,1\}^q$: every variable in bank $\mathbf{v}_i$ is
  set equal to the single bit $z_i$.
\item \textbf{Read input} for an address $x \in \{0,1\}^h$: in bank $\mathbf{v}_i$, set
  $v_{i,\mathrm{zero}} = 0$, $v_{i,\mathrm{one}} = 1$, and for every symbol $a \in \Sigma$,
  set $v_{i,a}^+ = \mathbf{1}[\mathrm{Enc}(x)_i = a]$ and
  $v_{i,a}^- = 1 - \mathbf{1}[\mathrm{Enc}(x)_i = a]$.
\end{itemize}

\begin{lemma}[Programming minimum formulas via banks]\label{lem:rand-program}
Suppose $F\colon\{0,1\}^q\to\{0,1\}$ satisfies $L(F) > 2^{20h}$ and $\mathrm{Enc}$ satisfies
Lemma~\ref{lem:rand-code}(1). Then for every target labeling $\alpha\colon\{0,1\}^h\to\{0,1\}$,
there exists a De Morgan formula $\Phi_\alpha$ over the $q$ banks $\mathbf{v}_1,\dots,\mathbf{v}_q$
of size $L(\Phi_\alpha) = L(F)$ such that:
\begin{enumerate}
\item on every diagonal input $z \in \{0,1\}^q$, $\Phi_\alpha$ evaluates to $F(z)$; and
\item on every read input for $x \in \{0,1\}^h$, $\Phi_\alpha$ evaluates to $\alpha(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $T$ be any constant-free minimum-size De Morgan formula for $F$ (so $T$ has $L(F)$ leaves).
We construct $\Phi_\alpha$ simply by replacing each leaf occurrence of a literal $v_i$ or
$\neg v_i$ in $T$ by a chosen variable from bank $\mathbf{v}_i$, preserving the sign (positive
or negated) of that leaf. On any diagonal input $z$, every variable in bank $\mathbf{v}_i$
equals $z_i$, so every leaf evaluates to the same literal value as in $T$; hence $\Phi_\alpha$
computes $F(z)$ on all diagonal inputs, regardless of which bank members are chosen.

On read inputs, bank $\mathbf{v}_i$ contains both constants ($0$ and $1$) and both polarities
of the indicator $\mathbf{1}[\mathrm{Enc}(x)_i = a]$ for every $a \in \Sigma$. Consequently,
regardless of whether a leaf of $T$ labeled by variable $v_i$ is positive or negated, we can
independently program that leaf on read inputs to evaluate to $0$, to $1$, to
$\mathbf{1}[\mathrm{Enc}(x)_i = a]$, or to $\mathbf{1}[\mathrm{Enc}(x)_i \ne a]$.

By Lemma~\ref{lem:rand-packing}, $T$ contracts either to an $\OR$ of $W$ terms or to an $\AND$
of $W$ clauses. We program all discarded leaves of the contraction to their required neutral
constants on read inputs.
\begin{itemize}
\item If $T$ contracts to an $\OR$ of $W = 2^h$ terms, assign each address $x \in \{0,1\}^h$
  its own term $t_x$, which is an $\AND$ of $h$ leaves with distinct variable names
  $i_1,\dots,i_h \in [q]$. If $\alpha(x) = 1$, program the leaf for $i_j$ in $t_x$ to compute
  $\mathbf{1}[\mathrm{Enc}(\cdot)_{i_j} = \mathrm{Enc}(x)_{i_j}]$. By
  Lemma~\ref{lem:rand-code}(1), no other address $x' \ne x$ agrees with $\mathrm{Enc}(x)$ on
  all $h$ distinct coordinates $i_1,\dots,i_h$, so $t_x$ evaluates to $1$ on read input $x$
  and to $0$ on all other read inputs. If $\alpha(x) = 0$, program one leaf of $t_x$ to $0$,
  so $t_x$ is identically $0$ on read inputs. The $\OR$ of the $W$ terms therefore computes
  $\alpha(x)$ on every read input $x$.
\item If $T$ contracts to an $\AND$ of $W$ clauses, assign each address $x \in \{0,1\}^h$ its
  own clause $c_x$ on $h$ distinct coordinates $i_1,\dots,i_h$. If $\alpha(x) = 0$, program
  the leaf for $i_j$ in $c_x$ to compute $\mathbf{1}[\mathrm{Enc}(\cdot)_{i_j} \ne \mathrm{Enc}(x)_{i_j}]$;
  then $c_x$ evaluates to $0$ on $x$ and to $1$ on every $x' \ne x$. If $\alpha(x) = 1$,
  program one leaf of $c_x$ to $1$. The $\AND$ of the $W$ clauses then computes $\alpha(x)$.
\end{itemize}
Since $\Phi_\alpha$ has $L(F)$ leaves, $L(\Phi_\alpha) \le L(F)$; conversely, identifying all
variables within each bank recovers $F$ by~(1), so $L(\Phi_\alpha) \ge L(F)$. Note that this
argument proves the existence of $\Phi_\alpha$ of size $L(F)$ without ever requiring the
reduction to find $T$ or its contraction.
\end{proof}

\subsection{Guarded copies and consistency testing}\label{sec:rand-guards}

We now reduce an $m$-clause $\ThreeSAT$ instance $\varphi$ ($m \ge 2$) to a partial Boolean
function $\gamma$ built from $16$ guarded copies of the bank construction. First, eliminate
empty clauses directly (if $\varphi$ has an empty clause, immediately reject), repeat literals
in clauses of width $1$ or $2$ so every clause has exactly $3$ literals, and rename the used
variables to $\{1,\dots,n'\}$ with $n' \le 3m$.

Set $d = \lceil \log(3m+1) \rceil$ and $h = 1 + 3(d+1) = 3\log m + O(1)$, so that the number
of $h$-bit addresses is $W = 2^h$. Partition the $h$-bit address space into two regions by the
leading bit:
\begin{itemize}
\item \textbf{Variable addresses:} addresses of the form $0^{h-d} \circ \mathrm{bin}(j)$ for
  $j \in \{0,\dots,2^d-1\}$, storing the truth value of variable $j$ (unused indices are
  unconstrained).
\item \textbf{Clause-triple addresses:} addresses of the form
  $1 \circ (\sigma_1, j_1) \circ (\sigma_2, j_2) \circ (\sigma_3, j_3)$, where each
  $(\sigma_k, j_k) \in \{0,1\} \times \{0,1\}^d$ encodes a signed literal (sign bit $\sigma_k$
  and $d$-bit variable index $j_k$).
\end{itemize}
For every clause-triple address $x_{\mathrm{tr}}$, we \emph{pin} its bit value to $1$ if the
corresponding ordered triple of literals occurs as a clause in $\varphi$, and to $0$ otherwise.
For every triple $(\sigma_1,j_1,\sigma_2,j_2,\sigma_3,j_3)$, we impose the four-literal
disjunction
\begin{equation}\label{eq:four-lit}
  \ell_1 \lor \ell_2 \lor \ell_3 \lor \neg p_{\mathrm{tr}},
\end{equation}
where $\ell_k$ is the literal $(\sigma_k, j_k)$ evaluated at the variable address of $j_k$, and
$p_{\mathrm{tr}}$ is the bit at the clause-triple address $x_{\mathrm{tr}}$. Clearly this
system of pins and four-literal constraints on $\{0,1\}^W$ is satisfiable if and only if
$\varphi$ is satisfiable, and \emph{only the pin values depend on $\varphi$}; the set of
constraint locations depends solely on $m$.

To enforce these constraints inside a partial function, we create two groups of $8$ disjoint
copies of the $q$-bank variable set (for $16$ copies in total). Index the $8$ copies of each
group as $T_1,T_2,T_3,T_4,U_1,U_2,U_3,U_4$ (intended to represent four copies of the assignment
and four copies of its negation, with opposite polarity conventions in the two groups; we
include $T_4$ and $T'_4$ for symmetry between $T$- and $U$-copies). Give
each copy $i \in [16]$ two private Boolean \emph{guard} variables $B_i, C_i$. Let $V_{\mathrm{main}}$
denote the collection of all $16 q K_{\mathrm{bank}}$ bank variables and all $32$ guard
variables. (Additional auxiliary variables $V_{\mathrm{aux}}$ will be introduced in
Section~\ref{sec:rand-total} to index tests off the diagonal.)

On all inputs where all auxiliary variables in $V_{\mathrm{aux}}$ are $0$ and every copy's
banks are set to a diagonal input $z^{(i)} \in \{0,1\}^q$, prescribe the output for every
setting of the $32$ guard bits $(B_i, C_i)_{i=1}^{16}$ to be
\begin{equation}\label{eq:guard-diag}
  G_{\mathrm{diag}} = \bigwedge_{g=1}^{2} \;\bigvee_{i \in \text{group } g}
    \big(B_i \land (C_i \lor F(z^{(i)}))\big).
\end{equation}
Define the target leaf budget
\[
  A = 16 L(F) + 32.
\]
Figure~\ref{fig:guard-arch} illustrates the structure of~\eqref{eq:guard-diag}. The next lemma
shows that any De Morgan formula of size at most $A$ agreeing with~\eqref{eq:guard-diag} on
diagonal inputs must separate the $16$ copies cleanly even on non-diagonal (read) inputs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  gate/.style={draw,circle,minimum size=6.2mm,inner sep=1pt,font=\small},
  box/.style={draw,rounded corners=2pt,minimum width=1.65cm,minimum height=6.5mm,font=\footnotesize,align=center},
  edge/.style={-,thick}
]
  \node[gate] (root) at (0, 2.7) {$\land$};
  \node[gate] (g1) at (-3.8, 1.7) {$\lor$};
  \node[gate] (g2) at ( 3.8, 1.7) {$\lor$};
  \node[font=\footnotesize,above left=1pt and 3pt of g1] {Group 1 ($8$ copies)};
  \node[font=\footnotesize,above right=1pt and 3pt of g2] {Group 2 ($8$ copies)};

  \node[box] (c1) at (-5.6, 0.35) {$B_i \land (C_i \lor \Phi_i)$\\[-2pt]\scriptsize $T_1,\dots,T_4$};
  \node[box] (c2) at (-2.0, 0.35) {$B_i \land (C_i \lor \Phi_i)$\\[-2pt]\scriptsize $U_1,\dots,U_4$};
  \node[box] (c3) at ( 2.0, 0.35) {$B_i \land (C_i \lor \Phi_i)$\\[-2pt]\scriptsize $T'_1,\dots,T'_4$};
  \node[box] (c4) at ( 5.6, 0.35) {$B_i \land (C_i \lor \Phi_i)$\\[-2pt]\scriptsize $U'_1,\dots,U'_4$};

  \draw[edge] (root) -- (g1);
  \draw[edge] (root) -- (g2);
  \draw[edge] (g1) -- (c1);
  \draw[edge] (g1) -- (c2);
  \draw[edge] (g2) -- (c3);
  \draw[edge] (g2) -- (c4);
\end{tikzpicture}
\caption{The guarded $16$-copy architecture~\eqref{eq:guard-diag}. Setting $(B_i, C_i)=(1,0)$
activates copy $i$ on a read input, $(B_i, C_i)=(0,0)$ disables it, and $(B_i, C_i)=(1,1)$ with
zero banks forces its entire group to $1$.}
\label{fig:guard-arch}
\end{figure}

\begin{lemma}[Guard isolation]\label{lem:rand-guards}
Let $\Psi$ be any De Morgan formula over $V_{\mathrm{main}} \cup V_{\mathrm{aux}}$ that
agrees with~\eqref{eq:guard-diag} whenever $V_{\mathrm{aux}}=0$ and all banks are on diagonal
inputs. Then:
\begin{enumerate}
\item $\Psi$ has at least $A = 16 L(F) + 32$ leaves.
\item If $\Psi$ has exactly $A$ leaves (and is simplified to be constant-free), then $\Psi$
  contains no variable from $V_{\mathrm{aux}}$, each guard $B_i, C_i$ occurs exactly once
  (positively), and there exist $16$ pairwise disjoint subformulas $S_1,\dots,S_{16}$ of
  $\Psi$ such that each $S_i$ contains $C_i$ together with all $L(F)$ leaves from copy $i$'s
  banks (and no other variables), $\Psi$ computes
  \[
    \bigwedge_{g=1}^{2} \;\bigvee_{i \in \text{group } g} \big(B_i \land S_i\big)
  \]
  on \emph{all} inputs (including arbitrary non-diagonal read inputs), each restriction
  $\Phi_i := S_i|_{C_i=0}$ has size $L(F)$, and on diagonal zero banks with $C_i=1$ we have
  $S_i = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
To prove (1), set $V_{\mathrm{aux}} = 0$. For each copy $i \in [16]$, fix the banks of all
other copies $j \ne i$ to $0^q$, set the guards of copy $i$ to $(B_i, C_i) = (1, 0)$, set
$B_j = 0$ for every other copy $j$ in copy $i$'s group (disabling those copies), and set
$(B_k, C_k) = (1, 1)$ for one copy $k$ in the opposite group (forcing that group to $1$). Under
this restriction,~\eqref{eq:guard-diag} reduces to $F(z^{(i)})$ on diagonal inputs of copy $i$.
Identifying all variables within each bank of copy $i$ therefore yields a formula for $F$, so
$\Psi$ must contain at least $L(F)$ leaves from copy $i$'s banks.

Furthermore, when all banks and $V_{\mathrm{aux}}$ are fixed to $0$, we have $F(0^q)=0$, so
\eqref{eq:guard-diag} simplifies to $\bigwedge_{g=1}^2 \bigvee_{i \in \text{group } g} (B_i \land C_i)$.
Every one of the $32$ guard variables is essential in this function (for $B_i$ or $C_i$, set
its partner to $1$, disable all other copies in its group with $B_j=0$, and force the opposite
group with one pair $(1,1)$). Thus $\Psi$ contains at least one leaf for each of the $32$
guards, giving $L(\Psi) \ge 16 L(F) + 32 = A$.

Now suppose $L(\Psi) = A$ and $\Psi$ is constant-free. Then every lower bound above is tight:
$\Psi$ has zero leaves from $V_{\mathrm{aux}}$, exactly one leaf for each of the $32$ guards,
and exactly $L(F)$ leaves from copy $i$'s banks for each $i \in [16]$.

We next determine the tree structure on the $32$ guard leaves. Fix all bank variables to $0$.
Since $\bigwedge_{g=1}^2 \bigvee_{i\in\text{group } g} (B_i \land C_i)$ is monotone increasing
in all guards and each guard appears once, every guard leaf must be positive. Let $T_{\mathrm{grd}}$
be the binary tree obtained from $\Psi$ by keeping only nodes that have at least one guard leaf
in their subtree and suppressing unary nodes (nodes with only one guard-bearing child). Notice
that for any two distinct guard leaves $u, v$, we can fix all other $30$ guards so that the
restricted function on $(u, v)$ is either $u \land v$ (if $u, v$ are partners $\{B_i, C_i\}$ or
lie in opposite groups) or $u \lor v$ (if $u, v$ belong to distinct copies in the same group):
\begin{itemize}
\item For partners $\{B_i, C_i\}$, disable other copies in $i$'s group and force the opposite
  group; this yields $B_i \land C_i$.
\item For $u$ in copy $i$ and $v$ in copy $j \ne i$ of the same group, set the partner of $u$
  and the partner of $v$ to $1$, disable all remaining copies of that group, and force the
  opposite group; this yields $u \lor v$.
\item For $u$ in group $1$ and $v$ in group $2$, set their partners to $1$ and disable all
  other copies in both groups; this yields $u \land v$.
\end{itemize}
Under any such assignment, both $u$ and $v$ remain essential in $\Psi$, so every path between
$u$, $v$, and their lowest common ancestor (LCA) in $T_{\mathrm{grd}}$ must transmit its
active child without being forced to a constant. Consequently, the gate at $\mathrm{LCA}(u,v)$
in $T_{\mathrm{grd}}$ must be $\land$ whenever $u, v$ are partners or in opposite groups, and
$\lor$ whenever $u, v$ are in different copies of the same group.

This uniquely determines the hierarchical grouping of $T_{\mathrm{grd}}$:
\begin{itemize}
\item The root of $T_{\mathrm{grd}}$ cannot be $\lor$, because the graph of cross-group pairs
  (all of which require LCA gate $\land$) is connected on all $32$ guards, so any bipartition
  at the root crosses some cross-group pair. Hence the root is $\land$.
\item At an $\land$ root, no group can be split across the two subtrees, because within each
  group the graph of different-copy pairs (all requiring LCA gate $\lor$) is connected on all
  $16$ guards of that group. Thus one child of the root contains exactly group~$1$'s guards and
  the other contains exactly group~$2$'s guards.
\item Within a group's subtree, consider the node $w_i = \mathrm{LCA}(B_i, C_i)$, which is an
  $\land$ gate. No third guard $u$ of the same group can lie inside $w_i$'s subtree: if it did,
  $u$ would lie on one side of $w_i$ and its LCA with the partner on the other side would be
  $w_i$ (an $\land$ gate), contradicting that different-copy pairs within a group have LCA
  gate $\lor$. Therefore each $w_i$ contains only $B_i$ and $C_i$ among guard leaves, and all
  remaining internal nodes of $T_{\mathrm{grd}}$ within each group are $\lor$ gates.
\end{itemize}

Finally, we locate the bank leaves. Consider any diagonal input $(z^{(1)},\dots,z^{(16)})$
for the banks (not necessarily all-zero). For each copy $i$, the guard $B_i$ remains essential
in~\eqref{eq:guard-diag} even when we fix $C_i=1$ (disable other copies in $i$'s group and
force the opposite group; then~\eqref{eq:guard-diag} becomes $B_i \land (1 \lor F(z^{(i)})) = B_i$).
Look at the partner $\land$ node $w_i = \mathrm{LCA}(B_i, C_i)$ in the full tree $\Psi$.
Because $B_i$ is essential at every diagonal setting of the banks, the child of $w_i$
containing $B_i$ must evaluate to $B_i$ (i.e., transmit $B_i$), and the other child of $w_i$
(call it $S_i$, which contains $C_i$ and no other guard) must evaluate to a function that does
not kill $B_i$ when $C_i = 1$; since $S_i$ contains $C_i$ positively once, on any diagonal bank
setting $S_i$ evaluates either to $C_i$ or to the constant $1$.

We claim that on every diagonal bank setting, $S_i$ evaluates to $1$ if and only if
$F(z^{(i)}) = 1$. Indeed, let $\sigma$ be the setting of the other $30$ guards that disables
every $j \ne i$ in copy $i$'s group ($B_j = 0$) and forces the opposite group to $1$. Under
$\sigma$,~\eqref{eq:guard-diag} simplifies to $B_i \land (C_i \lor F(z^{(i)}))$. Setting
$C_i = 1$ leaves $B_i$ essential, so the path from $w_i$ to the root transmits $w_i$. Because
neither $B_i$ nor $C_i$ appears outside $w_i$'s subtree, that path continues to transmit $w_i$
for both $C_i = 0$ and $C_i = 1$. Setting $B_i = 1$ under $\sigma$ therefore makes $\Psi$
agree identically with $S_i$, yielding $S_i = C_i \lor F(z^{(i)})$ on every diagonal bank
setting.

Restricting $S_i$ by setting $C_i = 0$ therefore produces a formula $\Phi_i$ that computes
$F(z^{(i)})$ on all diagonal inputs of copy $i$ (even after fixing all other copies' banks to
$0$). Hence $S_i$ must contain at least $L(F)$ leaves from copy $i$'s banks. Because the $16$
subtrees $S_1,\dots,S_{16}$ are pairwise disjoint and $\Psi$ contains only $16 L(F)$ bank
leaves in total, \emph{every} bank leaf of copy $i$ lies inside $S_i$, and no bank leaf lies
outside $\bigcup_{i=1}^{16} S_i$ or inside any $S_j$ for $j \ne i$. Together, the $16 L(F)$
bank leaves and $16$ guard leaves $C_i$ inside $\bigcup_{i=1}^{16} S_i$ plus the $16$ guard
leaves $B_i$ outside account for all $A = 16 L(F) + 32$ leaves of the constant-free formula
$\Psi$. Hence outside $\bigcup_{i=1}^{16} S_i$, the tree $\Psi$ contains only the $16$ leaves
$B_i$ and the guard gates determined above, with no other leaves anywhere along those paths.
Thus on \emph{every} input (diagonal or non-diagonal), $\Psi$ computes
\[
  \bigwedge_{g=1}^{2} \;\bigvee_{i \in \text{group } g} \big(B_i \land S_i\big).
\]
Moreover, $\Phi_i := S_i|_{C_i=0}$ uses only the $L(F)$ bank leaves of copy $i$, and on
diagonal zero banks with $C_i=1$ we have $S_i = 1$ because $S_i$ transmits $C_i$ when
$F(0^q) = 0$.
\end{proof}

We can now specify the off-diagonal consistency, clause, and pin tests on the $16$ copies.
To \emph{activate} a copy $i$ on an address $x \in \{0,1\}^h$, set its guards to
$(B_i, C_i) = (1, 0)$ and set its banks to the read input for $x$; by
Lemma~\ref{lem:rand-guards}, copy $i$ then outputs the Boolean value $\alpha_i(x) \in \{0,1\}$
computed by $\Phi_i$ on read input $x$. To \emph{disable} a copy $i$, set $(B_i, C_i) = (0, 0)$
and set its banks to $0$. To \emph{force} a group to $1$, set one copy in that group to
$(B_i, C_i) = (1, 1)$ with zero banks (and disable the rest of that group).

Denote the $8$ copies of group~$1$ by $T_1,\dots,T_4, U_1,\dots,U_4$ and the $8$ copies of
group~$2$ by $T'_1,\dots,T'_4, U'_1,\dots,U'_4$. We prescribe the following test list:
\begin{enumerate}
\item \textbf{Within-group covering tests:} For every address $x \in \{0,1\}^h$ and every pair
  $(a, b) \in [4] \times [4]$:
  \begin{itemize}
  \item activate $T_a$ and $U_b$ in group~$1$ at address $x$, force group~$2$ to $1$, disable
    all other copies, and prescribe output $1$ (enforcing $T_a(x) \lor U_b(x) = 1$);
  \item symmetrically, activate $T'_a$ and $U'_b$ in group~$2$ at address $x$, force group~$1$
    to $1$, disable all other copies, and prescribe output $1$ (enforcing
    $T'_a(x) \lor U'_b(x) = 1$).
  \end{itemize}
\item \textbf{Cross-group complementarity tests:} For every address $x \in \{0,1\}^h$ and
  every $a \in [4]$:
  \begin{itemize}
  \item activate $T_a$ (group~$1$) and $T'_a$ (group~$2$) at address $x$, disable all other
    copies, and prescribe output $0$ (enforcing $T_a(x) \land T'_a(x) = 0$);
  \item activate $U_a$ (group~$1$) and $U'_a$ (group~$2$) at address $x$, disable all other
    copies, and prescribe output $0$ (enforcing $U_a(x) \land U'_a(x) = 0$).
  \end{itemize}
\item \textbf{Clause tests:} For every clause-triple address
  $x_{\mathrm{tr}} = 1 \circ (\sigma_1, j_1) \circ (\sigma_2, j_2) \circ (\sigma_3, j_3)$
  with corresponding variable addresses $x_1, x_2, x_3$: in group~$1$, for each $k \in \{1,2,3\}$
  activate $T_k$ at $x_k$ if $\sigma_k = 1$ (positive literal) or $U_k$ at $x_k$ if $\sigma_k = 0$
  (negative literal), and activate $U_4$ at $x_{\mathrm{tr}}$; force group~$2$ to $1$, disable
  all other copies, and prescribe output $1$. This enforces~\eqref{eq:four-lit}.
\item \textbf{Pin tests:} For every clause-triple address $x_{\mathrm{tr}}$, activate $T_1$
  alone in group~$1$ at $x_{\mathrm{tr}}$, force group~$2$ to $1$, disable all other copies,
  and prescribe output $1$ if the triple occurs in $\varphi$ and $0$ otherwise.
\end{enumerate}

Let us verify soundness and completeness of this test list at leaf budget $A$:
\begin{itemize}
\item \textbf{Soundness:} Suppose a formula $\Psi$ of size $A$ satisfies the diagonal
  condition~\eqref{eq:guard-diag} and all tests above. By Lemma~\ref{lem:rand-guards}, the $16$
  subformulas $\Phi_i$ produce well-defined Boolean labelings $T_a, U_a, T'_a, U'_a\colon\{0,1\}^h\to\{0,1\}$.
  Fix any address $x \in \{0,1\}^h$. From $T_a(x) \lor U_b(x) = 1$ for all $a, b \in [4]$,
  either $T_a(x) = 1$ for all $a \in [4]$ or $U_b(x) = 1$ for all $b \in [4]$. The same
  dichotomy holds in group~$2$. By the cross-group tests $T_a(x) \land T'_a(x) = 0$ and
  $U_a(x) \land U'_a(x) = 0$, the two groups cannot both have all-$1$ $T$-copies or both have
  all-$1$ $U$-copies. Hence one group has $T_1(x)=\dots=T_4(x)=1$ and $U_1(x)=\dots=U_4(x)=0$,
  while the other has the exact opposite values. In particular, in group~$1$, the four $T_a$
  agree on a single Boolean value $\alpha(x)$ and the four $U_a$ all equal $\neg\alpha(x)$.
  The pin tests force $\alpha(x_{\mathrm{tr}})$ to match the occurrence bit of each triple in
  $\varphi$, and the clause tests force~\eqref{eq:four-lit} for every triple. Thus $\alpha$
  yields a satisfying assignment for $\varphi$.
\item \textbf{Completeness:} Conversely, if $\varphi$ is satisfiable, let $\alpha\colon\{0,1\}^h\to\{0,1\}$
  be the corresponding labeling of variable addresses and pin addresses. Apply
  Lemma~\ref{lem:rand-program} to obtain $L(F)$-leaf formulas computing $\alpha$ (used for
  $T_1,\dots,T_4$ and $U'_1,\dots,U'_4$) and $\neg\alpha$ (used for $U_1,\dots,U_4$ and
  $T'_1,\dots,T'_4$), and substitute them into~\eqref{eq:guard-diag}. The resulting formula
  has size $16 L(F) + 32 = A$ and satisfies~\eqref{eq:guard-diag} and every test.
\end{itemize}

\subsection{Linear-size star indicator, totalization, and query bounds}\label{sec:rand-total}

To keep the arity $r$ of the totalized function $O(h)$, we encode the partial function $\gamma$
using auxiliary inputs $V_{\mathrm{aux}}$ whose validity can be checked by a De Morgan formula
of size $O(h)$, so that Lemma~\ref{lem:ilango-extend} adds only $O(h)$ new variables.

Specifically, $V_{\mathrm{aux}}$ consists of:
\begin{itemize}
\item a single \emph{mode bit} $\mu \in \{0,1\}$;
\item a \emph{test descriptor} of $O(h)$ bits specifying the test type (within-group,
  cross-group, clause, or pin), the copy indices $(a, b)$ or $a$ where applicable, and the
  relevant $h$-bit address $x$ or clause-triple $x_{\mathrm{tr}}$ (padded with zeros to fixed
  length);
\item the $16$ code witnesses $w_1,\dots,w_{16} \in \{0,1\}^{4u}$ for the $16$ copies (for
  inactive copies, $w_i = w(0^h)$); and
\item a \emph{gate transcript} containing one bit per gate of a fixed bounded fan-in circuit
  $C_{\mathrm{chk}}$ of size $O(h)$ described below.
\end{itemize}

Define the partial function $\gamma$ on $V_{\mathrm{main}} \cup V_{\mathrm{aux}}$ as follows:
\begin{itemize}
\item \textbf{Mode $\mu = 0$ (diagonal rows):} If all other bits of $V_{\mathrm{aux}}$ are $0$
  and every bank in $V_{\mathrm{main}}$ has all $K_{\mathrm{bank}}$ bits equal, set $\gamma$
  to the diagonal value~\eqref{eq:guard-diag}. Otherwise set $\gamma = \star$.
\item \textbf{Mode $\mu = 1$ (test rows):} Let $C_{\mathrm{chk}}$ be the deterministic bounded
  fan-in circuit that verifies descriptor formatting (including zero padding), derives the
  prescribed guard bits and address fields for all $16$ copies from the descriptor (for a
  clause test, the triple directly provides the three variable addresses, their signs, and the
  pin address; for inactive copies, the address is $0^h$), runs the $O(h)$-size code-checking
  circuit of Lemma~\ref{lem:rand-code}(2) on each of the $16$ pairs (address, $w_i$), computes
  the symbol-equality indicators $\mathbf{1}[\mathrm{Enc}(x)_j = a]$ by constant-size
  comparisons over the constant alphabet $\Sigma = \{0,1\}^D$, and checks that all bank and
  guard bits in $V_{\mathrm{main}}$ match the prescribed read, disabled, or forcing settings.
  Because there are $16$ copies, $q = 32h$ banks per copy, and $|\Sigma| = O(1)$, the circuit
  $C_{\mathrm{chk}}$ has $O(h)$ bounded fan-in gates. On an input with $\mu = 1$, if the
  transcript bits satisfy every local gate equation of $C_{\mathrm{chk}}$ and the output gate
  accepts, set $\gamma$ to the prescribed answer of the test identified by the descriptor
  (namely $1$ for within-group and clause tests, $0$ for cross-group tests, and the
  $\varphi$-occurrence bit of $x_{\mathrm{tr}}$ for pin tests); otherwise set $\gamma = \star$.
\end{itemize}

Note two properties of $\gamma$. First, distinct tests have distinct descriptors, so
no two tests ever specify conflicting values on the same input row, and every test has a
unique valid witness and transcript in mode $\mu = 1$. Second, pin answers are written only
into the output entries of $\gamma$ and never into $C_{\mathrm{chk}}$.

Let $H = H_\gamma$ be the star indicator of $\gamma$. An input is non-$\star$ if and only if
either (i) $\mu = 0$, all remaining bits of $V_{\mathrm{aux}}$ are $0$, and within each of the
$16q$ banks every adjacent pair of bits is equal, or (ii) $\mu = 1$, every local gate equation
of $C_{\mathrm{chk}}$ holds (each equation has constant arity, hence constant De Morgan formula
size), and the output gate is $1$. Taking the conjunction of these $O(h)$ constant-size checks
in each mode, combining the two modes with $\mu$, and complementing by De Morgan's laws yields
an explicit De Morgan formula for $H$ of size $b_0 = O(h)$ (increasing $b_0$ by $1$ if needed
so $b_0 \ge 1$). Thus $L(H) \le b_0 = O(h)$.

By Lemma~\ref{lem:rand-guards}, no formula agreeing with $\gamma$ can have fewer than $A$
leaves, and at budget $A$ no variable from $V_{\mathrm{aux}}$ can appear. Combining this with
Section~\ref{sec:rand-guards} gives
\begin{equation}\label{eq:gamma-equiv}
  L(\gamma) \ge A, \qquad\text{and}\qquad L(\gamma) = A \iff \varphi \text{ is satisfiable}.
\end{equation}

Let $g$ be the completion of $\gamma$ obtained by setting all $\star$ entries to $0$, and form
the total function $E$ on $V_{\mathrm{main}} \cup V_{\mathrm{aux}} \cup Y \cup Z$ (where
$|Y| = |Z| = b_0$) via~\eqref{eq:extend-def}. No constant agrees with $\gamma$ (because
\eqref{eq:guard-diag} takes both values $0$ and $1$ on diagonal inputs), and $b_0 \ge L(H) \ge \min\{L(H), L(\gamma)\}$.
Therefore Lemma~\ref{lem:ilango-extend} applies and yields
\[
  L(E) = L(H) + L(\gamma) + 2b_0.
\]
Hence, by~\eqref{eq:gamma-equiv}, $\varphi$ is satisfiable if and only if
\begin{equation}\label{eq:E-equiv}
  L(E) \le A + L(H) + 2b_0 = 16 L(F) + 32 + L(H) + 2b_0.
\end{equation}

Let $r$ be the total number of variables of $E$; since $|V_{\mathrm{main}}| = O(h)$,
$|V_{\mathrm{aux}}| = O(h)$, and $2b_0 = O(h)$, we have $r = O(h) = O(\log m)$. Pad $F$ and
$H$ with ignored variables so that $F$, $H$, and $E$ all have common arity $r$ (padding with
ignored variables preserves $L$ by restriction).

\paragraph{Checking the query threshold range.}
Set $S_{\max} = 16 q 2^q + 32 + 3b_0$. Every $q$-variable function has a DNF of size at most
$q 2^q$, so $L(F) \le q 2^q$, and by construction $L(H) \le b_0$. Thus
$L(F)$, $L(H)$, and the decision threshold $16 L(F) + 32 + L(H) + 2b_0$ in~\eqref{eq:E-equiv},
as well as the hardness certification threshold $2^{20h} < 2^q$, all lie in $[1, S_{\max}]$.
We verify that $S_{\max} \le \lfloor r 2^{r/32} \rfloor$: the inputs of $E$ include the
$16q(2 + 2^{D+1})$ bank inputs of $\gamma$ together with the $2b_0$ totalization inputs. Since
$D \ge 1$, we have $2 + 2^{D+1} \ge 6$, so $r \ge 96q + 2b_0$. Therefore
\[
  \lfloor r 2^{r/32} \rfloor \ge (96q + 2b_0)\,2^{3q} > 16q 2^q + 32 + 3b_0 = S_{\max}
\]
for all $q \ge 1$.

In a single nonadaptive trial, after running Lemma~\ref{lem:rand-code} (aborting and outputting
$\bot$ if the code check fails), the reduction samples $F$ (aborting with $\bot$ if $F$ is
constant), constructs the truth tables of $F$, $H$, and $E$ (each of length
$N = 2^r = 2^{O(h)} = \poly(m)$), and queries the \MFSP{} oracle on $(F, s)$, $(H, s)$, and
$(E, s)$ for every integer $1 \le s \le S_{\max}$. Note that $H$ and $E$ are always
non-constant (in mode $\mu = 0$, $H = 0$ on diagonal inputs and $H = 1$ on non-diagonal
inputs, while $E$ takes both values on diagonal rows when $Y = 0$ and $\OR(Z) = 1$), so
$L(H), L(E) \ge 1$ lie inside $[1, S_{\max}]$. Since $S_{\max} \le \lfloor r 2^{r/32} \rfloor = \poly(m)$ and each truth
table is built in time $2^{O(h)} = \poly(m)$, the entire trial runs in worst-case time
$\poly(m)$ and makes $\poly(m)$ nonadaptive queries. Given exact answers, the trial checks
whether $L(F) > 2^{20h}$ (outputting $\bot$ if not), reads off the exact values of $L(F)$ and
$L(H)$ from the query answers, and accepts $\varphi$ if and only if the query
$(E, 16 L(F) + 32 + L(H) + 2b_0)$ returns yes.

\subsection{Completing the proofs of Theorem~\ref{thm:hard-rand} and Corollary~\ref{cor:hard-rand}}\label{sec:rand-transfers}

By Lemma~\ref{lem:rand-code} and Section~\ref{sec:rand-program}, the probability that a
single trial outputs $\bot$ is $o(1)$ as $m \to \infty$. Handle all bounded-size instances
(below a fixed constant threshold $m_0$) directly by brute force so that the failure
probability of a single trial is at most $1/6$ for all $m \ge 2$.

\begin{proof}[Proof of Theorem~\ref{thm:hard-rand}]
The single-trial algorithm constructed in Sections~\ref{sec:rand-packing}--\ref{sec:rand-total}
runs in worst-case $\poly(m)$ time, issues $\poly(m)$ nonadaptive queries of arity
$r = O(\log m)$ and thresholds $1 \le s \le \lfloor r 2^{r/32} \rfloor$, and given exact
answers either decides $\varphi$ correctly or outputs $\bot$ with probability at most $1/6$.
\begin{itemize}
\item Repeating independent trials until the first trial that does not output $\bot$ yields a
  Las Vegas (zero-error) adaptive Turing reduction whose expected number of trials is at most
  $6/5$, hence running in expected $\poly(m)$ time.
\item Running a single trial and outputting ``no'' whenever the trial outputs $\bot$ yields a
  worst-case $\poly(m)$-time nonadaptive Turing reduction with one-sided error: on
  unsatisfiable instances it never accepts (zero false positives), and on satisfiable
  instances it rejects with probability at most $1/6$.
\end{itemize}
Because every language in $\NP$ reduces deterministically in polynomial time to \ThreeSAT{}
(by encoding a polynomial-time verifier as a polynomial-size circuit, assigning a variable to
each wire, forbidding invalid gate tuples by width-$3$ clauses, pinning the output wire, and
padding with dummy tautological clauses if $m < 2$), the same reductions apply to every
language in $\NP$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:hard-rand}]
Fix any real $b \ge 1$ and any language $L_0 \in \NP$. Reducing an input of length $n$ to an
equivalent \ThreeSAT{} instance of $m = \poly(n)$ clauses (with $m \ge 2$) gives queries of
arity $r = O(\log(2m)) = O(\log n)$, so a solver running in time
$2^{O((\log N)^b)} = 2^{O(r^b)}$ answers each query in time $2^{O((\log n)^b)}$.
\begin{itemize}
\item If the \MFSP{} solver is deterministic (exact), plugging it into the Las Vegas adaptive
  reduction gives a zero-error algorithm for $L_0$ with expected running time
  $\poly(n) \cdot 2^{O((\log n)^b)} = 2^{O((\log n)^b)}$, proving $L_0 \in \calZ_b$.
\item If the \MFSP{} solver has two-sided error at most $1/3$, plug it into the single
  nonadaptive trial (returning ``no'' on $\bot$) and amplify each of the $M_{\mathrm{q}} = \poly(m)$
  queries independently by taking the majority vote of $O(\log(2m))$ runs. By a Chernoff bound
  and a union bound, the probability that any query is answered incorrectly is at most $1/6$.
  Combining this with the trial failure probability of at most $1/6$ gives total two-sided
  error at most $1/3$ in worst-case time $\poly(n)\log(2m) \cdot 2^{O((\log n)^b)} = 2^{O((\log n)^b)}$,
  proving $L_0 \in \calB_b$.
\end{itemize}
Setting $b = 1$ yields $\MFSP \in \Pcls \implies \NP \subseteq \ZPP$ and
$\MFSP \in \BPP \implies \NP \subseteq \BPP$.
\end{proof}

\section{Deterministic Single-Threshold Hardness under Weak ETH}\label{sec:hard-det}

In this section we prove our companion deterministic hardness result,
Theorem~\ref{thm:hard-det}, and deduce Corollary~\ref{cor:disjunctive}: for every fixed
rational $a > 2$ and every real $1 \le b < a$, assuming Weak ETH, total De Morgan \MFSP{}
cannot be solved in deterministic time $2^{O((\log N)^b)}$, even when restricted to the single
polynomial threshold $s = r^a$ on arities $r = 2^j$ where $j$ is a positive multiple of the
denominator of $a$ (in lowest terms).

Throughout this section, fix a rational $a > 2$, let $j$ range over positive multiples of the
denominator of $a$ in lowest terms, and set $r = 2^j$ and $S = r^a$. All asymptotic notation
may depend on $a$, and we assume $j$ is sufficiently large (bounded sizes are handled by brute
force).

Unlike the randomized reduction of Section~\ref{sec:hard-rand}, we cannot sample a random hard
function $F$ without losing determinism. Instead, we find a hard $q$-variable function $g$
\emph{deterministically} by exhaustive search over a tiny truth table of size
$k = 2^q = \Theta(r^{a-2} j^4) \ll S$, and then amplify its formula complexity by composing
$g$ with disjoint block parities (following Andreev~\cite{Andreev87}) at two different block
lengths:
\begin{itemize}
\item At the smaller block length $h_0 = \lfloor r/(q j^2) \rfloor$, the composed function
  $F = G_{h_0}$ has $L(F) = O(S/j)$, yet any minimum tree for $F$ can be programmed to realize
  arbitrary Boolean labelings on $\omega(S/j^{14})$ addresses
  (Sections~\ref{sec:det-macro}--\ref{sec:det-amplify}).
\item At the larger block length $H_0 = \lfloor r/(10q) \rfloor$, the composed function
  $G_{H_0}$ has $L(G_{H_0}) > S$, supplying a sequence of prefix functions whose formula sizes
  cross $S$ with bounded step size $J = O(r^2/j)$ and allow exact comparison of two unknown
  optima at the single threshold $S$ (Section~\ref{sec:det-compare}).
\end{itemize}
In between, a $12$-copy guard gadget (Section~\ref{sec:det-guards}) and a fixed-topology
Bene\v{s} routing network~\cite{Benes64} (Section~\ref{sec:det-routing}) encode an $m$-clause
\ThreeSAT{} instance into two total functions $E_0, E$ with identical star indicator $H$,
whose optimal sizes agree if and only if the instance is satisfiable.

\subsection{Programmable macro trees from random restrictions}\label{sec:det-macro}

In this subsection we work with constant-free De Morgan formula trees whose leaves can later
be programmed independently with constants or literals over an address variable set. As in
Section~\ref{sec:rand-packing}, a contraction discards one child of an internal gate by
assigning constants to its leaves that make it neutral for the parent gate.

Fix an integer $t \ge 2$. Call a subtree of a formula tree \emph{rich} if it can contract
either to an $\OR$ of $t$ $\AND$s of $t$ leaves each (a programmable width-$t$ DNF of $t$
terms) or to its dual, an $\AND$ of $t$ $\OR$s of $t$ leaves each (a programmable width-$t$
CNF of $t$ clauses). Binary parenthesizations are immaterial, and by padding with constants a
rich subtree can compute any DNF (or any CNF, depending on its type) of at most $t$ terms
(respectively, clauses) of width at most $t$.

A \emph{macro tree} is an ordinary binary $\AND/\OR$ tree each of whose leaves is designated
as either a programmable width-$t$ $t$-term DNF or a programmable width-$t$ $t$-clause CNF.
We say that a formula tree $T$ \emph{supplies} a macro tree $M$ if every independent
programming of the leaves of $M$ can be implemented by programming the leaves of $T$ (with
disjoint sets of leaves of $T$ implementing distinct leaves of $M$).

Let $\mathcal{R}_p$ denote the random restriction that independently keeps each variable live
with probability $p$ and otherwise sets it uniformly to $0$ or $1$. We use H\aa stad's
switching lemma for decision lists in the form proved by Rossman~\cite{Rossman21} (Theorem~4):
for any decision list testing conjunctions of width at most $t$ in order (with a default output
bit), the probability that the restricted function under $\mathcal{R}_p$ has decision-tree
depth at least $\Delta$ is at most $(C_0 p t)^\Delta$ for an absolute constant $C_0$. Setting
$p = c_0 / t$ for a sufficiently small absolute constant $c_0 > 0$ makes $C_0 p t \le 1/4$.
Since a decision tree of depth $\Delta$ converts directly into a De Morgan formula of size at
most $2(2^\Delta - 1)$ by branching on the queried variable at each node, summing over
$\Delta \ge 0$ shows that every width-$t$ decision list (and in particular every width-$t$ DNF
or CNF) satisfies
\begin{equation}\label{eq:dl-shrink}
  \E\big[L(f|_{\mathcal{R}_p})\big] = O(1).
\end{equation}

\begin{lemma}[Extracting a macro tree]\label{lem:det-macro}
Let $t \ge 2$ and $p = c_0/t$ as above. Every constant-free De Morgan formula tree $T$
computing a function $f$ supplies a macro tree with $K \ge 0$ leaves such that
\[
  \E\big[L(f|_{\mathcal{R}_p})\big] \le O(t^3)(K + 1).
\]
(When $K = 0$, the macro tree is empty and no programming assertion is made.)
\end{lemma}

\begin{proof}
For each node $x$ of $T$, let $\alpha_x$ (respectively, $\beta_x$) be the maximum number of
leaves that the subtree at $x$ can contract to in a single $\AND$ (respectively, a single
$\OR$), counting a single leaf as $1$. At an $\AND$ gate, $\alpha$ adds across the two
children and $\beta$ takes the maximum; at an $\OR$ gate, $\beta$ adds and $\alpha$ takes the
maximum. Distributing $\AND$ over $\OR$ shows that the subtree at $x$ computes a DNF of width
at most $\alpha_x$ (with no bound on the number of terms) and dually a CNF of width at most
$\beta_x$.

Consider any downward path in $T$ from a node to a designated descendant (a ``hole'' $z$). Call
an $\OR$ step on this path \emph{exceptional} if its side child $y$ satisfies $\alpha_y \ge t$,
and call an $\AND$ step \emph{exceptional} if its side child $y$ satisfies $\beta_y \ge t$.
Along a contiguous run of non-exceptional steps, every $\OR$ side child computes a DNF of width
less than $t$ and every $\AND$ side child computes a CNF of width less than $t$. Reading the
run from top to bottom therefore expresses the run, for each fixed value $z \in \{0,1\}$ of
the hole, as a decision list of width less than $t$: let $u_0$ and $u_1$ be the functions
obtained for $z = 0$ and $z = 1$. By monotonicity in the hole $z$, the run computes
$u_0 \lor (z \land u_1)$. Applying~\eqref{eq:dl-shrink} to $u_0$ and $u_1$ and using
linearity of expectation shows that any run of non-exceptional steps contributes at most $O(1)$
to expected restricted formula size in addition to a single use of the hole $z$ (with no
independence assumption needed).

\emph{Step 1: Bounding non-rich subtrees.}
We first show that any non-rich subtree $T'$ of $T$ satisfies
$\E[L(T'|_{\mathcal{R}_p})] = O(t^3)$. Call a node $x$ of $T'$ \emph{large} if both
$\alpha_x \ge t$ and $\beta_x \ge t$. If the root of $T'$ is not large, then $T'$ computes a
width-$t$ DNF or CNF, so $\E[L(T'|_{\mathcal{R}_p})] = O(1)$ by~\eqref{eq:dl-shrink}.
Otherwise, the large nodes form a rooted subtree $T'_{\mathrm{lg}}$ of $T'$. By the exact same
bottom-up packing count $(p_x, q_x)$ used in Lemma~\ref{lem:rand-packing} (starting with
$(1,1)$ at bottom large nodes, adding $p$ and maximizing $q$ at binary $\OR$ gates, and
reversing at binary $\AND$ gates), each pair $(p_x, q_x)$ satisfies $p_x < t$ and $q_x < t$ by
non-richness and $p_x q_x$ dominates the number of bottom large nodes below $x$. Hence
$T'_{\mathrm{lg}}$ has fewer than $t^2$ bottom nodes, fewer than $t^2$ binary branching nodes,
and $O(t^2)$ maximal unary chains.

Each bottom large node has two non-large children, each of expected restricted size $O(1)$.
Along each unary chain of $T'_{\mathrm{lg}}$, there are fewer than $t$ exceptional $\OR$ steps
(otherwise neutralizing all other steps and contracting the selected side children to width-$t$
$\AND$s would make $T'$ rich) and fewer than $t$ exceptional $\AND$ steps. Each exceptional
side child is non-large (so it has expected restricted size $O(1)$), and each of the $O(t)$
intervening runs of non-exceptional steps adds $O(1)$ expected restricted size while using its
continuation once. Summing over all $O(t^2)$ chains and bottom nodes yields
$\E[L(T'|_{\mathcal{R}_p})] = O(t^3)$.

\emph{Step 2: Extracting the macro tree from rich nodes.}
Now consider the rooted subtree $T_{\mathrm{rich}}$ of all rich nodes in $T$. If
$T_{\mathrm{rich}}$ is empty, $T$ is non-rich and Step~1 gives $\E[L(f|_{\mathcal{R}_p})] = O(t^3)$,
proving the lemma with $K = 0$. Otherwise, let $B_{\mathrm{rich}} \ge 1$ be the number of
bottom nodes (leaves) of $T_{\mathrm{rich}}$. Each bottom rich node supplies one macro leaf
(by richness) and has two non-rich children, costing $O(t^3)$ in expected restricted size by
Step~1. Retain the $B_{\mathrm{rich}} - 1$ binary branching nodes of $T_{\mathrm{rich}}$ as
internal gates of the macro tree.

Between these branching and bottom nodes lie at most $2 B_{\mathrm{rich}} - 1$ maximal unary
chains. On each chain, consider every exceptional step with side child $y$ (which is non-rich):
\begin{itemize}
\item At an exceptional $\OR$ step, assign weight $\mathrm{wt}(y) = p_y$ if $y$ is large
  (where $p_y < t$ is the $\OR$-of-terms packing count of $y$ from Step~1) and
  $\mathrm{wt}(y) = 1$ if $y$ is non-large. Then $y$ can supply $\mathrm{wt}(y)$ width-$t$
  terms joined by $\OR$. Moreover, if $y$ is large and non-rich, its large subtree has at most
  $p_y q_y < t \cdot \mathrm{wt}(y)$ bottom nodes, and hence $O(t \cdot \mathrm{wt}(y))$ unary
  chains each contributing $O(t)$ expected restricted size, so
  $\E[L(y|_{\mathcal{R}_p})] = O(t^2 \mathrm{wt}(y))$; if $y$ is non-large,
  $\E[L(y|_{\mathcal{R}_p})] = O(1) \le O(t^2 \mathrm{wt}(y))$.
\item At an exceptional $\AND$ step, assign weight $\mathrm{wt}(y) = q_y$ if $y$ is large and
  $1$ otherwise; symmetrically, $y$ supplies $\mathrm{wt}(y)$ width-$t$ clauses joined by
  $\AND$ and has expected restricted size $O(t^2 \mathrm{wt}(y))$.
\end{itemize}

Scan each unary chain from top to bottom, maintaining two running totals: accumulated $\OR$
weight and accumulated $\AND$ weight. Whenever either total reaches or exceeds $t$, close the
current segment and reset both totals to $0$. Each completed segment has accumulated weight at
least $t$ of the winning gate type ($\OR$ or $\AND$); contracting the winning side subtrees to
$t$ width-$t$ terms (or clauses), discarding any surplus terms, and neutralizing all other
sides turns the segment into a single macro leaf joined to the continuation by the winning
gate. Discard the final incomplete remainder segment of the chain by neutralizing its sides.

Because every individual step has weight $\mathrm{wt}(y) < t$, both the $\OR$ total and the
$\AND$ total of any segment (or remainder) are strictly less than $2t$, so its total weight is
below $3t$. Summing $O(t^2 \mathrm{wt}(y))$ over all exceptional steps in a segment plus
$O(1)$ for each of the at most $3t$ intervening non-exceptional runs gives expected restricted
size $O(t^3)$ per segment (and per remainder). If $J_{\mathrm{seg}}$ is the total number of
completed segments across all chains, the extracted macro tree has $K = B_{\mathrm{rich}} + J_{\mathrm{seg}}$
leaves (using pairwise disjoint subtrees of $T$), and the total expected restricted size of
$f$ is $O(t^3)(B_{\mathrm{rich}} + J_{\mathrm{seg}} + (2 B_{\mathrm{rich}} - 1)) = O(t^3)(K + 1)$.
\end{proof}

Next we show that any macro tree with $K$ leaves (regardless of its topology or gate labels)
can be programmed to realize an arbitrary $K$-bit truth table on binary addresses
$0, 1, \dots, K - 1$, provided $t = \Omega(\log^2 K)$.

\begin{lemma}[Programming an arbitrary macro tree]\label{lem:det-program-macro}
Let $K \ge 2$ and $\eta = \lceil \log K \rceil$. If $t \ge 100(\eta + 1)^2$, then any macro
tree $M$ with $K$ leaves can be programmed over $\eta$ address variables to compute any
prescribed labeling $\alpha\colon\{0,\dots,K-1\}\to\{0,1\}$.
\end{lemma}

\begin{proof}
We assign consecutive addresses $0,\dots,K-1$ to the leaves of $M$ recursively using a
heavy-path decomposition. Starting at the root of $M$, repeatedly descend to a child with at
least half the current leaf count until reaching a leaf. View the side subtrees branching off
this heavy path from top to bottom, followed by the terminal leaf (attached to the gate type
of the last step), as a sequence of subtrees $T_1, T_2, \dots, T_\ell$. Group consecutive
subtrees attached to the same gate type into \emph{blocks} $\mathcal{B}_1, \mathcal{B}_2, \dots, \mathcal{B}_s$
of alternating gate types ($\AND$ and $\OR$). Thus $M$ evaluates as a chain of alternating
blocks, where block $\mathcal{B}_i$ combines its subtrees together with the remainder of the
chain by its gate type (with no remainder after $\mathcal{B}_s$). Recursively order the leaves
inside each subtree $T_\nu$, and assign consecutive addresses to the leaves in this
left-to-right order. Because every side subtree $T_\nu$ has at most half as many leaves as
$M$, the recursion depth is at most $\eta = \lceil \log K \rceil$.

At each recursive call, a subtree $T'$ is responsible for computing the arbitrary target
values $\alpha(x)$ on its own contiguous interval $I(T') \subseteq \{0,\dots,K-1\}$, while on
certain disjoint intervals outside $I(T')$ it is required to return prescribed constant bits
($0$ or $1$). To propagate these requirements to the children $T_\nu \in \mathcal{B}_i$ at the
current level:
\begin{itemize}
\item Pass every external constant requirement of $M$ unchanged to every child $T_\nu$.
\item For an address $x$ lying in the interval of a child $T_\nu \in \mathcal{B}_i$: require
  $T_\nu$ to return $\alpha(x)$; require every other child in blocks $\mathcal{B}_1,\dots,\mathcal{B}_i$
  to return the \emph{neutral} bit for its own block's gate; and if $i < s$, require every
  child in block $\mathcal{B}_{i+1}$ to return the neutral bit of block $\mathcal{B}_i$ (which
  is the \emph{absorbing} bit of block $\mathcal{B}_{i+1}$, so all later blocks
  $\mathcal{B}_{i+2},\dots,\mathcal{B}_s$ are completely unconstrained on $x$).
\end{itemize}
Direct evaluation from $\mathcal{B}_1$ down to $\mathcal{B}_{i+1}$ verifies that the root
returns $\alpha(x)$ on every $x \in I(M)$ and preserves all external constant requirements.

Now fix any child $T_\nu$ in block $\mathcal{B}_i$ and count how many \emph{new} constant
intervals it receives at this level. Outside $I(T_\nu)$, $T_\nu$ is constrained only on:
\begin{enumerate}
\item the contiguous interval of block $\mathcal{B}_{i-1}$ (if $i > 1$), where $T_\nu$ must
  output the absorbing bit of $\mathcal{B}_i$; and
\item the interval of blocks $\mathcal{B}_i \cup \mathcal{B}_{i+1} \cup \dots \cup \mathcal{B}_s$
  minus $I(T_\nu)$ (which splits into at most two contiguous intervals, to the left and right
  of $I(T_\nu)$), where $T_\nu$ must output the neutral bit of $\mathcal{B}_i$.
\end{enumerate}
Thus each recursion level adds at most $3$ new constant intervals to each child. At any leaf
of $M$ (reached after at most $\eta$ levels), at most $3\eta$ intervals plus its own single
point carry prescribed bit values. Filling all unspecified addresses in $\{0,\dots,2^\eta-1\}$
with $0$, both the set of $1$-inputs and the set of $0$-inputs of that leaf are unions of at
most $6\eta + 4$ contiguous intervals in $\{0,\dots,2^\eta-1\}$.

Every contiguous interval in $\{0,\dots,2^\eta-1\}$ decomposes into at most $2(\eta + 1)$
dyadic intervals (prefix cubes, at most two per bit scale), each expressible as a single
conjunction of at most $\eta$ address literals (or, by complementation, a single disjunction
excluding that prefix cube). Hence the leaf's target function admits both a DNF of at most
$(6\eta+4)\cdot 2(\eta+1) \le 100(\eta+1)^2 \le t$ terms of width at most $\eta \le t$, and a
CNF of at most $t$ clauses of width at most $t$. Since every macro leaf can implement either a
$t$-term width-$t$ DNF or a $t$-clause width-$t$ CNF, every leaf of $M$ can be programmed as
required.
\end{proof}

\subsection{One deterministic hard table at two block lengths}\label{sec:det-amplify}

Recall $r = 2^j$ and $S = r^a$ for fixed rational $a > 2$. Set
\[
  q = (a - 2)j + \lceil 4\log j \rceil, \qquad k = 2^q = \Theta(r^{a-2} j^4).
\]
We first find a hard $q$-variable Boolean function $g\colon\{0,1\}^q \to \{0,1\}$ with
$g(0^q) = 0$ and $L(g) = \Omega(k / \log q)$ deterministically in bit time $2^{O(k)}$. As
counted in Section~\ref{sec:rand-program}, there are at most $(16q)^v$ constant-free De Morgan
formulas of size $v$ on $q$ variables. Setting $v_{\max} = \lfloor k/(2\log(16q)) \rfloor$,
the total number of formulas of size at most $v_{\max}$ (plus the two constants) is at most
$2 + v_{\max}(16q)^{v_{\max}} < 2^{k-1}$ for large $k$. Enumerating all such formulas and
comparing their truth tables against all $2^{k-1}$ candidates $g$ with $g(0^q) = 0$ finds one
with $L(g) > v_{\max} = \Omega(k/\log q)$ deterministically in time $2^{O(k)}$.

For any integer block length $h \ge 1$, define the composed function
$G_h\colon\{0,1\}^{qh} \to \{0,1\}$ by applying $g$ to the parities of $q$ disjoint blocks of
$h$ variables:
\[
  G_h(x^{(1)},\dots,x^{(q)}) = g\big(\oplus(x^{(1)}),\dots,\oplus(x^{(q)})\big).
\]
Parity on $h$ bits has De Morgan formula size at most $4h^2$ (pad with zeros to the next power
of $2$, say $h' < 2h$, and expand a balanced binary XOR tree using
$a \oplus b = (a \land \neg b) \lor (\neg a \land b)$, which uses $(h')^2 < 4h^2$ leaves).
Writing $G_h$ as the disjunction over all $y \in g^{-1}(1)$ of the conjunction testing
$\oplus(x^{(i)}) = y_i$ for $i \in [q]$ therefore gives the upper bound
\begin{equation}\label{eq:Gh-upper}
  L(G_h) \le 4 k q h^2.
\end{equation}

To lower bound $L(G_h)$ (and its random-restriction expectation), we use H\aa stad's formula
shrinkage theorem~\cite{Hastad98} in the formulation of Filmus, Meir, and
Tal~\cite{FilmusMT23} (Theorem~3.7): for every Boolean function $f$ with $L(f) = v$ and every
$u \in (0,1)$,
\begin{equation}\label{eq:fmt-shrink}
  \E\big[L(f|_{\mathcal{R}_u})\big]
    = O\Big(u^2\big(1 + \log^{3/2}(\min\{1/u, v\})\big) v + u\sqrt{v}\Big).
\end{equation}

\begin{lemma}[Complexity and programming capacity of $G_h$]\label{lem:det-Gh}
For any block length $h$ satisfying $\omega(\log q) \le h \le r$, we have
\begin{equation}\label{eq:Gh-lower}
  L(G_h) = \Omega\!\left(\frac{k h^2}{j^{3/2} (\log q)^3}\right).
\end{equation}
In particular, setting $H_0 = \lfloor r/(10q) \rfloor$ and $h_0 = \lfloor r/(q j^2) \rfloor$,
and putting $F = G_{h_0}$, we have for all sufficiently large $j$:
\begin{enumerate}
\item $L(G_{H_0}) = \Omega\!\big(S j^{1/2}/(\log q)^3\big) > S$;
\item $L(F) = O(S/j)$; and
\item every constant-free minimum-size formula tree for $F$ can be programmed (via banks of
  size $2 + 2\lceil\log W\rceil$ per variable of $F$) to compute $F$ on diagonal inputs and
  any arbitrary Boolean labeling $\alpha\colon\{0,\dots,W-1\}\to\{0,1\}$ on read inputs, for
  every integer $2 \le W \le K_{\mathrm{cap}}$, where
  $K_{\mathrm{cap}} = \Omega\!\big(S / (j^{27/2} (\log j)^3)\big) = \omega(S / j^{14})$.
\end{enumerate}
\end{lemma}

\begin{proof}
To prove~\eqref{eq:Gh-lower}, let $v = L(G_h)$ and apply $\mathcal{R}_u$ with
$u = 3\log q / h \in (0,1)$. The probability that a given block of $h$ variables loses all its
variables is $(1-u)^h \le e^{-uh} = q^{-3}$, so by a union bound every block retains at least
one live variable with probability at least $1 - q^{-2} \ge 1/2$. Conditioned on this event,
fixing all live variables except one per block recovers $g$ up to literal negations, so
$L(G_h|_{\mathcal{R}_u}) \ge L(g) = \Omega(k/\log q)$. Hence
$\E[L(G_h|_{\mathcal{R}_u})] = \Omega(k/\log q)$. On the other hand, since $1/u \le h \le r = 2^j$,
we have $\log(\min\{1/u, v\}) \le j$. Writing $X = u\sqrt{v}$,~\eqref{eq:fmt-shrink} gives
$\Omega(k/\log q) \le O(j^{3/2} X^2 + X)$. Because $k/\log q = \omega(j^{3/2})$, we must have
$X \ge 1$ for sufficiently large $j$ (otherwise $O(j^{3/2} X^2 + X) = O(j^{3/2})$, a
contradiction), so $j^{3/2} X^2 \ge X$ dominates~\eqref{eq:fmt-shrink}. Solving
$j^{3/2} u^2 v = \Omega(k/\log q)$ with $u = 3\log q / h$ yields~\eqref{eq:Gh-lower}.

Parts~(1) and~(2) follow by substituting $H_0 = \Theta(r/j)$ into~\eqref{eq:Gh-lower} and
$h_0 = \Theta(r/j^3)$ into~\eqref{eq:Gh-upper}, recalling $k = \Theta(r^{a-2} j^4)$ and
$S = r^a$:
\begin{align*}
  L(G_{H_0}) &= \Omega\!\left(\frac{r^{a-2} j^4 \cdot (r/j)^2}{j^{3/2} (\log q)^3}\right)
    = \Omega\!\left(\frac{S j^{1/2}}{(\log q)^3}\right) > S, \\
  L(F) &\le 4 k q h_0^2
    = O\!\left(r^{a-2} j^4 \cdot j \cdot \frac{r^2}{j^6}\right)
    = O\!\left(\frac{S}{j}\right).
\end{align*}

For part~(3), set $t = 10000(\lceil a \rceil + 1)^2 (j + 1)^2 = \Theta(j^2)$ and let
$p = c_0 / t$ be the parameter of Lemma~\ref{lem:det-macro}. Under $\mathcal{R}_p$, each of
the $q = \Theta(j)$ blocks of $F = G_{h_0}$ retains $\operatorname{Bin}(h_0, p)$ live
variables, with mean $p h_0 = \Theta(r / j^5) = \omega(\log q)$. By a Chernoff bound and a
union bound over the $q$ blocks, with probability at least $1/2$ every block retains at least
$h_1 = \lfloor p h_0 / 2 \rfloor = \Theta(r / j^5)$ live variables. Restricting each block
further to $h_1$ live variables yields $G_{h_1}$ up to input negations, so
\[
  \E\big[L(F|_{\mathcal{R}_p})\big] \ge \frac{1}{2} L(G_{h_1})
    = \Omega\!\left(\frac{k h_1^2}{j^{3/2} (\log q)^3}\right).
\]
By Lemma~\ref{lem:det-macro}, any constant-free minimum tree $T$ for $F$ supplies a macro tree
with $K$ leaves satisfying
\[
  K + 1 \ge \Omega\!\left(\frac{\E[L(F|_{\mathcal{R}_p})]}{t^3}\right)
    = \Omega\!\left(\frac{r^{a-2} j^4 \cdot (r/j^5)^2}{j^6 \cdot j^{3/2} (\log q)^3}\right)
    = \Omega\!\left(\frac{S}{j^{27/2} (\log j)^3}\right)
    = \omega\!\left(\frac{S}{j^{14}}\right).
\]
Thus $K$ exceeds any fixed multiple of $S / j^{14}$ for sufficiently large $j$. Since the
macro leaves use disjoint subtrees of $T$, we have $K \le L(F) \le S = 2^{aj}$, so
$\lceil \log K \rceil \le \lceil a \rceil j$, whence $t \ge 100(\lceil \log K \rceil + 1)^2$.
By Lemma~\ref{lem:det-program-macro}, the macro tree can realize any labeling on
$\{0,\dots,W-1\}$ for every $2 \le W \le K$ (fixing unneeded leading address bits to $0$).

Finally, replace each of the $q h_0$ variables of $F$ by a bank of $2 + 2\lceil\log W\rceil$
variables. On diagonal settings, all variables in a bank are equal; on a read of address
$x \in \{0,\dots,W-1\}$, every bank receives the same list consisting of $0$, $1$, and each
bit of $x$ together with its complement. Choosing one bank variable independently at each leaf
of $T$ (preserving leaf signs) preserves $F$ on diagonal inputs and implements any macro-tree
programming on read inputs, proving~(3).
\end{proof}

\subsection{Guarded 12-copy extraction for width-3 CNFs}\label{sec:det-guards}

Because our deterministic routing construction (Section~\ref{sec:det-routing}) directly
produces a CNF of exact width $3$ with unary pins (rather than width-$4$ clauses), we need
only $6$ copies per group ($12$ copies in total) instead of $8$.

Take two groups of $6$ disjoint copies of the bank construction for $F$ from
Lemma~\ref{lem:det-Gh}(3), named $T_1,T_2,T_3,U_1,U_2,U_3$ in group~$1$ and
$T'_1,T'_2,T'_3,U'_1,U'_2,U'_3$ in group~$2$, with private guards $B_i, C_i$ for each copy
$i \in [12]$. On diagonal inputs (with all auxiliary inputs $0$), prescribe the exact analogue
of~\eqref{eq:guard-diag}:
\begin{equation}\label{eq:det-guard-diag}
  \bigwedge_{g=1}^{2} \;\bigvee_{i \in \text{group } g} \big(B_i \land (C_i \lor F_i)\big),
\end{equation}
at leaf budget $A_{\mathrm{det}} = 12 L(F) + 24$. By the identical guard-isolation proof of
Lemma~\ref{lem:rand-guards} (since $F(0^{q h_0}) = g(0^q) = 0$), any formula agreeing with
\eqref{eq:det-guard-diag} on diagonal inputs requires at least $A_{\mathrm{det}}$ leaves, and
at budget $A_{\mathrm{det}}$ it contains no auxiliary variables and separates into $12$
independent $L(F)$-leaf subformulas $\Phi_1,\dots,\Phi_{12}$ combined by the outer guard
structure~\eqref{eq:det-guard-diag}.

Given any exact width-$3$ CNF on $W$ indexed Boolean variables with prescribed unary pins on a
subset of addresses, enforce consistency and clauses by the following tests:
\begin{itemize}
\item Within either group, for every address $x \in \{0,\dots,W-1\}$ and every
  $\alpha, \beta \in \{1,2,3\}$, test $T_\alpha(x) \lor U_\beta(x) = 1$ (and
  $T'_\alpha(x) \lor U'_\beta(x) = 1$), forcing the opposite group to $1$.
\item Across groups, for every address $x$ and $\alpha \in \{1,2,3\}$, test
  $T_\alpha(x) \land T'_\alpha(x) = 0$ and $U_\alpha(x) \land U'_\alpha(x) = 0$.
\item For each width-$3$ clause, activate copy $\alpha \in \{1,2,3\}$ of group~$1$ ($T_\alpha$
  for a positive literal, $U_\alpha$ for a negative literal) at the address of its $\alpha$-th
  literal, force group~$2$ to $1$, and require output $1$.
\item For each unary pin at address $x$, activate $T_1$ alone in group~$1$ at $x$, force
  group~$2$ to $1$, and require the prescribed pin value.
\end{itemize}
By the same soundness and completeness argument as in Section~\ref{sec:rand-guards}, there
exists a formula of size $A_{\mathrm{det}}$ satisfying~\eqref{eq:det-guard-diag} and all tests
above if and only if the width-$3$ CNF with pins is satisfiable.

\subsection{Fixed-topology Bene\v{s} routing and comparable total tables}\label{sec:det-routing}

Given a \ThreeSAT{} instance $\varphi$ on $m \ge 2$ clauses (with empty clauses handled
directly, short clauses padded to width $3$ by repeating literals, and used variables renamed),
set $l = \lceil \log(2m) \rceil$ and choose $j$ to be the least allowed positive multiple such
that $S = r^a \ge m l^{15}$ (so $j = \Theta(l)$ and $r = \Theta((m l^{15})^{1/a})$). We encode
$\varphi$ into an exact width-$3$ CNF on $W = O(m l) = O(S / j^{14})$ indexed bits whose
clause structure depends \emph{only on $m$}, with $\varphi$ entering exclusively through unary
pin values.

Let $P$ be the least power of $2$ with $P \ge 3m$, and set $d_{\mathrm{net}} = \log P$. We
introduce the following indexed variables:
\begin{enumerate}
\item \textbf{Variable-sorted occurrences:} Place one Boolean variable on each of the $P$
  input wires, representing the $3m$ literal occurrences of $\varphi$ sorted by variable index
  (with dummy wires last). Between consecutive wires $i$ and $i+1$, add a control bit
  $c_i$ pinned to $1$ if wires $i$ and $i+1$ belong to the same variable of $\varphi$ and to
  $0$ otherwise, and enforce the local constraint that $c_i = 1$ implies the two adjacent wire
  bits are equal.
\item \textbf{Bene\v{s} permutation network~\cite{Benes64}:} Route the $P$ wires from
  variable-sorted order to clause order (three consecutive output wires per clause) using a
  fixed butterfly-type network of $2 d_{\mathrm{net}} - 1$ layers, where layer $\tau$ pairs
  wires differing in bit $0, 1, \dots, d_{\mathrm{net}}-1, d_{\mathrm{net}}-2, \dots, 0$.
  Each $2 \times 2$ switch has a pinned control bit (pass or swap) and two fresh output wire
  bits, constrained by constant-arity clauses to pass or swap its two inputs according to its
  control bit. To compute the switch pins for any permutation $\pi$ in polynomial time: for
  $d_{\mathrm{net}} = 1$ a single switch suffices; for $d_{\mathrm{net}} > 1$, form the
  $2$-regular bipartite multigraph connecting each input switch to the output switch of its
  routed destinations, $2$-color its even cycles alternatingly, set the outer layers so each
  route enters the upper or lower inner subnetwork according to its color, and recurse on the
  two $(P/2)$-wire inner networks.
\item \textbf{Signs and clauses:} For each of the first $3m$ output wires, introduce a pinned
  sign bit and an adjusted output bit equal to the XOR of the wire bit and its sign bit; for
  each clause triple of output wires, enforce the $\OR$ of their three adjusted bits.
\end{enumerate}

Every constraint above has constant arity. Excluding each forbidden tuple by a single clause,
splitting any clause $U \lor V$ of width greater than $3$ into $(U \lor z) \land (\neg z \lor V)$
(where $U$ is a disjunction of two initial literals and $z$ is a fresh variable), and padding
any clause of width $1$ or $2$ to exact width $3$ by repeating a literal converts the entire
system into an equivalent exact width-$3$ CNF with unary pins on $W = O(P d_{\mathrm{net}}) = O(m l)$
indexed bits. Since $W = O(S / j^{14})$ and $K_{\mathrm{cap}} = \omega(S / j^{14})$ by
Lemma~\ref{lem:det-Gh}(3), we have $2 \le W \le K_{\mathrm{cap}}$ for all sufficiently large
$j$.

Assign structured binary indices of $O(l)$ bits (fields for variable kind, layer, wire, and
constant local position, padded to powers of $2$). Each test descriptor has $O(l)$ bits, and a
polynomial-time constructible bounded fan-in circuit of size $\poly(l)$ validates descriptors
and outputs, for each of the $12$ copies $i \in [12]$, its two guard bits, a single active
flag $\mathrm{act}_i \in \{0,1\}$, and one shared $\lceil \log W \rceil$-bit address
$x^{(i)}$ (using only elementary comparisons and bit operations on $O(l)$ bits, independent of
pin answers).

Define the partial function $\gamma$ just as in Section~\ref{sec:rand-total}: add a mode bit,
descriptor bits, and one transcript bit per gate of the $\poly(l)$-size validation circuit.
In mode $0$, require all other auxiliaries to be $0$ and diagonal banks, outputting
\eqref{eq:det-guard-diag}. In mode $1$, require a valid test descriptor, a valid gate
transcript, matching guard bits, and for every copy $i \in [12]$ and every bank of copy $i$,
require each bank bit to match its prescribed read value (for active copies, $\mathrm{act}_i = 1$,
the constant $0$, $1$, or the corresponding bit/complement of the shared address $x^{(i)}$;
for inactive copies, $\mathrm{act}_i = 0$, the constant $0$), outputting the test answer; all
other rows are $\star$.

How large is the star indicator $H = H_\gamma$? Each of the $q h_0$ banks of copy
$i$ is tested directly against the \emph{same} output wires $(\mathrm{act}_i, x^{(i)})$ of the
$\poly(l)$-size validation circuit via a constant-size formula (such as
$b \leftrightarrow (\mathrm{act}_i \land x^{(i)}_\nu)$), so checking all banks adds no gates
to the validation circuit. The total number of bank entries across all $12$ copies is
\[
  12 \cdot q h_0 \cdot (2 + 2\lceil\log W\rceil) = O\!\left(j \cdot \frac{r}{j^3} \cdot j\right)
    = O\!\left(\frac{r}{j}\right).
\]
Since the descriptor circuit has size $\poly(j) = o(r/j)$, verifying all local gate equations
and all $O(r/j)$ bank-matching constraints gives an explicit De Morgan formula for $H$ of size
$O(r/j)$. Choose $b_0$ to be one more than this explicit formula size (so $b_0 = O(r/j)$ and
$b_0 > L(H)$), take the zero-filled completion $g_0$ of $\gamma$, and form the total function
$E$ via~\eqref{eq:extend-def}. By Lemma~\ref{lem:ilango-extend} and Section~\ref{sec:det-guards},
$E$ has arity $O(r/j)$ and satisfies
\[
  L(E) \ge B := L(H) + 12 L(F) + 24 + 2b_0 = O(S/j) = o(S),
\]
with equality $L(E) = B$ if and only if $\varphi$ is satisfiable.

Finally, construct a reference total function $E_0$ in the exact same way from a fixed
satisfiable $m$-clause \ThreeSAT{} instance $\varphi_0$ (for example, $m$ copies of the
positive clause $x_1 \lor x_1 \lor x_1$), using identical index fields, padding, and validation
circuit. Because pin answers never enter the star indicator, $E_0$ and $E$ have the exact same
star indicator $H$ and parameter $b_0$, so
\begin{equation}\label{eq:E0-E}
  L(E_0) = B, \qquad\text{and}\qquad L(E) = B \iff \varphi \text{ is satisfiable}.
\end{equation}
Both $E_0$ and $E$ are non-constant (since~\eqref{eq:det-guard-diag} takes both values $0$ and
$1$ on the diagonal, which is exposed when $Y = 0$ and $\OR(Z) = 1$).

\subsection{Single-threshold comparison via prefix tests and exact parity sums}\label{sec:det-compare}

To decide whether $L(E) = L(E_0)$ using queries \emph{only} at the single threshold $S = r^a$
(without knowing the exact value of $B = L(E_0)$), we exploit additivity of De Morgan formula
size under disjoint $\OR$: for any non-constant functions $f_1,\dots,f_\ell$ on pairwise
disjoint variable sets, $L(f_1 \lor \dots \lor f_\ell) = \sum_{i=1}^\ell L(f_i)$ (one
direction concatenates optimal formulas; the other fixes all components except $f_i$ to $0$,
charging at least $L(f_i)$ leaves to $f_i$'s variables). Constant $0$ can also be included at
cost $0$.

Recall the larger block length $H_0 = \lfloor r/(10q) \rfloor$ from Lemma~\ref{lem:det-Gh},
for which $G_{H_0}$ uses $q H_0 \le r/10$ variables and satisfies $L(G_{H_0}) > S$. Let
$y^{(1)}, \dots, y^{(w)}$ be all $1$-inputs of $g$ in lexicographic order ($w \le k$). For
each $0 \le i \le w$, let $P_i\colon\{0,1\}^{q H_0} \to \{0,1\}$ test whether the $q$-bit
vector of block parities belongs to $\{y^{(1)}, \dots, y^{(i)}\}$, and set $v_i = L(P_i)$.
Because $g(0^q) = 0$, every $P_i$ for $i \ge 1$ is non-constant (while $P_0 \equiv 0$).
Furthermore, $P_w = G_{H_0}$, and $P_{i+1}$ is obtained from $P_i$ by disjoining a single
conjunction of $q$ parity tests (each of size at most $4 H_0^2$). Hence, setting
$J = 4 q H_0^2 = O(r^2 / j)$, we have
\begin{equation}\label{eq:prefix-steps}
  v_0 = 0, \qquad v_w > S, \qquad v_{i+1} \le v_i + J \quad\text{for all } 0 \le i < w.
\end{equation}

To bridge steps of size at most $J$ with unit precision, we construct for every integer
$0 \le z \le J$ a function $Q_z$ on $O(\sqrt{J})$ variables with \emph{exact} formula size
$L(Q_z) = z$. For $z = 0$, take $Q_0 \equiv 0$. For $z \ge 1$, write
$z = \sum_{e=0}^{\lfloor \log_4 J \rfloor} d_e 4^e$ in base $4$ ($d_e \in \{0,1,2,3\}$) and
let $Q_z$ be the disjoint $\OR$ of $d_e$ copies of parity on $2^e$ fresh variables for each
$e$. The total number of variables used by $Q_z$ is at most
$3 \sum_{e=0}^{\lfloor \log_4 J \rfloor} 2^e \le 6\sqrt{J} = O(r / \sqrt{j})$. By
disjoint-$\OR$ additivity, $L(Q_z) = z$ follows from Khrapchenko's exact bound for
parity~\cite{Khrapchenko71}, whose short proof we include for completeness:

\begin{fact}[Khrapchenko~\cite{Khrapchenko71}]\label{fact:khrapchenko}
For every power of two $d = 2^e$, the $d$-variable parity function $\oplus_d$ satisfies
$L(\oplus_d) = d^2$.
\end{fact}

\begin{proof}
Expanding a balanced binary XOR tree gives $L(\oplus_d) \le d^2$. For the lower bound, let
$\Psi$ be any De Morgan formula for $\oplus_d$ with $u_0$ literal leaves. Let
$X_0 = \oplus_d^{-1}(0)$ and $X_1 = \oplus_d^{-1}(1)$, so $|X_0| = |X_1| = 2^{d-1}$. Partition
$X_0 \times X_1$ into combinatorial rectangles $A_\ell \times B_\ell$ indexed by the leaves
$\ell$ of $\Psi$ by walking down $\Psi$ for each $(x, y) \in X_0 \times X_1$: at an $\AND$
gate (where $\Psi(x)=0, \Psi(y)=1$), descend to the first child that outputs $0$ on $x$; at an
$\OR$ gate, descend to the first child that outputs $1$ on $y$. At each step, the invariant
$\text{subformula}(x)=0$ and $\text{subformula}(y)=1$ is maintained and only one side is
partitioned, so every leaf $\ell$ receives a rectangle $A_\ell \times B_\ell$. No constant
leaf receives any pair. At a literal leaf $\ell$ labeled by variable $x_\nu$, every
Hamming-distance-$1$ pair $(x,y) \in A_\ell \times B_\ell$ must differ precisely in coordinate
$\nu$; hence these pairs form a matching between $A_\ell$ and $B_\ell$, so their count is at
most $\min(|A_\ell|, |B_\ell|) \le \sqrt{|A_\ell||B_\ell|}$. Since there are $d \cdot 2^{d-1}$
distance-$1$ pairs in $X_0 \times X_1$ in total, Cauchy--Schwarz gives
\[
  d \cdot 2^{d-1} \le \sum_{\ell=1}^{u_0} \sqrt{|A_\ell||B_\ell|}
    \le \sqrt{u_0 \sum_{\ell=1}^{u_0} |A_\ell||B_\ell|}
    = \sqrt{u_0 \cdot |X_0||X_1|} = \sqrt{u_0}\,2^{d-1},
\]
whence $u_0 \ge d^2$.
\end{proof}

Now consider, for each $0 \le i \le w$ and $0 \le z \le J$, the two total functions on
pairwise disjoint variable sets:
\[
  F^{(0)}_{i,z} = E_0 \lor P_i \lor Q_z, \qquad F^{(1)}_{i,z} = E \lor P_i \lor Q_z.
\]
Their arity before padding is $O(r/j) + r/10 + O(r/\sqrt{j}) < r$ for sufficiently large $j$;
pad both with ignored variables to arity exactly $r$. By disjoint-$\OR$ additivity and
\eqref{eq:E0-E}, we have $L(F^{(0)}_{i,z}) = B + v_i + z$ and
$L(F^{(1)}_{i,z}) = L(E) + v_i + z$.

\paragraph{Nonadaptive and adaptive decision at threshold $S$.}
In the \emph{nonadaptive} reduction, query $(F^{(0)}_{i,z}, S)$ and $(F^{(1)}_{i,z}, S)$ for
all $0 \le i \le w$ and $0 \le z \le J$, and accept $\varphi$ if and only if the two lists of
answers match entry by entry. If $\varphi$ is satisfiable, then $L(E) = B$ and the two lists
are identical. If $\varphi$ is unsatisfiable, then $L(E) \ge B + 1$. Because $B + v_0 = B < S$
(as $B = o(S)$) and $B + v_w > S$, there exists an index $0 \le i < w$ such that
$B + v_i \le S < B + v_{i+1}$. By~\eqref{eq:prefix-steps}, setting $z = S - B - v_i$ gives
$0 \le z < J$, at which $L(F^{(0)}_{i,z}) = S$ (so the reference query answers yes) while
$L(F^{(1)}_{i,z}) \ge S + 1$ (so the query for $E$ answers no). Thus the two lists differ.

In the \emph{adaptive} reduction, start with $(\mathrm{lo}, \mathrm{hi}) = (0, w)$ and
bisect on $i$ using the reference queries $(F^{(0)}_{i,0}, S)$: even though $v_i$ need not be
monotone in $i$, maintaining the endpoint invariant $B + v_{\mathrm{lo}} \le S < B + v_{\mathrm{hi}}$
guarantees termination after $\lceil \log w \rceil = O(j)$ queries at an adjacent crossing
pair with $B + v_i \le S < B + v_{i+1}$. A second binary search on $z \in \{0,\dots,J\}$ using
$(F^{(0)}_{i,z}, S)$ (which is strictly increasing in $z$) finds the unique $z = S - B - v_i$
in $O(\log J) = O(j)$ queries. A single final query $(F^{(1)}_{i,z}, S)$ then decides
$\varphi$, using $O_a(\log r)$ adaptive queries in total.

\subsection{Running time and proofs of Theorem~\ref{thm:hard-det} and Corollary~\ref{cor:disjunctive}}\label{sec:det-proof}

\begin{proof}[Proof of Theorem~\ref{thm:hard-det}]
The nonadaptive reduction makes $2(w+1)(J+1) = O_a(k J) = O_a(r^a (\log r)^3)$ queries, and
the adaptive reduction makes $O_a(\log r)$ queries, all at arity $r = \Theta_a((m l^{15})^{1/a})$
and the single threshold $S = r^a$. After $\poly(m)$ preprocessing to rename variables and
compute the Bene\v{s} switch pins, finding $g$ deterministically takes bit time $2^{O(k)}$,
and evaluating every entry of the truth tables of $F^{(0)}_{i,z}$ and $F^{(1)}_{i,z}$ takes
$\poly(m)$ time per entry, so total reduction bit time (including writing all queried tables)
is
\[
  2^{O_a(k + r)} + \poly(m) = 2^{O_a(r + r^{a-2} (\log r)^4)} + \poly(m).
\]
Substituting a deterministic $2^{O(r^b)}$-time solver for total De Morgan \MFSP{} at threshold
$S = r^a$ (with $1 \le b < a$) solves $m$-clause \ThreeSAT{} in deterministic time
\[
  \poly(m) + 2^{O_{a,b}\big((m l^{15})^{b/a} + (m l^{15})^{1 - 2/a} l^4\big)}.
\]
Set $\eps = \frac{1}{2}\min\{1 - b/a,\, 2/a\} > 0$. Since both exponents $b/a$ and $1 - 2/a$
are strictly less than $1 - \eps$, absorbing logarithmic factors gives a deterministic
$2^{O(m^{1-\eps})}$-time algorithm for $m$-clause \ThreeSAT{}. Given any arbitrary CNF formula
of total description size $D$ (counting variables, clauses, and literal occurrences), splitting
every clause of width greater than $3$ as in Section~\ref{sec:det-routing} (and padding to at
least $2$ clauses if needed) produces an equivalent \ThreeSAT{} instance with $O(D)$ clauses,
which is therefore solved in deterministic time $2^{O(D^{1-\eps})}$. By Theorem~2.4 of Brunner
et al.~\cite{BrunnerDFGHLL26}, this refutes Weak ETH.
\end{proof}

\begin{remark}
The same nonadaptive reduction also transfers bounded-error solvers: amplifying each of the
$O_a(r^a (\log r)^3)$ queries by majority vote over $O(\log m)$ repetitions yields a
two-sided-error $2^{O(m^{1-\eps})}$-time algorithm for $m$-clause \ThreeSAT{} from any
two-sided-error $2^{O(r^b)}$-time solver at threshold $S = r^a$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:disjunctive}]
Suppose total De Morgan \MFSP{} restricted to $1 \le s \le \lfloor r 2^{r/32} \rfloor$ is
solvable in deterministic time $2^{O((\log N)^b)}$ for a fixed real $b \ge 1$.
Corollary~\ref{cor:hard-rand} directly gives $\NP \subseteq \calZ_b$. Simultaneously, pick any
fixed rational $a > \max(2, b)$. Since $r^a \le \lfloor r 2^{r/32} \rfloor$ for all
sufficiently large $r$ (and finitely many smaller arities are solved by brute force), the
solver covers all single-threshold instances of Theorem~\ref{thm:hard-det} at $s = r^a$,
refuting Weak ETH.
\end{proof}

\section{Partial Synthesis, Exposure Bounds, and Disjointness Covers}\label{sec:alg-prelim}

We now turn to our exact algorithm for total De Morgan $\MFSP$ (Theorem~\ref{thm:exact-alg}),
which takes the full truth table of a Boolean function $f\colon\{0,1\}^n\to\{0,1\}$ of length
$N = 2^n$ and outputs a minimum-size De Morgan formula computing $f$ in deterministic time
$2^{0.6654 N + o(N)}$ (and solves the decision version at any threshold $s$ in the same time,
returning a minimum witness on yes instances).

Throughout Sections~\ref{sec:alg-prelim}--\ref{sec:alg-cert}, let $N = 2^n$ and
$h = \lceil \log n \rceil$. Constant functions and small arities ($n < 2$, or any bounded
constant cutoff) are handled directly by table lookup or brute force. In a minimum De Morgan
formula for a non-constant function, no constant leaf appears (since simplifying its parent
gate would reduce the leaf count); we therefore search only over constant-free formulas for
non-constant targets.

This section develops the three algorithmic building blocks used in Section~\ref{sec:alg-main}:
\begin{enumerate}
\item partial-function formula synthesis bounds (Section~\ref{sec:alg-syn}), which force any
  large subtree of a minimum formula to be \emph{exposed} on a correspondingly large fraction
  of truth-table rows;
\item deterministic asymmetric disjointness covers and partition-aware joins
  (Section~\ref{sec:alg-covers}), which match lists of error sets against exposure sets in
  sub-brute-force time without requiring random access to exponential-size tables; and
\item an adaptive disjointness cover (Section~\ref{sec:alg-adaptive}) that simultaneously
  controls both list degrees, the number of rectangles, and the total pair-product gain.
\end{enumerate}

\subsection{Partial-function synthesis and exposure lower bounds}\label{sec:alg-syn}

By Lupanov's theorem~\cite{Lupanov60}, every $n$-variable Boolean function has a De Morgan
formula of size $(1 + o(1)) N / \log n$. For our cut-based algorithm, we need a sharper
\emph{partial-function} analogue: if a subtree of a minimum formula matters on only $R$ rows of
the truth table, then that subtree cannot be much larger than $R / h$, because otherwise we
could replace it by a smaller formula agreeing with the target on those $R$ rows. We first
prove a uniform upper bound on partial-function synthesis (extending Lupanov's offset-partition
technique to scattered prescribed rows), and then refine it to track the balance between $0$-rows
and $1$-rows.

\begin{lemma}[Uniform partial-function synthesis]\label{lem:alg-partial-syn}
There exist polynomial-time computable integers $C_{\mathrm{syn}} \ge 0$ and $k \ge 1$
depending only on $n$, with $h C_{\mathrm{syn}} = o(N)$ and $k / h \to 1$ as $n \to \infty$,
such that every partial Boolean function on $\{0,1\}^n$ with $R$ specified rows is realized by
a De Morgan formula of at most
\[
  U(R) = C_{\mathrm{syn}} + \lceil R / k \rceil
\]
leaves.
\end{lemma}

\begin{proof}
We extend Lupanov's offset-partition method~\cite{Lupanov60}: splitting the input bits into
prefix, middle, and suffix blocks, we partition the cube by offsetting the middle bits by a
family of suffix functions so that within each part every library function becomes available
as a single literal.

Partition the $n$ input bits into $\ell = 3h$ prefix bits, $r_0 = \lceil \log(h^3) \rceil$
suffix bits $z \in \{0,1\}^{r_0}$, and $m = n - \ell - r_0$ middle bits $w \in \{0,1\}^m$. Put
$Q = 2^{r_0}$ and $k = h - 16\lceil \log h \rceil$ (the factor $16$ provides convenient slack
for the library-size bound below). Whenever $r_0, m, k$ are not all positive or
$4 Q^3 2^k > m$, fall back to the trivial DNF bound $C_{\mathrm{syn}} = n N$ and $k = 1$
(extending arbitrarily and using one minterm per $1$-row, or constant $0$). Since
$Q < 2 h^3$, $2^k \le 2n / h^{16}$ (as $2^h < 2n$), and $m / n \to 1$, we have
$4 Q^3 2^k \le 64 n / h^7 = o(m)$, so the fallback occurs only for finitely many $n$.

Assume the main parameter regime holds. Order the $Q$ suffix strings $\{0,1\}^{r_0}$
lexicographically. On each nonempty contiguous interval $I \subseteq \{0,1\}^{r_0}$, we claim
there exists a library of $4 Q 2^k$ Boolean functions on $\{0,1\}^{r_0}$, each identically $0$
outside $I$, that realizes every prescribed binary labeling on every subset of at most $k$
points in $I$. Indeed, choosing the values of all $4 Q 2^k$ functions inside $I$ independently
and uniformly at random, the probability that every function in the library misses a fixed
request on at most $k$ points of $I$ is at most
\[
  (1 - 2^{-k})^{4 Q 2^k} \le e^{-4 Q}.
\]
Because there are at most $3^Q < e^{4Q}$ partial binary requests on $I$ (each of the at most
$Q$ points is assigned $0$, $1$, or $\star$), a union bound guarantees that a valid library
exists for every interval $I$. There are at most $Q^2$ nonempty intervals, so the total number
of library functions across all intervals is at most $4 Q^3 2^k \le m$. Assign each library
function its own middle coordinate $i \in [m]$, writing $\phi_i(z)$ for the function assigned
to coordinate $i$ and setting $\phi_i \equiv 0$ for unused coordinates.

Now partition $\{0,1\}^n$ into $2^m$ parts indexed by the offset vector
$c = w \oplus \phi(z) \in \{0,1\}^m$, where $\phi(z) = (\phi_1(z), \dots, \phi_m(z))$. Testing
whether an input lies in part $c$ is the conjunction over $i \in [m]$ of the condition
$w_i \oplus \phi_i(z) = c_i$. For each $i$, both $\phi_i(z)$ and $\neg \phi_i(z)$ have DNF
size at most $r_0 Q$, and expressing $w_i \oplus \phi_i(z) = c_i$ as
$(w_i \land \tilde{\phi}_i(z)) \lor (\neg w_i \land \neg \tilde{\phi}_i(z))$ (where
$\tilde{\phi}_i$ is $\phi_i$ or $\neg \phi_i$ according to $c_i$) uses at most $2 + 2 r_0 Q$
leaves. Conjoining over $i \in [m]$ therefore tests membership in part $c$ using at most
$m(2 + 2 r_0 Q)$ leaves.

Within a fixed part $c$, every library function $\phi_i(z)$ equals the single literal $w_i$ (if
$c_i = 0$) or $\neg w_i$ (if $c_i = 1$). Fix both a part $c \in \{0,1\}^m$ and a prefix
$p \in \{0,1\}^\ell$: for each suffix $z \in \{0,1\}^{r_0}$, there is a unique
$w = c \oplus \phi(z)$, so the pair $(p, c)$ determines a slice containing exactly one row per
suffix $z$. Suppose $u$ of these $Q$ rows are specified in the partial function. Partition the
$u$ specified suffixes in lexicographic order into $\lceil u / k \rceil$ consecutive groups of
size $k$ (except possibly the last group). Because the groups are ordered lexicographically,
their spanning intervals $I_1, I_2, \dots$ are pairwise disjoint. For each group, pick the
single library function on its spanning interval that matches all requested bits of that group
(and is $0$ outside its interval, hence $0$ on all other groups). Within part $c$, this
library function is available as a single signed middle literal $w_i$ or $\neg w_i$. Disjoining
these literals over all groups (or taking constant $0$ when $u = 0$) realizes all $u$ requests
on slice $(p, c)$ using at most $\max(1, \lceil u/k \rceil) \le u/k + 1$ leaves.

Conjoin each slice formula with its $\ell$-literal prefix minterm, disjoin over all $2^\ell$
prefixes, conjoin with the part test for $c$, and disjoin over all $2^m$ parts $c$. Summing
the $u/k$ terms across all $2^{m+\ell}$ slices yields $R/k$, while all overhead terms sum to
at most
\[
  C_{\mathrm{syn}} = 2^m \big[ m(2 + 2 r_0 Q) + 2^\ell (\ell + 1) \big].
\]
Recalling $N = 2^{m + \ell + r_0} = 2^{m+\ell} Q$, we verify that
\[
  \frac{h C_{\mathrm{syn}}}{N}
    = \frac{h m (2 + 2 r_0 Q)}{2^\ell Q} + \frac{h (\ell + 1)}{Q}
    = O\!\left(\frac{h m r_0}{2^\ell} + \frac{h^2}{h^3}\right) = o(1),
\]
since $2^\ell = 2^{3h} \ge n^3$ and $Q \ge h^3$. All ceilings of logarithms of integers are
computed from bit lengths; note that the algorithm only computes the numerical bound $U(R)$
and never constructs the libraries explicitly.
\end{proof}

Consider cutting out a subtree $T_0$ of $u$ leaves from a constant-free De Morgan formula $T$
computing $f\colon\{0,1\}^n\to\{0,1\}$, leaving an outer context $C$ with a single hole.
Because every internal gate of $C$ is monotone ($\land$ or $\lor$), on each input row
$x \in \{0,1\}^n$ the context $C(x, \cdot)$ is a monotone unary Boolean function of the hole:
either constant ($0$ or $1$) or the identity function. Call row $x$ \emph{exposed} (for $T_0$)
if $C(x, \cdot)$ is the identity function, and \emph{hidden} if $C(x, \cdot)$ is constant.

If $T$ is a minimum-size formula for $f$ and $T_0$ has $R$ exposed rows, then replacing $T_0$
by any formula agreeing with $f$ on those $R$ exposed rows still computes $f$ everywhere.
Lemma~\ref{lem:alg-partial-syn} therefore forces $u \le U(R)$ at \emph{every} node of $T$
(including the root, where $R = N$). Defining the normalized subtree size $a := u h / N$, we
obtain the uniform exposure bound
\begin{equation}\label{eq:exposure-uniform}
  a = \frac{u h}{N} \le \frac{R}{N} + \eta_N,
  \qquad\text{where}\quad
  \eta_N = \frac{h(C_{\mathrm{syn}} + 1)}{N} + \left|\frac{h}{k} - 1\right| = o(1).
\end{equation}

When the exposed rows have an unbalanced split between target value $0$ and target value $1$,
we can strengthen~\eqref{eq:exposure-uniform} to the binary entropy of the exposed class
masses.

\begin{lemma}[Biased entropy size bound]\label{lem:alg-biased-syn}
For every $n$, there is a computable size test (depending only on $n$ and the exposed counts
$(R, S)$ of target values $0$ and $1$) that holds for every subtree of a minimum De Morgan
formula and implies, uniformly over all $R, S \ge 0$ with $R + S \le N$,
\[
  \frac{u h}{N} \le H\!\left(\frac{R}{N}, \frac{S}{N}\right) + o(1),
\]
where $u$ is the leaf count of the subtree and $H$ is the homogeneous entropy~\eqref{eq:hom-entropy}.
\end{lemma}

\begin{proof}
For each grid bias $\rho = i / h$ ($1 \le i \le h-1$), repeat the interval-library argument
of Lemma~\ref{lem:alg-partial-syn} using independent random bits inside each interval $I$ that
equal $1$ with probability $\rho$ and $0$ with probability $1 - \rho$ (retaining $0$ outside
$I$). Define the rounded unit prices $p_1(\rho)$ and $p_0(\rho)$ by rounding $-\log \rho$ and
$-\log(1-\rho)$ up to multiples of $1/h$ (computable exactly by comparing integer powers).
Any partial request on $I$ whose total rounded price (charging $p_1(\rho)$ per requested $1$
and $p_0(\rho)$ per requested $0$) is at most $k$ is satisfied by a single random library
function with probability at least $2^{-k}$; hence a library of $4 Q 2^k$ functions again
realizes all requests of total price at most $k$ on $I$.

On any slice $(p, c)$, scan the specified suffixes in lexicographic order and pack them
greedily into groups of total rounded price at most $k$. Because each single bit has price at
most $\lceil \log h \rceil$ (as $\rho, 1-\rho \ge 1/h$), every group except possibly the last
has total price strictly greater than $k_{\mathrm{eff}} := k - \lceil \log h \rceil$. Whenever
$k_{\mathrm{eff}} > 0$ (and the main parameter regime of Lemma~\ref{lem:alg-partial-syn}
holds), summing across all slices gives a De Morgan formula of at most
\[
  U_\rho(R, S) = C_{\mathrm{syn}} + \left\lceil \frac{R\,p_0(\rho) + S\,p_1(\rho)}{k_{\mathrm{eff}}} \right\rceil
\]
leaves. Our computable size test imposes $u \le U(R + S)$ together with $u \le U_\rho(R, S)$
for every $i \in \{1,\dots,h-1\}$ (whenever the parameters are valid).

To verify that this implies $u h / N \le H(R/N, S/N) + o(1)$ uniformly, suppose for
contradiction that there exists $\delta > 0$ and a sequence of parameters with $n \to \infty$
violating the bound by at least $\delta$. Passing to a subsequence along which the normalized
counts $(r_n, s_n) = (R/N, S/N)$ converge to a limit $(r_*, s_*)$ with $r_* + s_* \le 1$, pick
any fixed interior bias $\rho_* \in (0,1)$ and approximate it by grid points
$\rho_n = i_n / h \to \rho_*$. Since $k_{\mathrm{eff}} / h \to 1$ and $h C_{\mathrm{syn}} / N \to 0$,
the limiting upper bound is
\[
  \limsup_{n \to \infty} \frac{h U_{\rho_n}(R, S)}{N}
    = r_* \log\frac{1}{1-\rho_*} + s_* \log\frac{1}{\rho_*}.
\]
Taking the infimum over $\rho_* \in (0,1)$ yields $H(r_*, s_*)$ (by setting
$\rho_* = s_*/(r_*+s_*)$ when $r_*, s_* > 0$, letting $\rho_* \to 0$ or $1$ when one
coordinate vanishes, and noting any $\rho_* \in (0,1)$ gives $0 = H(0,0)$ when $r_* = s_* = 0$),
contradicting the assumed violation $\delta > 0$.
\end{proof}

\subsection{Asymmetric disjointness covers and partition-aware joins}\label{sec:alg-covers}

Suppose we fix an ordered binary tree shape on $t = O(N/h)$ leaves together with all internal
gate labels ($\land, \lor$) and all leaf literal signs, and cut out a subtree $T_0$ of $u$
leaves, leaving a context $C$ of $t - u$ leaves. Enumerating all $n^u$ variable assignments to
the leaves of $T_0$ produces a list $\mathcal{L}$ of \emph{error sets}: for each subtree
assignment, record the subset of rows $x \in \{0,1\}^n$ where $T_0(x) \ne f(x)$. Separately,
enumerating all $n^{t-u}$ variable assignments to $C$ produces a list $\mathcal{R}$ of
\emph{exposure sets}: discard any context assignment that produces the wrong constant on some
hidden row (detectable by evaluating $C(x, 0)$ and $C(x, 1)$), and for each surviving context
record its set of exposed rows. Because $T_0$ and $C$ are labeled independently, a pair of
assignments $(A \in \mathcal{L}, B \in \mathcal{R})$ yields a valid formula for $f$ if and
only if the error set of $A$ is \emph{disjoint} from the exposure set of $B$.

To find a disjoint pair (or report a match for every right record having one) faster than
brute force, we adapt the rectangle-cover framework of Alman and Li~\cite{AlmanL25}
(Corollary~7.2 and Theorem~C.2) to \emph{asymmetric} list lengths and unbalanced set densities,
derandomizing each local block cover deterministically by the method of conditional
expectations.

\paragraph{Block profiles and local disjointness covers.}
Partition the ground set (of size at most $N$) into consecutive blocks of length
$B = \lceil \log N \rceil$, except possibly a shorter last block. A \emph{profile} prescribes,
for every block $j$ of length $m_j \le B$, a triple of nonnegative integers $(X_j, Y_j, Z_j)$
summing to $m_j$, representing the counts of rows in block $j$ that belong to the left error
set, the right exposure set, and neither, respectively (for a disjoint pair). Since there are
$O(N / B + 1)$ blocks and at most $(B+1)^2$ choices per block, the number of profiles is
$(B+1)^{O(N/B + 1)} = 2^{o(N)}$. Write $(x, y, z)$ for the sums of $(X_j, Y_j, Z_j)$ over all
blocks divided by $N$ (so $x + y + z \le 1$).

Now consider a single block of length $m \le B$ with prescribed counts $X, Y, Z$
($X + Y + Z = m$). Fix any integer split parameter $0 \le I \le Z$. A \emph{separator} is a
subset $S \subseteq [m]$ of size $X + I$. We say $S$ \emph{accepts} a left $X$-set $A$ if
$A \subseteq S$, and $S$ \emph{accepts} a right $Y$-set $B$ if $B \cap S = \emptyset$. Clearly
any $(A, B)$ accepted by a common separator $S$ is disjoint.

For a uniformly random $(X+I)$-subset $S \subseteq [m]$, a fixed disjoint pair $(A, B)$ is
accepted by $S$ with probability
\[
  q = \frac{\binom{Z}{I}}{\binom{m}{X + I}}
\]
(choosing the remaining $I$ elements of $S$ from the $Z$ unused positions). Since
$m - X = Y + Z$ and $m - Y = X + Z$, the probability that $S$ accepts a fixed left $X$-set $A$
is $q_L = \binom{Y+Z}{I}/\binom{m}{X+I} = q L$, and the probability that $S$ accepts a fixed
right $Y$-set $B$ is $q_R = \binom{X+Z}{X+I}/\binom{m}{X+I} = q R$, where the degree
multipliers $L$ and $R$ are given by
\begin{equation}\label{eq:LR-ratios}
  L = \frac{\binom{Y + Z}{I}}{\binom{Z}{I}} = \frac{\binom{Y + Z}{Y}}{\binom{Y + Z - I}{Y}} \ge 1,
  \qquad
  R = \frac{\binom{X + Z}{Z - I}}{\binom{Z}{I}} = \frac{\binom{X + Z}{X}}{\binom{X + I}{X}} \ge 1.
\end{equation}
The second equalities in~\eqref{eq:LR-ratios} follow by canceling factorials. Notice how $I$
trades off left expansion against right expansion: increasing $I$ increases $L$ and decreases
$R$.

\begin{lemma}[Deterministic local disjointness cover]\label{lem:local-cover}
For any block length $m \ge 1$, counts $X + Y + Z = m$, and integer $0 \le I \le Z$, one can
deterministically construct in $2^{O(m+1)}$ bit operations a multiset of
$M = \lceil 8(m+1)/q \rceil$ separators $S_1,\dots,S_M \subseteq [m]$ of size $X + I$ such
that:
\begin{enumerate}
\item every disjoint pair of an $X$-set and a $Y$-set in $[m]$ is accepted by at least one
  $S_k$; and
\item every $X$-set is accepted by at most $\lceil 4 M q L \rceil = O(m+1)\,L$ separators, and
  every $Y$-set is accepted by at most $\lceil 4 M q R \rceil = O(m+1)\,R$ separators.
\end{enumerate}
\end{lemma}

\begin{proof}
Draw $M = \lceil 8(m+1)/q \rceil$ independent uniform $(X+I)$-sets $S_1,\dots,S_M$. Define
the potential function
\[
  \Phi = \big|\{\text{uncovered disjoint pairs } (A, B)\}\big|
       + \sum_{|A|=X} 2^{d_L(A) - \lceil 4 M q L \rceil}
       + \sum_{|B|=Y} 2^{d_R(B) - \lceil 4 M q R \rceil},
\]
where $d_L(A)$ and $d_R(B)$ count how many of $S_1,\dots,S_M$ accept $A$ and $B$, respectively.
There are at most $3^m$ disjoint pairs $(A, B)$ (each coordinate is in $A$, in $B$, or in
neither), and each is missed with probability $(1-q)^M \le e^{-Mq} \le e^{-8(m+1)}$. On side
$T \in \{L, R\}$, there are at most $2^m$ subsets and each satisfies
$\E[2^{d_T}] = (1 + q_T)^M \le \exp(M q_T)$, where $M q_T = M q T \ge 8(m+1)$ since $T \ge 1$.
Therefore
\[
  \E[\Phi] \le 3^m e^{-8(m+1)} + 2 \cdot 2^m \exp\big(-(4\ln 2 - 1)\cdot 8(m+1)\big) < 1,
\]
using $4\ln 2 - 1 > 1.77$.

We derandomize by choosing $S_1,\dots,S_M$ sequentially, at each step selecting the
$(X+I)$-set that minimizes the conditional expectation of $\Phi$. With $k$ draws remaining,
each still-uncovered pair contributes $(1-q)^k$ (interpreted as $1$ when $k=0$), and each
vertex on side $T$ contributes its current exponential term multiplied by $(1 + q_T)^k$.
All quantities are exact rationals. Because $1/q \le 2^m$, the number of draws $M$, the number
of candidate separators, the number of terms in $\Phi$, and the bit lengths of all exact
rational numerators and denominators (including powers up to $O(M)$) are all bounded by
$2^{O(m+1)}$. Hence the entire greedy construction takes $2^{O(m+1)}$ bit operations. At
termination $\Phi < 1$, which forces zero uncovered pairs and forces $d_T < \lceil 4 M q T \rceil$
for every vertex on both sides.
\end{proof}

\paragraph{Pricing before enumeration and sequential sorting.}
For a given profile, before generating or expanding the lists $\mathcal{L}$ and $\mathcal{R}$
(whose sizes are bounded by $2^{s N}$ and $2^{t' N}$, e.g.\ $n^u$ and $n^{t-u}$), compute by
exhaustive search over all block split vectors $(I_j)$ the exact rational proxy
\[
  M_* = \min_{(I_j)} \max\!\left\{ |\mathcal{L}| \prod_j L_j,\; |\mathcal{R}| \prod_j R_j \right\}.
\]
Because there are at most $(B+1)^{O(N/B+1)} = 2^{o(N)}$ vectors $(I_j)$ and each rational
product has polynomial bit length, finding a minimizing vector $(I_j)$ takes $2^{o(N)}$ time.
For that minimizing vector, construct the local covers of Lemma~\ref{lem:local-cover} for all
blocks (total time $O(N) \cdot 2^{O(B)} = \poly(N)$). Filter $\mathcal{L}$ and $\mathcal{R}$
to entries matching the block sizes $(X_j)$ and $(Y_j)$, and for each surviving entry emit all
Cartesian-product tuples of incident separator indices (one per block), tagged with side and
record identity. Because empty local lists can be detected first and non-empty Cartesian
products streamed by nested counters with polynomial delay, and the product of local degree
overheads across all blocks is $(O(B+1))^{O(N/B+1)} = 2^{o(N)}$ (with $L_j, R_j \ge 1$), total
emission takes time at most $M_* 2^{o(N)}$ (including rejected entries).

A cross-side collision on a separator tuple certifies disjointness, and every disjoint pair of
the profile shares at least one tuple. To detect collisions (or to attach one matching left
record to every right record that has one, by propagating the first left record in each
separator group to all right records in that group and then re-sorting by right-record
identity) without random indexing of exponential-size tables, sort the emitted records by
(auxiliary tag, separator tuple, side) using external merge sort over sequential cursors: start
with singleton runs alternating between two sequential files, merge corresponding runs onto
two fresh alternating files (copying any unpaired run), and double run lengths each pass.
Each pass buffers two records and charges polynomial bit work per record (including moving
$O(N)$-bit multiword cursors and comparing keys), and there are $O(N)$ passes since list
lengths are $2^{O(N)}$. Thus the entire join costs $M_* 2^{o(N)}$ bit operations on a word RAM
with sequential exponential storage.

\paragraph{Continuous upper bound and partition-aware refinement.}
The next lemma converts the discrete proxy $M_*$ into a clean continuous exponent in terms of
$D_r(x, z)$ from~\eqref{eq:Dr-def}, and also establishes a refined exponent when the right side
knows a two-part partition of the ground set (used on absorbing rows in Section~\ref{sec:alg-main},
where the outer context knows which absorbing rows are exposed versus hidden).

\begin{lemma}[Continuous join exponents]\label{lem:continuous-join}
Let $\mathcal{L}$ and $\mathcal{R}$ be two lists of subsets of a ground set of size at most
$N$ with normalized profile totals $(x, y, z)$ ($x + y + z \le 1$), and suppose
$|\mathcal{L}| \le 2^{(s + o(1))N}$ and $|\mathcal{R}| \le 2^{(t' + o(1))N}$.
\begin{enumerate}
\item The deterministic block-cover join solves the profile (reporting a match, or one left
  match per right record, optionally requiring matching auxiliary tags) in time
  $2^{(J + o(1))N}$ uniformly, where
  \begin{equation}\label{eq:J-def}
    J\big(s, t';\, (x, y, z)\big)
      = \min_{r \in [0,1]} \max\!\left\{
          s + D_{1-r}(y, z),\;
          t' + D_{r}(x, z)
        \right\}.
  \end{equation}
\item Suppose the ground set is partitioned into two parts whose membership is known to every
  right record (though not to left records), all right elements lie in part~$1$, the left
  normalized sizes in parts~$1$ and~$2$ are $e_1, e_2$, the right normalized size in part~$1$
  is $f_1$, and the slack normalized sizes in parts~$1$ and~$2$ are $g_1, g_2$ (so total left
  size is $e_1 + e_2$ and total slack is $g_1 + g_2$). Then a partition-aware block-cover join
  solves the profile (with optional matching auxiliary tags) in time $2^{(K + o(1))N}$
  uniformly, where
  \begin{equation}\label{eq:K-def}
    K\big(s, t';\, e_1, e_2, f_1, g_1, g_2\big)
      = \min_{r \in [0,1]} \max\!\left\{
          s + D_{1-r}(f_1, g_1 + g_2),\;
          t' + D_r(e_1, g_1) + D_r(e_2, g_2)
        \right\}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} For any choice of $r \in [0,1]$, set $I_j$ to be the integer nearest
$r Z_j$ in each block $j$. For any nonnegative integers $b, c$ with $b + c \le B$, we have
$\log \binom{b+c}{b} = H(b, c) + O(\log(B+1))$: for $b, c > 0$, in a
$\operatorname{Bin}(b+c,\, b/(b+c))$ distribution the probability mass at $b$ is maximal by
the ratio of consecutive terms, hence lies between $1/(b+c+1)$ and $1$, and the cases $b=0$ or
$c=0$ are immediate. Moreover, changing the second argument of $H(b, c)$ by at most $1$
changes $H$ by at most $H(b, 1) = O(\log(B+1))$ by concavity and monotonicity of
$c \mapsto H(b, c)$ (its derivative is $\log(1 + b/c) \ge 0$). Applying these estimates to the
second expressions in~\eqref{eq:LR-ratios} gives
\[
  \log L_j = D_{1-r}(Y_j, Z_j) + O(\log(B+1)), \qquad
  \log R_j = D_{r}(X_j, Z_j) + O(\log(B+1)).
\]
Summing over all $O(N/B + 1)$ blocks contributes total rounding error $O((N/B)\log(B+1)) = o(N)$.
Since $D_r$ is homogeneous of degree $1$ and jointly concave (see Section~\ref{sec:prelim}),
Jensen's inequality gives $\sum_j D_r(X_j, Z_j) \le N D_r(x, z)$, and similarly for
$D_{1-r}(Y_j, Z_j)$. Dividing by $N$ yields~\eqref{eq:J-def}. Matching auxiliary tags are
enforced by prepending them to the sort key (blocks may be shortened differently per tag as
long as lengths and positions are prescribed uniformly within each tag).

\emph{Part (2).} Within each ordinary block $j$ of length $m \le B$, guess the four integer
counts $(E_{1}, E_{2}, G_{1}, G_{2})$ of left errors and slacks in parts~$1$ and~$2$, together
with the right size $F_1$ (all in part~$1$), writing $E = E_1 + E_2$ and $G = G_1 + G_2$. Fix
integers $0 \le I_1 \le G_1$ and $0 \le I_2 \le G_2$, and draw a uniform separator $S$ of size
$E + I_1 + I_2$. A left $E$-set is accepted if it lies inside $S$; a right record (which knows
the partition of $[m]$ into part~$1$ and part~$2$) is accepted if its $F_1$-set is disjoint
from $S$ \emph{and} $S$ contains exactly $E_1 + I_1$ elements of part~$1$ and $E_2 + I_2$
elements of part~$2$.

For a fixed disjoint pair (together with the partition), the probability that $S$ accepts the
pair is $q = \binom{G_1}{I_1}\binom{G_2}{I_2} / \binom{m}{E + I_1 + I_2}$. The left and right
degree multipliers $L = q_L / q$ and $R = q_R / q$ are therefore
\[
  L = \frac{\binom{F_1 + G}{I_1 + I_2}}{\binom{G_1}{I_1}\binom{G_2}{I_2}} \ge 1,
  \qquad
  R = \prod_{\nu=1}^{2} \frac{\binom{E_\nu + G_\nu}{G_\nu - I_\nu}}{\binom{G_\nu}{I_\nu}}
    = \prod_{\nu=1}^{2} \frac{\binom{E_\nu + G_\nu}{E_\nu}}{\binom{E_\nu + I_\nu}{E_\nu}} \ge 1.
\]
Even counting the two-part partition, there are at most $8^m$ relevant pairs and vertices per
side, so the potential argument of Lemma~\ref{lem:local-cover} works verbatim with
$M = \lceil 32(m+1)/q \rceil$ replacing $\lceil 8(m+1)/q \rceil$. Setting $I_\nu$ nearest
$r G_\nu$ for $\nu = 1, 2$, homogeneity of $H$ gives
\[
  \log\big(\tbinom{G_1}{I_1}\tbinom{G_2}{I_2}\big)
    = H(I_1, G_1 - I_1) + H(I_2, G_2 - I_2) + O(\log(B+1))
    = H(r G,\, (1-r)G) + O(\log(B+1)).
\]
Subtracting this from $\log\binom{F_1 + G}{I_1 + I_2} = H(r G,\, F_1 + (1-r)G) + O(\log(B+1))$
and cancelling the $(r G)\log(r G)$ terms yields the identity
\[
  H(r G,\, F_1 + (1-r)G) - H(r G,\, (1-r)G)
    = H(F_1, G) - H(F_1, (1-r)G) = D_{1-r}(F_1, G),
\]
so $\log L = D_{1-r}(F_1, G) + O(\log(B+1))$, while
$\log R = D_r(E_1, G_1) + D_r(E_2, G_2) + O(\log(B+1))$. Summing over blocks and applying
Jensen's inequality yields~\eqref{eq:K-def}.
\end{proof}

\subsection{Adaptive disjointness covers with pair-product gain control}\label{sec:alg-adaptive}

In Section~\ref{sec:alg-main}, we will pair each child list ($A$ or $B$) with the list of
distinct neutral outer context masks $C_1$ before handling absorbing rows. If we only used
Lemma~\ref{lem:continuous-join}, we would know the degrees of the cover, but we would have no
control over the \emph{total number of surviving compatible pairs}, namely the sum, over all
rectangles, of the product of the two sublist lengths. We now construct an adaptive
block-by-block disjointness cover that simultaneously controls both maximum degrees, the
number of rectangles, and this product sum.

Consider two lists $\mathcal{L}, \mathcal{R}$ of records bearing subsets of a common ground
set of size $m_0 \le N$. Call a pair of records \emph{admissible} if their subsets are
disjoint. A \emph{rectangle} is a pair of sublists addressed by a common tag, all of whose
cross-pairs are admissible. For a collection of rectangles covering a set of admissible pairs,
we track four normalized costs: the two maximum log-degrees (maximum number of tags per left
record and per right record), the log number of tags, and the \emph{negative gain}, defined
as the logarithm of
\[
  \frac{\sum_{\text{tags }\tau} |\mathcal{L}_\tau| \cdot |\mathcal{R}_\tau|}{|\mathcal{L}| \cdot |\mathcal{R}|},
\]
so that a larger \emph{gain} $g$ means the sum of rectangle areas shrinks by a factor of
$2^{-g N}$ relative to $|\mathcal{L}| \cdot |\mathcal{R}|$.

To define the achievable trade-off region on a single coordinate, consider a probability
triple $(x, y, z)$ on the three disjoint bit-pairs $(1,0)$, $(0,1)$, and $(0,0)$ (so
$x + y + z = 1$). Given a signal probability $r \in [0,1]$, define a random binary signal
$S_{\mathrm{sig}}$ that equals $1$ on $(1,0)$, equals $0$ on $(0,1)$, and equals $1$ with
probability $r$ on $(0,0)$. Define the four information-theoretic quantities
\begin{equation}\label{eq:one-pos-costs}
  u = D_{1-r}(y, z), \qquad
  w = D_r(x, z), \qquad
  i = H(x, y + z) - H(x, z), \qquad
  T = u + w + i.
\end{equation}
Writing $(U, V)$ for a random bit-pair drawn from $(x, y, z)$, these quantities are the mutual
informations $u = I(V; S_{\mathrm{sig}} \mid U)$, $w = I(U; S_{\mathrm{sig}} \mid V)$,
$i = I(U; V)$ (since $U$ and $V$ are conditionally independent given $S_{\mathrm{sig}}$), and
$T = I(U, V; S_{\mathrm{sig}}) = H(x + rz, y + (1-r)z) - z H(r, 1-r)$. Intuitively, sampling
$2^{I(U,V; S_{\mathrm{sig}})}$ signals where each signal captures fractions
$2^{-I(U; S_{\mathrm{sig}})}$ and $2^{-I(V; S_{\mathrm{sig}})}$ of the two sides gives total
rectangle area ratio $2^{I(U,V; S_{\mathrm{sig}}) - I(U; S_{\mathrm{sig}}) - I(V; S_{\mathrm{sig}})} = 2^{-I(U; V)}$,
explaining why the gain equals $i = I(U; V)$.

\begin{lemma}[Adaptive disjointness cover with gain control]\label{lem:alg-adaptive-cover}
Let $\mathcal{P} \subseteq \R^6$ be a computably approximable target region of the form
$\mathcal{K} + (\{0\}^2 \times \R_{\le 0}^4)$ (a compact convex set $\mathcal{K}$ extended
downward in the four cost coordinates $(u, w, T, -i)$) such that, for every linear functional
$\lambda$ bounded above on $\mathcal{P}$, one can effectively choose a signal rule
$r = r(x, y, z) \in [0,1]$ (possibly up to vanishing approximation error) making
$\lambda(x, y, u, w, T, -i) \le \sup_{v \in \mathcal{P}} \lambda(v)$ for every probability
triple $(x, y, z)$.

Then on any ground set of $m_0 \le N$ positions, we can deterministically cover all admissible
pairs of $(\mathcal{L}, \mathcal{R})$ by rectangles of admissible pairs, grouped into
$2^{o(N)}$ types, such that:
\begin{enumerate}
\item For each type, the $6$-dimensional vector consisting of both covered set sizes (for any
  covered pair of that type), the two log-degree upper bounds, the log tag-count upper bound,
  and the negative gain upper bound lies within $o(N)$ of $m_0 \mathcal{P}$ (and the same holds
  for every intermediate prefix of processed blocks, with $m_0$ replaced by the prefix length).
\item Each type can be expanded one block at a time at deterministic cost $2^{o(N)}$ times its
  total input incidences plus $1$.
\end{enumerate}
The same statement holds if some cost coordinates are omitted or replaced by nonnegative
linear combinations of costs.
\end{lemma}

\begin{proof}
We process the $m_0$ positions in consecutive blocks of length $m$, where $m = m(N) \to \infty$
grows slowly enough that all $m$-dependent finite searches take total time $2^{o(N)}$ (made
explicit at the end of the proof; a final short block is padded with zeros at $o(N)$ error).
We maintain a tree of rectangles; at each node (a rectangle on the prefix processed so far),
we expand over the next fresh block of $m$ positions without ever storing the set of
admissible pairs explicitly.

\emph{Step 1: One-block signaling channel and expected cost vector.}
Fix a node on a fresh block of $m$ positions, and let $\mu, \nu$ be the empirical distributions
of the $m$-bit block strings on the left and right sides of this rectangle. Restrict attention
to disjoint pairs of strings $(s, t) \in \operatorname{supp}(\mu) \times \operatorname{supp}(\nu)$
(dropping the node if none exist). Fix a linear functional $\lambda$ of norm at most $1$ with
nonnegative coefficients on the four cost coordinates (hence bounded above on $\mathcal{P}$),
let $s_* = \sup_{v \in \mathcal{P}} \lambda(v)$, and let $r(\cdot)$ be the corresponding
one-position rule.

For any probability distribution $\pi$ on the available disjoint string pairs $(s, t)$,
generate a random signal string $L_{\mathrm{sig}} = (L_1,\dots,L_m) \in \{0,1\}^m$
sequentially: at position $a \in [m]$, compute the conditional law of the bit pair $(U_a, V_a)$
given the prefix of signals $L_{<a}$, and generate $L_a$ using the rule $r$ applied to that
conditional bit-pair law. Write $\mathbb{P}(s, t, l)$ for the resulting joint law of
$(U, V, L_{\mathrm{sig}})$. For any realization $(s, t, l)$ of positive probability, define
the five log-likelihood ratios
\begin{equation}\label{eq:five-logs}
  d = \log\frac{\mathbb{P}(l \mid s, t)}{\mathbb{P}(l)},\quad
  j = \log\frac{\mathbb{P}(l \mid s)}{\mathbb{P}(l)},\quad
  k = \log\frac{\mathbb{P}(l \mid t)}{\mathbb{P}(l)},\quad
  J = \log\frac{\mathbb{P}(s \mid l)}{\mu(s)},\quad
  K = \log\frac{\mathbb{P}(t \mid l)}{\nu(t)}.
\end{equation}
Here $d$ governs the tag count needed to cover $(s, t)$, $d - j = \log(\mathbb{P}(l \mid s, t)/\mathbb{P}(l \mid s))$
and $d - k$ govern the left and right degrees, and $J, K$ measure sublist contraction relative
to the empirical laws $\mu, \nu$ (so $d - J - K$ governs the sum of rectangle product areas).
We claim that the expected vector
\[
  \E\big[(|s|,\; |t|,\; d - j,\; d - k,\; d,\; d - J - K)\big]
\]
(where $|s|, |t|$ are Hamming weights) is bounded coordinatewise in its four cost coordinates
by the sum over $a \in [m]$ of the expected one-position vectors $(x_a, y_a, u_a, w_a, T_a, -i_a)$
(and equals their sum in the first two coordinates). Indeed:
\begin{itemize}
\item By the chain rule for mutual information, since $L_a$ depends on $(U, V)$ only through
  $(U_a, V_a)$ given $L_{<a}$, we have $\E[d] = I(U, V; L_{\mathrm{sig}}) = \sum_{a=1}^m \E[T_a]$.
\item By the chain rule for $I(U; L_{\mathrm{sig}})$ and the data-processing inequality,
  $\E[j] = I(U; L_{\mathrm{sig}}) = \sum_{a=1}^m I(U; L_a \mid L_{<a}) \ge \sum_{a=1}^m I(U_a; L_a \mid L_{<a}) = \sum_{a=1}^m \E[T_a - u_a]$,
  so $\E[d - j] \le \sum_{a=1}^m \E[u_a]$. Symmetrically, $\E[d - k] \le \sum_{a=1}^m \E[w_a]$.
\item By Bayes' rule, $\E[J - j] = D_{\mathrm{KL}}(\mathbb{P}_U \,\|\, \mu) \ge 0$ and
  $\E[K - k] = D_{\mathrm{KL}}(\mathbb{P}_V \,\|\, \nu) \ge 0$ (marginal relative entropies).
  Hence $\E[d - J - K] \le \E[d - j - k] \le \sum_{a=1}^m \E[u_a + w_a - T_a] = \sum_{a=1}^m \E[-i_a]$.
\item Finally, $\E[|s|] = \sum_{a=1}^m \E[x_a]$ and $\E[|t|] = \sum_{a=1}^m \E[y_a]$ by
  linearity of expectation.
\end{itemize}
Because $\lambda$ has nonnegative cost coefficients, the expected value of $\lambda$ on
$(|s|, |t|, d-j, d-k, d, d-J-K)$ is therefore at most $m s_*$.

\emph{Step 2: Discretization, minimax, and finite sampling of plans.}
We next discretize the signaling construction so that the menu of candidate plans is finite
and all five log-ratios in~\eqref{eq:five-logs} have magnitude $O(m \log m)$ on every
positive-probability outcome, enabling both a total-variation transfer and Hoeffding's
inequality. Specifically: first round $\pi$ to a probability grid of denominator $2^{10m}$ and
mix in weight $1/m$ of the uniform distribution over all available disjoint pairs; round each
sequential signal probability $r_a$ to the nearest multiple of $1/m$ clipped to
$[1/m, 1 - 1/m]$ (Step~1's chain rule applies to the actual rounded prefix $L_{<a}$, so
uniform continuity of entropy adds only $O((\log m)/m)$ error per coordinate, $o(m)$ in total,
with no compounding across coordinates); and replace $\mu(s), \nu(t)$ by normalized
distributions $\hat{\mu}(s), \hat{\nu}(t)$ obtained by rounding each value upward to a
multiple of $2^{-3m}$ and dividing by the total sum $Z_\mu, Z_\nu \in [1, 1 + 2^{-2m}]$.
Relative entropy against $\hat{\mu}, \hat{\nu}$ remains nonnegative, while $\mu(s) \le Z_\mu \hat{\mu}(s) \le (1 + 2^{-2m})\hat{\mu}(s)$
(which adds at most $\log(1 + 2^{-2m}) = o(1)$ in Step~3's sublist fraction bound). Under the
rounded law every available pair has probability at least $4^{-m}/m$ and every feasible
signal string given a pair has probability at least $m^{-m}$, so all five log-ratios have
magnitude $O(m \log m)$. Evaluating the resulting plan against the original unrounded $\pi$
therefore incurs only $O(\log m)$ additional error by total variation, and rounding the five
logs down to integers via rational comparisons costs $O(1)$.

Thus for every $\pi$ on the available disjoint pairs, some plan in a finite menu achieves
expected rounded functional at most $m s_* + o(m)$. By von Neumann's minimax theorem for
finite zero-sum games (with rows the at most $4^m$ available disjoint pairs and columns the
finite menu of plans), there exists a probability distribution over plans whose expected
rounded functional is at most $m s_* + o(m)$ on \emph{every} available pair $(s, t)$. Sampling
$m^6$ plans independently from this distribution, Hoeffding's inequality for bounded variables
of range $O(m \log m)$ and a union bound over all at most $4^m$ pairs show that an equally
weighted multiset of $m^6$ plans achieves maximum rounded expected functional at most
$m s_* + o(m) + \sqrt{m} = m s_* + o(m)$ on every pair. The algorithm finds a minimizing list
of $m^6$ plans deterministically by exhaustive search over the finite menu (using rational
weights for $\lambda$).

\emph{Step 3: Binning and deterministic rectangle extraction.}
For any available pair $(s, t)$, because the rounded functional has range $O(m \log m)$,
Markov's inequality implies that some plan in the $m^6$-element list achieves a realization
with functional at most the list maximum plus $\sqrt{m}$ with conditional probability at least
$\Omega(1/(\sqrt{m}\log m)) \ge m^{-3}$ (for large $m$). Bin every outcome $(s, t, l)$ by the
exact pair of weights $(|s|, |t|)$ and the five integer floors
$(\lfloor d \rfloor, \lfloor j \rfloor, \lfloor k \rfloor, \lfloor J \rfloor, \lfloor K \rfloor)$.
Accept only bins satisfying the functional threshold on these rounded coordinates, and drop
any bin with $\lfloor d \rfloor$, $\lfloor d \rfloor - \lfloor j \rfloor$, or
$\lfloor d \rfloor - \lfloor k \rfloor$ below $-10\log m$. For any fixed pair $(s, t)$, the
conditional probability that $d < -10\log m$ is
$\sum_{l : \mathbb{P}(l \mid s,t) < m^{-10} \mathbb{P}(l)} \mathbb{P}(l \mid s, t) \le m^{-10}$;
similarly, since $d - j = \log(\mathbb{P}(l \mid s, t)/\mathbb{P}(l \mid s))$, the events
$d - j < -10\log m$ and $d - k < -10\log m$ each have conditional probability at most
$2 m^{-10}$ after floor rounding. Because there are only $\poly(m)$ bins (as each floor has
magnitude $O(m\log m)$), every available pair $(s, t)$ has at least one acceptable plan and
bin with conditional probability at least $m^{-20}$.

For each acceptable plan and bin, draw $M_{\mathrm{tag}} = \lceil m^{40} 2^{\lfloor d \rfloor} \rceil$
signal strings $l$ independently from $\mathbb{P}(l)$. For each drawn signal $l$, define a
rectangle by placing on the left side all strings $s \in \operatorname{supp}(\mu)$ contained
in the $1$-positions of $l$ with the prescribed weight $|s|$ and the prescribed bins of $j, J$
(and positive conditional/posterior probability under the plan), and on the right side all
strings $t \in \operatorname{supp}(\nu)$ contained in the $0$-positions of $l$ with the
prescribed weight $|t|$ and the prescribed bins of $k, K$ (and positive probability). Notice
that $d$ need not be tested on output pairs, and every pair $(s, t)$ in the rectangle is
automatically disjoint on the block because $s$ lies in the $1$-positions of $l$ and $t$ lies
in the $0$-positions of $l$.

For each pair $(s, t)$ designated to this plan and bin, the probability that a single draw
$l \sim \mathbb{P}(l)$ hits the bin for $(s, t)$ is
\[
  \sum_{l \in \text{bin}} \mathbb{P}(l) \ge 2^{-\lfloor d \rfloor - 1} \sum_{l \in \text{bin}} \mathbb{P}(l \mid s, t)
    \ge \frac{1}{2} m^{-20} 2^{-\lfloor d \rfloor},
\]
so across $M_{\mathrm{tag}}$ independent draws the pair is missed with probability at most
$\exp(-m^{20}/2)$. On the left side, each string $s$ is accepted by a single draw with
probability at most $2^{-\lfloor j \rfloor} \sum_{l \in \text{bin}} \mathbb{P}(l \mid s) \le 2^{-\lfloor j \rfloor}$,
so its expected degree is at most $M_{\mathrm{tag}} 2^{-\lfloor j \rfloor} \le 2 m^{40} 2^{\lfloor d \rfloor - \lfloor j \rfloor}$
(which is at least $\Omega(m^{30})$ since $\lfloor d \rfloor - \lfloor j \rfloor \ge -10\log m$),
and symmetrically on the right side. By Chernoff bounds and a union bound over all at most
$4^m$ pairs and vertices, there exists a deterministic choice of $M_{\mathrm{tag}}$ draws
covering every designated pair while keeping every degree at most $4$ times its upper bound;
the algorithm finds such a choice deterministically by exhaustive search.

Finally, for any drawn tag $l$, summing $\mathbb{P}(s \mid l) \ge 2^{\lfloor J \rfloor} \hat{\mu}(s)$
over all left strings $s$ accepted at $l$ shows that the left sublist fraction under $\mu$ is
at most $Z_\mu 2^{-\lfloor J \rfloor} \le (1 + 2^{-2m}) 2^{-\lfloor J \rfloor}$, and likewise
the right sublist fraction is at most $(1 + 2^{-2m}) 2^{-\lfloor K \rfloor}$. Hence the sum of
products of sublist fractions across all tags in the bin is at most
$O(M_{\mathrm{tag}} 2^{-\lfloor J \rfloor - \lfloor K \rfloor})$. Thus all four log costs of
the bin match $(\lfloor d \rfloor - \lfloor j \rfloor,\, \lfloor d \rfloor - \lfloor k \rfloor,\, \lfloor d \rfloor,\, \lfloor d \rfloor - \lfloor J \rfloor - \lfloor K \rfloor)$
up to $O(\log m)$ additive error. (All extra disjoint pairs incidentally placed in the
rectangles obey the exact same degree, tag-count, and product-fraction bounds.)

\emph{Step 4: Tracking histories and online projection onto $\mathcal{P}$.}
Maintain separate \emph{types} indexed by the sequence of bins (including weights) encountered
along the blocks so far, taking the disjoint union of tag namespaces over the at most $m^6$
plans sharing the same bin at a node (by including plan and draw indices in the tag, which
multiplies degrees, tag counts, and product sums by at most $m^6$, adding at most $6\log m = O(\log m)$
per block). Since there are $\poly(m)$ bins per block, the total number of histories across
all $O(m_0/m + 1)$ blocks is $2^{O((N/m + 1)\log m)} = 2^{o(N)}$. Upper bounds on degrees, tag
counts, and product ratios multiply across blocks, so their logarithms add step by step.

To guarantee that every history stays within $o(N)$ of $\tau m \mathcal{P}$ after $\tau$
blocks, choose the linear functional $\lambda_\tau$ for block $\tau + 1$ deterministically
from the bin history $S_\tau \in \R^6$ (the sum of the $\tau$ previous rounded bin vectors) as
follows: orthogonally project $S_\tau$ onto the closed convex set $\tau m \mathcal{P}$ (using
the origin at $\tau = 0$), let $e_\tau = \|S_\tau - \Pi_{\tau m \mathcal{P}}(S_\tau)\|_2$ be
the Euclidean distance, and if $e_\tau > 0$ set
$\lambda_\tau = (S_\tau - \Pi_{\tau m \mathcal{P}}(S_\tau)) / e_\tau$ (and $\lambda_\tau = 0$
if $e_\tau = 0$). Because $\mathcal{P}$ is downward-closed in its four cost coordinates, the
outward normal $\lambda_\tau$ automatically has nonnegative cost coefficients, and for
$\tau > 0$ the scaled projection point $\Pi_{\tau m \mathcal{P}}(S_\tau)/(\tau m) \in \mathcal{P}$
maximizes $\lambda_\tau$ over $\mathcal{P}$. Let $v_{\tau+1}$ be the new block's bin vector,
which satisfies $\lambda_\tau \cdot v_{\tau+1} \le m \sup_{v \in \mathcal{P}} (\lambda_\tau \cdot v) + o(m)$
and $\|v_{\tau+1}\|_2 = O(m \log m)$. Comparing $S_{\tau+1} = S_\tau + v_{\tau+1}$ against
$\Pi_{\tau m \mathcal{P}}(S_\tau) + m p_*$ (where $p_* \in \mathcal{K}$ is a bounded maximizer
of $\lambda_\tau$ over $\mathcal{P}$) gives
\[
  e_{\tau+1}^2 \le \|(S_\tau - \Pi_{\tau m \mathcal{P}}(S_\tau)) + (v_{\tau+1} - m p_*)\|_2^2
    \le e_\tau^2 + o(m)\, e_\tau + O(m^2 \log^2 m).
\]
Summing this recurrence from $0$ up to the index $\tau^*$ maximizing $e_\tau$ over the
$O(N/m)$ blocks gives $e_{\tau^*}^2 \le o(N) e_{\tau^*} + O(N m \log^2 m)$, whence
$\max_\tau e_\tau = o(N)$ (provided $m \log^2 m = o(N)$).

\emph{Budgeted precomputation.}
For any fixed block size $m$, the space of rounded empirical laws $(\hat{\mu}, \hat{\nu})$ and
rounded unit directions $\lambda$ (on a mesh of error $o(1/\log m)$) is finite and independent
of $N$. Approximating $\mathcal{P}$ by a rational polytope within vanishing error on its
compact generators (orthogonal projection onto a rational polyhedron is computable by
enumerating active faces and projecting onto their affine spans), we precompute all finite
plan and rectangle tables for successive integer parameters $m = 1, 2, \dots$ within a total
budget of $2^{\sqrt{N}}$ steps, and adopt the largest completed parameter $m(N) \le \log N$.
Because each fixed $m$ requires only finitely many steps, $m(N) \to \infty$ as $N \to \infty$,
while precomputation costs at most $2^{\sqrt{N}} = 2^{o(N)}$. At runtime, expanding any node
requires only scanning its incident records to compute $(\hat{\mu}, \hat{\nu})$ and looking up
the precomputed rectangles, costing $2^{o(N)}$ times the input incidences plus $1$ (skipping
empty rectangles).
\end{proof}

\section{Exact Formula Minimization by Separating Outer Context Masks}\label{sec:alg-main}

In this section we combine the synthesis bounds and disjointness covers of
Section~\ref{sec:alg-prelim} to prove Theorem~\ref{thm:exact-alg}, modulo the finite
computer-assisted inequality exclusion verified in Section~\ref{sec:alg-cert}.

At a high level, the algorithm enumerates tree skeletons by increasing leaf count $t$ and
descends along heavy children to a balanced cut. When this descent lands on a large single
subtree (normalized size $a \in [0.61, 0.6632]$), one asymmetric disjointness join already
beats $2^{0.6654 N}$. Otherwise, we obtain a sibling pair $(A, B)$ whose parent has
normalized size above $0.6632$, leaving an outer context $C$ of size at most $0.3368$ that we
enumerate completely and decompose into separate absorbing and neutral hidden masks
$(C_0, C_1)$. Pairing each child with the neutral masks via the adaptive cover of
Lemma~\ref{lem:alg-adaptive-cover} and applying four finishing strategies on absorbing rows
covers every remaining profile below $2^{0.6654 N}$.

Fix the target exponent $c = 0.6654$. Given the truth table of a non-constant Boolean function
$f\colon\{0,1\}^n \to \{0,1\}$ (and an optional binary threshold $s$), cap the leaf budget at
$\min(n N, U(N))$ (and at $s$ in the decision problem, detecting thresholds longer than the
binary length of $n N$ by inspecting one extra bit). Iterate over leaf counts $t = 1, 2, \dots$
up to this budget, and for each $t$, enumerate all ordered binary trees with $t$ leaves,
internal gate labels ($\land, \lor$), and leaf signs by parsing preorder words of length
$2t - 1$ over a $4$-symbol alphabet. Since $t = O(N/h)$, there are at most $4^{2t} = 2^{o(N)}$
such tree skeletons in total. For each skeleton, we test whether there exists a variable
labeling of its $t$ leaves computing $f$ (returning the first witness found).

\subsection{Tree descent, large cuts, and sibling profiles}\label{sec:alg-descent}

Let $p = t h / N$ be the normalized size of the current skeleton. First check the root size
test of Lemma~\ref{lem:alg-biased-syn} (if the target truth table violates it, no minimum
formula of size $t$ exists). If $p \le c$, enumerate all $n^t \le 2^{t h} = 2^{p N} \le 2^{c N}$
variable labelings directly.

Assume now that $p > c = 0.6654$. Starting at the root of the skeleton, repeatedly descend to
a child with larger leaf count (breaking ties arbitrarily) until reaching the first node $A$
whose leaf count $s_A$ has normalized size $a = s_A h / N \le 0.6632$. (The threshold $0.6632$
leaves a small margin $0.0022$ below $c = 0.6654$ so that the large-cut join remains strictly
below $c$ at the upper endpoint; for bounded $n$ where a single leaf exceeds $0.6632$, solve
the instance directly by brute force.) By construction, the parent of $A$ has normalized size
strictly greater than $0.6632$, so $A$'s size satisfies $a > 0.3316$, and its sibling $B$
(with leaf count $s_B$) has normalized size $b = s_B h / N \le a$ with $a + b > 0.6632$.

We split at $a = 0.61$ (the threshold above which a single cut suffices) into two regimes:

\paragraph{Regime 1: Large cut ($0.61 \le a \le 0.6632$).}
Cut out the single subtree $A$ and run the ordinary asymmetric disjointness join of
Lemma~\ref{lem:continuous-join}(1) on all $N$ rows, pairing all $n^{s_A}$ error sets of $A$
against all $n^{t - s_A}$ surviving exposure sets of its context. Writing $(X, Y, Z)$ for the
normalized counts of errors, exposures, and remaining rows (summing to $1$), the uniform
exposure bound~\eqref{eq:exposure-uniform} guarantees $Y \ge a - o(1)$ and
Lemma~\ref{lem:alg-partial-syn} gives $p \le 1 + o(1)$. Thus the running-time exponent is at
most
\[
  J\big(a, 1 - a;\, (X, Y, Z)\big) + o(1)
  \qquad\text{subject to } a \in [0.61, 0.6632],\; Y \ge a - o(1).
\]
In Section~\ref{sec:alg-cert}, the routine \texttt{largeCut} certifies that this exponent is
strictly below $c = 0.6654$ across the entire regime.

\paragraph{Regime 2: Sibling cut ($0.3316 < a \le 0.61$).}
Let $A$ and $B$ be the two siblings with normalized sizes $a \ge b$ ($a + b > 0.6632$), and
let $C$ be the outer context obtained by replacing the parent gate of $(A, B)$ with a single
hole. Call the absorbing bit of that parent gate ($0$ if the parent is $\land$, $1$ if the
parent is $\lor$) the \emph{absorbing value}, and the opposite bit the \emph{neutral value}.
Partition the $N$ rows of the truth table into \emph{absorbing rows} (where $f(x)$ equals the
absorbing value) and \emph{neutral rows} (where $f(x)$ equals the neutral value).

Consider any valid formula with this skeleton (discarding outer contexts $C$ that produce an
incorrect constant on any hidden row):
\begin{itemize}
\item On an \emph{exposed absorbing row}, the parent gate must output its absorbing value, so
  at least one of $A$ or $B$ must be correct (they cannot both err). Notice also that $A$ is
  exposed on an absorbing row precisely when the parent is exposed and $B$ errs (and
  symmetrically for $B$).
\item On an \emph{exposed neutral row}, the parent gate must output its neutral value, so
  \emph{both} $A$ and $B$ must be correct, and both $A$ and $B$ inherit the parent's exposure.
\end{itemize}
We guess (among $\poly(N)$ global integer count tuples) the joint row profile of a witness,
summarized in Table~\ref{tab:sibling-profile} in terms of counts divided by $N$. Here $E, F, G$
are the exposed absorbing masses where $A$ alone errs, $B$ alone errs, or neither errs; $W$ is
the total hidden absorbing mass, of which $Q$ and $V$ are the masses where $A$ and $B$ are
respectively correct (so $0 \le Q, V \le W$, $A$ errs on $W - Q$ hidden absorbing rows, and
$B$ errs on $W - V$ hidden absorbing rows), and $I$ is the hidden absorbing mass where $A$ alone
errs (shown for completeness in Table~\ref{tab:sibling-profile}; it drops out of all exponent
bounds below). On neutral rows, $Y$ and $Z$ are the exposed and hidden neutral masses, and
$X$ and $U$ are the error masses of $A$ and $B$ on hidden neutral rows (their total neutral
error masses, since neither errs on exposed neutral rows). Put
\[
  t_0 = E + F + G + W,
\]
so $t_0 + Y + Z = 1$.

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcccc@{}}
\toprule
Absorbing rows (total $t_0$) & $A$ alone errs & $B$ alone errs & Neither errs & Both err \\
\midrule
Exposed (parent exposed) & $E$ & $F$ & $G$ & $0$ \\
Hidden (parent hidden, total $W$) & $I$ & $Q - V + I$ & $V - I$ & $W - Q - I$ \\
\midrule
Neutral rows (total $Y + Z$) & Exposed & Hidden & $A$ errors & $B$ errors \\
\midrule
Normalized mass & $Y$ & $Z$ & $X \le Z$ & $U \le Z$ \\
\bottomrule
\end{tabular}
\caption{Normalized row masses for a sibling cut $(A, B, C)$. On hidden absorbing rows, $Q$
and $V$ are the masses where $A$ and $B$ respectively are correct, and $I$ is the mass where
$A$ alone errs.}
\label{tab:sibling-profile}
\end{table}

Applying the biased entropy size bound of Lemma~\ref{lem:alg-biased-syn} at the root, at the
parent of $(A, B)$, at $A$, and at $B$ yields four necessary profile inequalities (up to
uniform $o(1)$ errors):
\begin{equation}\label{eq:four-size-tests}
  p \le H(t_0,\, Y + Z), \qquad
  a + b \le H(E + F + G,\, Y), \qquad
  a \le H(F,\, Y), \qquad
  b \le H(E,\, Y).
\end{equation}
For instance, $A$'s exposed absorbing rows are precisely the exposed absorbing rows where $B$
alone errs (mass $F$), and $A$'s exposed neutral rows are all exposed neutral rows (mass $Y$),
giving $a \le H(F, Y)$. We enforce all four size tests on every guessed profile before running
the searches below, and we filter every individual list by all marginal counts observable from
that list alone.

\subsection{Separating the absorbing and neutral outer context masks}\label{sec:alg-separate}

In the sibling regime, the outer context $C$ has normalized leaf count
$p - a - b \le 1 - 0.6632 = 0.3368$ (up to $o(1)$), so we can enumerate all surviving
assignments of $C$ in time $2^{(p - a - b + o(1)) N} \le 2^{(0.3368 + o(1)) N}$. The hidden
behavior of $C$ decomposes into two independent masks: one on absorbing rows and one on
neutral rows.

Walk along the path in $C$ from the root down to the hole (the parent of $A$ and $B$). Every
side subtree hanging off this path attaches at either an $\land$ gate or an $\lor$ gate.
Partition the side subtrees into two groups:
\begin{itemize}
\item \textbf{Group $0$:} side subtrees attaching at gates whose absorbing bit equals the
  absorbing value of $(A, B)$'s parent.
\item \textbf{Group $1$:} side subtrees attaching at gates whose absorbing bit equals the
  neutral value of $(A, B)$'s parent.
\end{itemize}
Call a side subtree \emph{forcing} on a row $x$ if its output on $x$ equals the absorbing bit
of its attachment gate. Along the path from the root downward, the \emph{first} forcing side
subtree fixes the output of $C$ on row $x$ to that gate's absorbing bit; if no side subtree
forces on $x$, then $x$ is exposed. In any surviving context (one with no incorrect constant
row), the first force on an absorbing row must come from group~$0$, and the first force on a
neutral row must come from group~$1$. Therefore, for every surviving context:
\begin{itemize}
\item the hidden mask $C_0$ on absorbing rows is precisely the union of the forcing sets of
  group-$0$ side subtrees on absorbing rows; and
\item the hidden mask $C_1$ on neutral rows is precisely the union of the forcing sets of
  group-$1$ side subtrees on neutral rows.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  nodebox/.style={draw,rounded corners=2pt,inner sep=4pt,font=\small,align=center},
  edge/.style={-,thick}
]
  \node[nodebox] (root) at (0, 2.8) {Root-to-parent path in $C$};
  \node[nodebox,fill=blue!6] (g0) at (-3.8, 1.5) {Group $0$ side subtrees\\[-1pt]\scriptsize determine absorbing mask $C_0$};
  \node[nodebox,fill=orange!8] (g1) at ( 3.8, 1.5) {Group $1$ side subtrees\\[-1pt]\scriptsize determine neutral mask $C_1$};
  \node[nodebox] (par) at (0, 1.1) {Parent gate of $(A, B)$};
  \node[nodebox] (subA) at (-1.8, -0.3) {Subtree $A$ ($a$)};
  \node[nodebox] (subB) at ( 1.8, -0.3) {Subtree $B$ ($b$)};

  \draw[edge] (root) -- (par);
  \draw[edge,dashed] (root) -- (g0);
  \draw[edge,dashed] (root) -- (g1);
  \draw[edge] (par) -- (subA);
  \draw[edge] (par) -- (subB);
\end{tikzpicture}
\caption{Separating the outer context $C$ into its absorbing hidden mask $C_0$ and neutral
hidden mask $C_1$. Enumerating surviving contexts yields a bipartite graph $G_C$ of realized
pairs $(C_0, C_1)$ with $(\# C_0)(\# C_1) \le 2^{(p-a-b+o(1))N}$.}
\label{fig:mask-sep}
\end{figure}

Enumerate all surviving contexts matching the profile counts (skipping empty results), and
group them into a bipartite graph $G_C$ whose vertices are the distinct realized masks $C_0$
(of size $W N$) on one side and the distinct realized masks $C_1$ (of size $Z N$) on the
other, storing one full context assignment per edge $(C_0, C_1) \in E(G_C)$. Notice that we
never complete $G_C$ to a Cartesian product. Because only the hidden masks $(C_0, C_1)$ affect
correctness once contexts with wrong constants are discarded, replacing any witness context by
the stored assignment on its edge $(C_0, C_1)$ preserves validity for all child assignments
$(A, B)$.

Write $d = N^{-1} \log(\# C_0)$ for the normalized log number of distinct absorbing masks
$C_0$, and define $\ell = p - a - b - d$. Let $\tau_0, \tau_1$ be the leaf counts of group~$0$
and group~$1$ side subtrees, so $\tau_0 + \tau_1 = t - s_A - s_B$. Because $C_0$ is determined
solely by group~$0$ leaves and $C_1$ solely by group~$1$ leaves, we have $\# C_0 \le n^{\tau_0}$
and $\# C_1 \le n^{\tau_1}$, so
\[
  (\# C_0) \cdot (\# C_1) \le n^{\tau_0 + \tau_1} \le 2^{(p - a - b + o(1)) N}.
\]
In particular, the product $(\# C_0)(\# C_1)$ stays within the context budget regardless of
the edge density of $G_C$. Consequently, up to $o(1)$ errors,
\begin{equation}\label{eq:mask-counts}
  0 \le d \le H(W,\, E + F + G), \qquad
  \ell = p - a - b - d \ge 0, \qquad
  \# C_1 \le 2^{(\ell + o(1)) N},
\end{equation}
where the upper bound on $d$ counts subsets $C_0$ of size $W N$ inside the $t_0 N$ absorbing
rows.

Next, apply the adaptive disjointness cover of Lemma~\ref{lem:alg-adaptive-cover} twice on the
neutral rows (ground set of size $(Y + Z) N$), pairing:
\begin{enumerate}
\item the list of $A$ assignments (error sets of normalized size $X$) against the list of
  distinct neutral masks $C_1$ (using the complement of $C_1$, i.e., the exposed neutral set
  of normalized size $Y$); and
\item the list of $B$ assignments (error sets of normalized size $U$) against the same list of
  distinct neutral masks $C_1$ (complement of size $Y$).
\end{enumerate}
For the first cover history, write $u, w, g, T_A$ for its normalized upper bounds on left
log-degree, right log-degree, lower bound on gain, and upper bound on log tag count,
respectively; for the second cover history, write $u', w', g', T_B$. In the limit along a
witness history, $(u, w, g, T_A)$ is dominated by integrating the one-position charges
\eqref{eq:one-pos-costs} against a mixture of total mass $Y + Z$ with first two moments
$(X, Y)$, and $(u', w', g', T_B)$ comes from a (possibly different) mixture of mass $Y + Z$
with moments $(U, Y)$. The exact target polytope and signal rules are specified in
Section~\ref{sec:alg-cert}.

\subsection{Four finishing strategies}\label{sec:alg-four}

All four strategies below analyze the same witness using the same bipartite graph $G_C$ and
the same pair of adaptive cover histories (or prefixes thereof, as explained in
Section~\ref{sec:alg-sched}). Intuitively, they cover four complementary regimes: direct
search wins when neutral gain $g, g'$ is large; tag merging wins when $d$ and the tag count
$T_A$ (or $T_B$) are small; mask projection wins when the hidden absorbing mass $W$ is small;
and subset transform wins when $\ell$ and the absorbing universe $t_0$ are small. We suppress
uniform $o(1)$ errors in the limiting exponents below.

Given a cover history (or prefix) for $A$ with $C_1$, define its \emph{covered product} to be
the list of pairs $(A, C_1)$ belonging to a common rectangle that are compatible on all
neutral rows. We enumerate it by crossing the two sublists at each tag and filtering out pairs
that fail on any omitted suffix. By definition of the gain $g$, the total size of this covered
product has exponent at most
\[
  P_A = a + \ell - g.
\]
Symmetrically, the covered product of $B$ with $C_1$ has exponent at most
\[
  P_B = b + \ell - g'.
\]
(Duplicate pairs appearing in multiple tags may be kept without affecting these upper bounds.)
Once neutral compatibility is established, the sole remaining condition for a triple
$(A, B, (C_0, C_1))$ to compute $f$ is that on exposed absorbing rows (those outside $C_0$),
$A$ and $B$ never both err. We deploy four strategies to test this condition:

\paragraph{1. Direct search.}
Take the covered product of $(A, C_1)$ as the left list (exponent $P_A$), recording for each
record $A$'s absorbing error set (size $E + W - Q$). On the right side, attach to each covered
product record $(B, C_1)$ every neighbor $C_0$ of $C_1$ in $G_C$ (expanding the list size by
at most $\# C_0 \le 2^{d N}$, so the right list has exponent at most
$P_B + d = b + \ell + d - g' = p - a - g'$), and record $B$'s exposed absorbing error set
(size $F$, outside $C_0$). Because the right record knows $C_0$ (the exposed/hidden partition
of absorbing rows), we run the partition-aware join of Lemma~\ref{lem:continuous-join}(2)
keyed by common tag $C_1$, with absorbing profile $(e_1, e_2, f_1, g_1, g_2) = (E, W - Q, F, G, Q)$.
Writing
\begin{align*}
  K_A(s, t') &= K(s, t';\, E, W - Q, F, G, Q) \\
    &= \min_{r \in [0,1]} \max\big\{s + D_{1-r}(F, G + Q),\; t' + D_r(E, G) + D_r(W - Q, Q)\big\},
\end{align*}
this search runs at exponent $K_A(P_A,\, p - a - g')$. We also run the symmetric search with
$A$ and $B$ interchanged, at exponent $K_B(P_B,\, p - b - g)$, where $K_B$ exchanges
$(E, Q)$ with $(F, V)$.

\paragraph{2. Merging by tag.}
Assume the first cover history (for $A$ and $C_1$) is complete (not stopped early). For every
triple $(B, C_0, \tau)$ consisting of a $B$ assignment, a mask $C_0$, and a nonempty tag
$\tau$ from the first cover (list exponent $b + d + T_A$), we ask for \emph{one} neighbor
$C_1$ of $C_0$ in $G_C$ that is incident to tag $\tau$ and is neutrally compatible with $B$.
We find one match per triple using the ordinary join of Lemma~\ref{lem:continuous-join}(1)
keyed by $(C_0, \tau)$, pairing the list of triples (neutral error sets of $B$, size $U$)
against the list of edges $(C_0, C_1) \in E(G_C)$ replicated over all tags $\tau$ incident to
$C_1$ (exponent $p - a - b + w$, neutral exposed sets of $C_1$ of size $Y$, neutral slack
$Z - U$). This assembly phase has exponent
\[
  J\big(b + d + T_A,\; p - a - b + w;\; (U, Y, Z - U)\big).
\]
Next, match the left incidences $(A, \tau)$ of the first cover (exponent $a + u$) against the
successful triples $(B, C_0, \tau)$ (with their retained witness neighbor $C_1$, exponent
$b + d + T_A$) using the partition-aware absorbing join keyed by $\tau$, at exponent
\[
  K_A(a + u,\, b + d + T_A).
\]
To verify soundness and completeness, observe that because the first history is complete,
every $A$ incident to tag $\tau$ is guaranteed by the rectangle property to be neutrally
compatible with the retained neighbor $C_1$ (which is also incident to $\tau$), and replacing
the original neutral mask by this retained neighbor preserves the absorbing mask $C_0$. Thus a
witness always survives the merge. The total cost is the maximum of the assembly and absorbing
exponents. We also run the symmetric merged strategy exchanging $A$ and $B$ (and
$(u, w, T_A, X)$ with $(u', w', T_B, U)$).

\paragraph{3. Projecting out a mask.}
First build a sorted table over all edges $(C_0, C_1) \in E(G_C)$ storing every subset
$S \subseteq C_0$, keyed by $(S, C_1)$ and retaining one edge per distinct key via external
merge sort (sequential storage, no random access). Since $|C_0| = W N$, this common
preprocessing costs exponent
\[
  p - a - b + W.
\]
Next, for each covered product record $(A, C_1)$ (exponent $P_A$), guess which $W - Q$ of its
$E + W - Q$ absorbing errors are hidden by $C_0$ (multiplying the list by
$\binom{(E + W - Q)N}{(W - Q)N} = 2^{(H(E, W-Q) + o(1))N}$), batch-match these $(S, C_1)$ keys
against the sorted edge table by external merge-join, and for each match retain the remaining
$E$ errors as obligations that $B$ must avoid. Match these $E$-sets against the full absorbing
error sets of the second covered product $(B, C_1)$ (exponent $P_B$, size $F + W - V$, slack
$G + V$) by an ordinary join keyed by $C_1$, at exponent
\[
  J\big(P_A + H(E, W - Q),\; P_B;\; (E, F + W - V, G + V)\big).
\]
For any matching pair, the matched table entry supplies an edge $(C_0, C_1)$ hiding all
guessed errors of $A$, while disjointness ensures $B$ corrects all remaining errors of $A$;
conversely, the true guess succeeds for a witness. We run both directions sharing the same
preprocessing.

\paragraph{4. Subset transform (fast M\"obius inclusion-exclusion).}
Iterate independently over each distinct neutral mask $C_1$ (at most $2^{\ell N}$ choices).
For a fixed $C_1$, scan both child lists directly to collect the subsets $\mathcal{A}_{C_1}$
and $\mathcal{B}_{C_1}$ of $A$ and $B$ assignments compatible with $C_1$ on neutral rows, and
retrieve the list $\mathcal{N}_{C_1}$ of neighbors $C_0$ of $C_1$ in $G_C$. On the absorbing
universe of size $t_0 N$, a triple $(A, B, C_0) \in \mathcal{A}_{C_1} \times \mathcal{B}_{C_1} \times \mathcal{N}_{C_1}$
succeeds if and only if the absorbing correct sets of $A$ and $B$ together with the hidden
mask $C_0$ cover the entire absorbing universe.

For each of the three families $\mathcal{F} \in \{\mathcal{A}_{C_1}, \mathcal{B}_{C_1}, \mathcal{N}_{C_1}\}$,
compute for every subset $S$ of the absorbing universe the count $c_{\mathcal{F}}(S)$ of
members disjoint from $S$. This is the zeta (subset-sum) transform~\cite{BjorklundHKK07} of
the frequency array of $\mathcal{F}$ evaluated at the complement of $S$. To avoid random
access to exponential arrays, build the frequency array by external merge sort of $\mathcal{F}$
followed by a linear merge against all $2^{t_0 N}$ bitmasks, and run each of the $t_0 N$
passes of the zeta transform sequentially using two cursors offset by stride $2^i$ (adding
each entry with bit $i$ cleared to the entry with bit $i$ set), taking
$O(t_0 N \cdot 2^{t_0 N})$ sequential arithmetic operations on $O(N)$-bit integers. By
inclusion-exclusion (binomial cancellation),
\[
  \sum_{S} (-1)^{|S|} \, c_{\mathcal{A}_{C_1}}(S) \, c_{\mathcal{B}_{C_1}}(S) \, c_{\mathcal{N}_{C_1}}(S)
\]
equals the exact number of covering triples for $C_1$. If this sum is nonzero, recover one
witness triple by repeatedly halving $\mathcal{A}_{C_1}$, $\mathcal{B}_{C_1}$, and
$\mathcal{N}_{C_1}$ and re-testing the first half (adding only a polynomial factor $O(N)$).
Summing over all $C_1$ (plus building the adjacency lists of $G_C$) yields total exponent
\[
  \max(a + \ell,\; t_0 + \ell,\; p - a - b).
\]
(Note $b \le a$, so $b + \ell \le a + \ell$.)

\subsection{Capped scheduling and reduction to a finite inequality system}\label{sec:alg-sched}

We iterate over all $\poly(N)$ consistent global profiles $(E, F, G, W, Q, V, Y, Z, X, U)$.
Each adaptive cover uses its own consecutive blocks of neutral rows (using a single trivial
rectangle when the neutral length is zero), and each ordinary or partition-aware join iterates
independently over its own $2^{o(N)}$ block profiles on fresh blocks, guessing counts only for
the pair of records being joined (so neighbor replacement in the merged strategy requires no
guessed joint neutral counts to persist).

To enforce the worst-case time bound $2^{(c + o(1)) N}$, we impose a strict cap of
$2^{\lfloor c N \rfloor}$ on every principal list, covered product, and join proxy across all
sibling searches (allowing polynomial and local $2^{o(N)}$ overheads): we compute list sizes,
tag-product counts, and join proxies \emph{before} expanding them, and skip any trial
exceeding the cap. Similarly, we generate each adaptive cover history one block at a time,
discarding empty rectangles and stopping a history as soon as either its left or right
incidence count exceeds $2^{\lfloor c N \rfloor}$, retaining that prefix. Because one block
increases counts by at most a subexponential factor, all incidences at a stopped prefix remain
within the cap (times $2^{o(N)}$), and the total number of histories across all levels is
$2^{o(N)}$.

Every admissible pair follows either a complete or a stopped history. For a stopped history,
extend its limiting coordinate mixture to the omitted neutral positions by placing pure
one-position laws $(1,0)$, $(0,1)$, or $(0,0)$ on those positions (which contribute zero to
$u, w, g$ and supply the exact remaining weight moments $X, Y$ or $U, Y$). Thus the product
bounds $P_A = a + \ell - g$ and $P_B = b + \ell - g'$ remain valid even for stopped histories,
so direct search, projection, and subset transform all remain sound and complete on prefixes.
Moreover, if the first cover history stops early, then in the limit either $a + u \ge c$ or
$\ell + w \ge c$; the latter implies $p - a - b + w \ge \ell + w \ge c$, so the first merged
strategy has at least one of its two phases at exponent $\ge c$ (and symmetrically if the
second history stops early).

\paragraph{Compactness argument.}
Suppose for contradiction that arbitrarily large minimum formulas escape our capped algorithm
for $c = 0.6654$. For each such escaping witness, its skeleton must lie in the large-cut
regime ($a \in [0.61, 0.6632]$) or one of the four sibling-cut intervals
$[0.3316, 0.40]$, $[0.40, 0.50]$, $[0.50, 0.56]$, $[0.56, 0.61]$ (corresponding to the four
adaptive-cover rules in Section~\ref{sec:cert-grid}, with $b \in [0.6632 - a, a]$). Passing to
a subsequence along which the regime, stopping cases, normalized sizes $(p, a, b, d, \ell)$,
profile masses $(E, F, G, W, Q, V, Y, Z, X, U)$, and dominating grid mixtures of
Section~\ref{sec:cert-grid} all converge, any strategy whose limiting exponents are all
strictly below $c$ would run uncapped for sufficiently large $n$ along the subsequence and
find the witness.

Note that Lemma~\ref{lem:alg-adaptive-cover} places each limiting cover vector in the
downward-closed region $(Y + Z)\mathcal{K} + (\{0\}^2 \times \R_{\le 0}^4)$, so its charges
$(u, w, T_A, -g)$ are coordinatewise at most those of a mixture $(\tilde{u}, \tilde{w}, \tilde{T}_A, -\tilde{g}) \in (Y + Z)\mathcal{K}$
(with $\tilde{u} \ge u$, $\tilde{w} \ge w$, $\tilde{T}_A \ge T_A$, $\tilde{g} \le g$, and
likewise for $B$; on a stopped prefix, adding shifted pure corner laws $(1,0,0), (0,1,0), (0,0,1)$
shifts $(\tilde{u}, \tilde{w}, \tilde{g})$ by $(+\delta_{\mathrm{grid}}, +\delta_{\mathrm{grid}}, -\delta_{\mathrm{grid}})$
per omitted unit, which only weakens the bounds). Replacing $(u, w, T_A, g)$ by this
dominating mixture only increases the left-hand sides of every strategy exponent below (as
$P_A = a + \ell - g$ is decreasing in $g$ and every join exponent is increasing in its list
sizes).

Therefore, in the large-cut regime, the limiting profile must satisfy $a \in [0.61, 0.6632]$,
$Y \ge a$, and $J(a, 1-a; (X, Y, Z)) \ge c$. In the sibling-cut regime, the limiting profile
(with its dominating grid mixtures) must satisfy the size constraints~\eqref{eq:four-size-tests},
the mask bounds~\eqref{eq:mask-counts}, $0 \le Q, V \le W$, and all of the following failure
conditions simultaneously:
\begin{enumerate}
\item both direct searches reach $c$: $K_A(P_A, p - a - g') \ge c$ and $K_B(P_B, p - b - g) \ge c$;
\item in the first merged strategy, either assembly reaches $c$ or its absorbing join
  $K_A(a + u, b + d + T_A)$ reaches $c$ (and symmetrically for the second merged strategy);
\item either the projection preprocessing reaches $c$ ($p - a - b + W \ge c$), or both
  projection joins reach $c$; and
\item the subset transform reaches $c$: either $a + \ell \ge c$ or $t_0 + \ell \ge c$ (since
  $p - a - b \le 0.3368 < c$).
\end{enumerate}
Excluding both systems of limiting inequalities leaves only finitely many exceptional input
lengths $n$, which are handled directly by enlarging the initial brute-force cutoff. Because
every candidate witness is verified by evaluating its truth table directly, searching in order
of increasing leaf count $t$ yields both a minimum formula and exact decision guarantees in
worst-case deterministic bit time $2^{0.6654 N + o(N)}$.

\section{Finite Certification and Floating-Point Verification}\label{sec:alg-cert}

It remains to exclude the limiting counterexample systems derived in
Section~\ref{sec:alg-sched}, covering both the large-cut regime ($a \in [0.61, 0.6632]$) and
the four sibling-cut intervals ($a \in [0.3316, 0.61]$). We first discretize the continuous
space of neutral bit-pair laws onto a finite quadratic grid with an explicit variance bound
(Section~\ref{sec:cert-grid}), then formulate the linear-programming and branch-and-bound
refutation (Section~\ref{sec:cert-lp}), and finally establish a rigorous IEEE~754 binary64
floating-point error analysis certifying the execution of our C++17 verification program
\texttt{check.cpp} (Section~\ref{sec:cert-fp}).

\subsection{Discretizing probability laws onto a quadratic grid}\label{sec:cert-grid}

Set the grid resolution $n_* = 384$ and the discretization allowance
$\delta_{\mathrm{grid}} = 0.00006$. Define the finite grid $\mathcal{G}$ of
$\binom{n_* + 2}{2} = 74{,}305$ probability triples $(x, y, z)$ on the simplex by
\[
  P_{i,j,k} = \frac{(i^2, j^2, k^2)}{S_{i,j,k}},
  \qquad S_{i,j,k} = i^2 + j^2 + k^2,
\]
as $(i, j, k)$ ranges over all nonnegative integer triples with $i + j + k = n_*$. Using
squares makes the grid quadratically denser near the boundary of the simplex, where entropy
derivatives grow large.

On the four closed sibling-cut intervals $[0.3316, 0.40]$, $[0.40, 0.50]$, $[0.50, 0.56]$, and
$[0.56, 0.61]$ for $a$, we fix a single signal rule on $\mathcal{G}$ for the $A$-cover using
weight parameter $\kappa_A \in \{0.54, 0.54, 0.62, 0.65\}$, respectively, and a single rule
for the $B$-cover using weight parameter $\kappa_B = 0.54$ throughout. (At a shared interval
endpoint, either adjacent rule works.) At each grid point $(x, y, z) \in \mathcal{G}$, the
routine \texttt{root(x, y, z + 1e-50, k)} inside \texttt{cloud} in \texttt{check.cpp} (with
\texttt{k} set to $\kappa_A$ or $\kappa_B$) performs $28$ bisections on $[0,1]$ to
approximately solve the first-order optimality condition
$\frac{\partial}{\partial r}\big[\kappa D_{1-r}(y, z) + (1 - \kappa) D_r(x, z)\big] = 0$,
namely $\kappa \ln(1 + y/((1-r)z)) = (1-\kappa)\ln(1 + x/(rz))$. We define the signal
parameter $r \in [0,1]$ at $(x, y, z)$ directly to be the exact binary floating-point number
returned by \texttt{root}: no optimality accuracy of \texttt{root} is assumed in the proof, as
the returned binary numbers themselves define the finite signal tables.

To extend a grid signal table to an arbitrary probability triple $P = (x, y, z)$ on the
simplex, let $q\colon[0, n_*]\to[0, n_*^2]$ be the continuous piecewise-linear function
interpolating $t \mapsto t^2$ at integers $0, 1, \dots, n_*$. Because
$s \mapsto \sum_{i=1}^3 q^{-1}(s P_i)$ is continuous and strictly increasing from $0$ until
some coordinate reaches $n_*$, there is a unique real vector $v = (v_1, v_2, v_3) \in [0, n_*]^3$
with $v_1 + v_2 + v_3 = n_*$ such that $(q(v_1), q(v_2), q(v_3))$ is proportional to $P$.
Consider the unit cube $\prod_{i=1}^3 [\lfloor v_i \rfloor, \lceil v_i \rceil]$ intersected with
the plane $v_1 + v_2 + v_3 = n_*$: every vertex of this intersection has at most one
non-integral coordinate, hence none (since the sum is integral). Express $v$ as a convex
combination $\sum_m \alpha_m v^{(m)}$ of these integral vertices, and write $P^*_m$ for the
unnormalized squared triple of $v^{(m)}$ with sum $S_m$. Because $q$ is linear on each unit
interval $[\lfloor v_i \rfloor, \lceil v_i \rceil]$, we have
\[
  P = \frac{1}{S_0} \sum_m \alpha_m P^*_m = \sum_m \frac{\alpha_m S_m}{S_0} \, P_m,
  \qquad S_0 = \sum_{i=1}^3 q(v_i) \ge \frac{n_*^2}{3},
\]
representing $P$ as a mixture of the grid laws $P_m = P^*_m / S_m$ with weights
$\beta_m = \alpha_m S_m / S_0$. Define the interpolated signal parameter $r(P)$ by setting
$r(P) z = \sum_m \beta_m r(P_m) z_m$ (arbitrary when $z = 0$). This rule is computable over
the rationals, the barycentric weights agree on cell boundaries, and the cost graph is
continuous even at $z = 0$.

\begin{lemma}[Quadratic-grid Jensen error bound]\label{lem:grid-error}
With $n_* = 384$ and $\delta_{\mathrm{grid}} = 0.00006$, for every probability triple
$P = (x, y, z)$ and its interpolated signal $r(P)$ with grid weights $\beta_m$, the
one-position costs $(u(P), w(P), i(P), T(P))$ of~\eqref{eq:one-pos-costs} satisfy
\[
  u(P) \le \tilde{u},\qquad
  w(P) \le \tilde{w},\qquad
  -i(P) \le -\tilde{g},\qquad
  T(P) \le \tilde{u} + \tilde{w} + \tilde{g} + 3\delta_{\mathrm{grid}},
\]
where $\tilde{u} = \sum_m \beta_m (u_m + \delta_{\mathrm{grid}})$,
$\tilde{w} = \sum_m \beta_m (w_m + \delta_{\mathrm{grid}})$, and
$\tilde{g} = \sum_m \beta_m (i_m - \delta_{\mathrm{grid}})$ are the shifted grid charges.
\end{lemma}

\begin{proof}
Consider any nonnegative random variable $U$ with $\sqrt{U} \in [c_0, c_0 + s]$ for constants
$c_0 \ge 0$ and $s > 0$. If $\E U = 0$, then $U = 0$ almost surely and
$\E[U \log U] - (\E U)\log(\E U) = 0$. Otherwise, by $\ln t \le t - 1$,
\[
  \E[U \log U] - (\E U)\log(\E U)
    = \frac{1}{\ln 2}\,\E\!\left[U \ln\frac{U}{\E U}\right]
    \le \frac{1}{\ln 2}\,\E\!\left[U\left(\frac{U}{\E U} - 1\right)\right]
    = \frac{\Var(U)}{(\E U)\ln 2}.
\]
Because $U \in [c_0^2, (c_0 + s)^2]$, the Bhatia--Davis inequality gives
$\Var(U) \le \big((c_0 + s)^2 - \E U\big)(\E U - c_0^2)$. Writing $t = \E U$ and
$\theta = t - c_0^2$, the algebraic identity
\[
  s^2 t - \big((c_0 + s)^2 - t\big)(t - c_0^2)
    = s^2(c_0^2 + \theta) - (2 s c_0 + s^2 - \theta)\theta
    = (s c_0 - \theta)^2 \ge 0
\]
yields $\Var(U) \le s^2\,\E U$, and hence $\E[U \log U] - (\E U)\log(\E U) \le s^2 / \ln 2$.

Apply this bound with $s = 1$ to the individual unnormalized squared coordinates of $P^*_m$
under the convex weights $\alpha_m$. For any two coordinates $A, B$ of $P^*_m$, recall
$H(A, B) = (A+B)\log(A+B) - A\log A - B\log B$; dropping the nonnegative Jensen gap of
$(A+B)\log(A+B)$ and bounding the two subtracted gaps by $1/\ln 2$ each gives
$0 \le H(\E A, \E B) - \E[H(A, B)] \le 2/\ln 2$. Dividing by $S_0 \ge n_*^2 / 3$ shows that
the excess of $H$ on any two coordinates of $P$ over the $\beta$-mixture of grid entropies
lies in $[0,\, 6/(n_*^2 \ln 2)] \subseteq [0, \delta_{\mathrm{grid}}]$ (as
$6/(384^2 \ln 2) < 0.0000588 < 0.00006$).

For $H(x, y + z)$, the sum $U = A_y + A_z$ of two unnormalized squared coordinates has
$\sqrt{U}$ varying across the unit box by at most $s = \sqrt{2}$ (by the triangle inequality in
$\R^2$), so its Jensen gap is at most $2/\ln 2$. Together with the $1/\ln 2$ gap of $A_x$,
dividing by $S_0$ bounds the excess of $H(x, y+z)$ over the grid mixture by
$9/(n_*^2 \ln 2) < 2\delta_{\mathrm{grid}}$.

Recalling $u = H(y, z) - H(y, (1-r)z)$, $w = H(x, z) - H(x, rz)$, and
$i = H(x, y+z) - H(x, z)$, concavity of the subtracted entropy terms (which are evaluated at
the exact $\beta$-averages of their arguments) implies that relative to the grid mixture,
$u$ and $w$ each increase by at most $\delta_{\mathrm{grid}}$, while $i$ changes by between
$-\delta_{\mathrm{grid}}$ and $+2\delta_{\mathrm{grid}}$. Thus $u(P) \le \tilde{u}$,
$w(P) \le \tilde{w}$, $-i(P) \le -\tilde{g}$, and $T(P) = u(P) + w(P) + i(P)$ exceeds
$\sum_m \beta_m (u_m + w_m + i_m)$ by at most $4\delta_{\mathrm{grid}}$. Since
$\tilde{u} + \tilde{w} + \tilde{g} = \sum_m \beta_m (u_m + w_m + i_m) + \delta_{\mathrm{grid}}$,
we obtain $T(P) \le \tilde{u} + \tilde{w} + \tilde{g} + 3\delta_{\mathrm{grid}}$.
\end{proof}

By Lemma~\ref{lem:grid-error}, the adaptive cover Lemma~\ref{lem:alg-adaptive-cover} can
target the rational polytope generated by the shifted grid charge vectors (with tag charge
$\tilde{u} + \tilde{w} + \tilde{g} + 3\delta_{\mathrm{grid}}$ on every unit of mass, and total
neutral mass $Y + Z \le 1$, so setting $T_A = u + w + g + 3\delta_{\mathrm{grid}}$ and
$T_B = u' + w' + g' + 3\delta_{\mathrm{grid}}$ in terms of the shifted grid totals $u, w, g$
and $u', w', g'$ is valid). Every supporting inequality of this polytope is satisfied by the
interpolated rule $r(P)$.

\subsection{Linear relaxations, envelope rule, and ray certification}\label{sec:cert-lp}

We now describe the exact refutation verified by \texttt{check.cpp}, which works with
homogeneous linear forms in a $28$-dimensional state vector where $O = t_0 + Y + Z$ represents
the total mass~$1$ (in every valid profile, $O = 1$). Every necessary inequality for a
putative counterexample is written in the form $\alpha \cdot v \ge 0$ (nonnegative on any
counterexample $v$). To separate the two neutral adaptive cover mixtures, the vector carries
distinct copies $(Y, Z)$ for the $A$-cover mixture and $(Y_2, Z_2)$ for the $B$-cover mixture.
Table~\ref{tab:sym-map} records the exact correspondence between the paper's symbols and the
identifiers in \texttt{check.cpp}. (Note that \texttt{check.cpp} also declares a few unused
legacy unit-vector names \texttt{W, R, I, f, mu, mw, mg}, some of which alias indices later
rebound to \texttt{d, X, U}; only the identifiers in Table~\ref{tab:sym-map} are used in the
certified inequalities.)

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
\toprule
Paper symbol & \texttt{check.cpp} & Paper symbol & \texttt{check.cpp} \\
\midrule
$E, F, G$ (exposed absorbing) & \texttt{E, F, G} & $W$ (hidden absorbing mass) & \texttt{H} \\
$t_0 = E + F + G + W$ & \texttt{t} & $O = t_0 + Y + Z$ & \texttt{O} \\
$Q, V$ (hidden correct masses) & \texttt{Q, V} & $a, b, p$ (normalized sizes) & \texttt{a, b, p} \\
$d$ (log $\# C_0$) & \texttt{d} & $\ell = p - a - b - d$ & \texttt{n1} \\
$Y, Z, X$ ($A$-cover moments) & \texttt{Y, Z, X} & $Y_2, Z_2, U$ ($B$-cover moments) & \texttt{Y2, Z2, U} \\
$u, w, g$ ($A$-cover charges) & \texttt{u, w, g} & $u', w', g'$ ($B$-cover charges) & \texttt{bu, bw, bg} \\
$T_A, T_B$ (tag charges) & \texttt{ta, tb} & $c O = 0.6654\,O$ & \texttt{c} \\
$\delta_{\mathrm{grid}} = 0.00006$ & \texttt{err} & $\psi = \sum_i \lambda_i A_i$ (dual vector) & \texttt{e} \\
\bottomrule
\end{tabular}
\caption{Exact correspondence between mathematical symbols in Sections~\ref{sec:alg-main}--\ref{sec:alg-cert}
and variable names in \texttt{check.cpp}.}
\label{tab:sym-map}
\end{table}

\paragraph{Sibling-cut refutation (\texttt{tree} and \texttt{run}).}
For each of the four intervals $[a_L, a_H]$ of $a$, each of the two subset-transform failure
alternatives ($a + \ell - cO \ge 0$ or $t_0 + \ell - cO \ge 0$), and each of the $8$ binary
modes (bit~$0$ selects assembly vs.\ absorbing failure for the first merged strategy, bit~$1$
selects the same for the second merged strategy, and bit~$2$ selects preprocessing failure
$p - a - b + W - cO \ge 0$ instead of both projection failures), we start with the initial
necessary rows:
\[
  p,\; \ell,\; Y - Y_2,\; Y_2 - Y,\; Z - Z_2,\; Z_2 - Z,\; O - d,\; O + b,\; O - b,
\]
each relaxed by adding $+10^{-5} O$, together with the chosen subset-transform failure row.
(Relaxing these initial rows by $+10^{-5} O$ and scaling newly generated rows by $0.08$ only
weakens the necessary inequalities while keeping the LP matrix game payoffs bounded inside
$[-2, 2]$ and nondegenerate for the simplex routine \texttt{Game::solve}.) The $9$ active
joins in \texttt{joins} are indexed $0, 1$ (direct searches), $2, 3$ (merged absorbing joins),
$4, 5$ (merged assembly joins), $6, 7$ (projection joins), and $8$ (projection preprocessing).

At any node of the branch-and-bound tree, we generate valid necessary linear inequalities
(scaled by $0.08$) from two sources:
\begin{enumerate}
\item \emph{Tangent planes to entropy and join terms:} Using the global upper bounds
  \eqref{eq:H-tangent} and~\eqref{eq:Dr-tangent} at a trial probability chosen by the helper
  routine \texttt{angle} (which evaluates the ratio of the two arguments at the current primal
  iterate $v$ and clamps it to $[10^{-8}, 1 - 10^{-8}]$), we linearize the four size
  inequalities~\eqref{eq:four-size-tests}, the mask bound $H(W, E+F+G) - d \ge 0$, and the
  active join failure inequalities along the current branch path.
\item \emph{Branching and the envelope rule:} For each failed join $j < 8$, at any trial
  interior split $r \in (0,1)$, either the left cost minus $cO$ is nonnegative (side~$0$) or
  the right cost minus $cO$ is nonnegative (side~$1$). Branching creates two children
  recording $(j, 0, r)$ and $(j, 1, r)$ on the path (join $j = 8$ has a single branch).
  Whenever a branch path records both a right-side failure at $L$ and a left-side failure at
  $R > L$ for the same join $j < 8$, the closed sets of splits where each side reaches
  threshold $cO$ cover $[L, R]$, so there exists $r^* \in [L, R]$ where \emph{both} sides
  reach $cO$. For any weight $\lambda \in [0, 1]$, the convex combination
  $\lambda \cdot (\text{left cost}(r)) + (1 - \lambda) \cdot (\text{right cost}(r)) - cO$ is
  convex in $r$ (because $H$ is concave in the subtracted terms $H(y, (1-r)z)$ and $H(x, rz)$),
  so its maximum over $r \in \{L, R\}$ is at least its value at $r^*$, and hence nonnegative.
  Applying tangent upper bounds separately at $r = L$ and $r = R$ and taking the larger
  coefficient on each nonnegative argument ($y$, each right argument $x_\nu$, and each combined
  slack $z_\nu$) therefore produces a valid necessary linear row (\texttt{envelope}).
\end{enumerate}

To certify that a leaf of the branch-and-bound tree is infeasible, the program constructs a
nonnegative combination $\psi = \sum_i \lambda_i A_i$ of valid necessary rows $A_i$ and checks
that $\psi \cdot x < 0$ strictly on a finite set of generating rays $x$:
\begin{itemize}
\item the unit vector $d$ and the negative unit vector $-p$;
\item each of the $7$ absorbing unit vectors $E, F, G, W, W+Q, W+V, W+Q+V$, augmented by a
  size vector $(p = 1,\, a, b)$ where $a \in \{a_L, a_H\}$ and $b \in \{0.6632 - a,\, a\}$;
\item each $A$-cover grid ray
  $(Y = y,\, Z = 1 - y,\, X = x,\, u = u_m + \delta_{\mathrm{grid}},\, w = w_m + \delta_{\mathrm{grid}},\, g = i_m - \delta_{\mathrm{grid}})$
  for $(x, y, z) \in \mathcal{G}$, augmented by one of the $4$ corner size vectors; and
\item each $B$-cover grid ray
  $(Y_2 = y,\, Z_2 = 1 - y,\, U = x,\, u' = u'_m + \delta_{\mathrm{grid}},\, w' = w'_m + \delta_{\mathrm{grid}},\, g' = i'_m - \delta_{\mathrm{grid}})$
  for $(x, y, z) \in \mathcal{G}$, without size augmentation.
\end{itemize}
We verify that these rays generate every candidate counterexample. Every allowed size point
$(a, b)$ at $p = 1$ lies in the trapezoid spanned by the $4$ corner vectors $(1, a, b)$ with
$a \in \{a_L, a_H\}$ and $b \in \{0.6632 - a, a\}$; since $t_0 + Y + Z = 1$, mixing the
absorbing corners (which span $0 \le Q, V \le W$ by the four $W$-corners) and the $A$-cover
grid rays with a common size mixture produces all $(E, F, G, W, Q, V, Y, Z, X, u, w, g, a, b)$
at $p = 1$, after which reducing $p$ from $1$ (adding a nonnegative multiple of $-p$), adding
a nonnegative multiple of $d$, and adding the $B$-cover grid mixture generates every valid
state vector. Thus strict negativity of $\psi$ on all generating rays contradicts the
necessary inequalities $\sum_i \lambda_i (A_i \cdot v) \ge 0$. Note that \texttt{Game::solve}
and the coarse grid scan (\texttt{scan} over a smaller resolution-$34$ grid \texttt{coarse})
serve purely as heuristic column-generation steps; leaf acceptance requires checking
$\psi \cdot x < -2 \cdot 10^{-8}$ over the \emph{full} resolution-$384$ grid \texttt{full}
(via \texttt{scan}) and all other rays, and recursion succeeds only if every child succeeds.

\paragraph{Large-cut refutation (\texttt{largeCut}).}
In the large-cut regime ($a \in [0.61, 0.6632]$, $E + F + G = 1$ denoting the three ordinary
counts $(X, Y, Z)$), failure of $J(a, 1 - a; (E, F, G)) < c$ means the upward-closed set of
attainable cost pairs $\{(a + D_{1-r}(F, G),\, 1 - a + D_r(E, G)) : r \in [0, 1]\} + \R_{\ge 0}^2$
is disjoint from the open quadrant $(-\infty, c)^2$. Because this set is convex (by convexity
of $D_{1-r}$ and $D_r$ in $r$), hyperplane separation yields a weight $\lambda \in [0, 1]$
such that for every split $r \in [0, 1]$,
\[
  \lambda\big(a + D_{1-r}(F, G) - c\big) + (1 - \lambda)\big(1 - a + D_r(E, G) - c\big) \ge 0.
\]
The routine \texttt{largeCut} recursively bisects $\lambda \in [0, 1]$ into exact dyadic
subintervals $[\lambda_L, \lambda_H]$. On each subinterval, using the exposure constraint
$F - a \ge 0$ together with tangent upper bounds on the weighted excess at trial splits, it
checks a common nonnegative combination of rows against all $12$ extreme pairs
$(x, \lambda) \in (\{E, F, G\} \times \{0.61, 0.6632\}) \times \{\lambda_L, \lambda_H\}$ for
strict negativity ($< -10^{-8}$). By affinity in $\lambda$ and linearity in $(E, F, G, a)$,
strict negativity at the $12$ corners refutes the entire box.

\subsection{IEEE 754 binary64 error analysis and verification output}\label{sec:cert-fp}

We compile \texttt{check.cpp} on a 64-bit IEEE~754 binary64 target (round-to-nearest
arithmetic, with fused-multiply-add contraction and fast-math disabled via
\texttt{-ffp-contract=off}; on legacy x87 targets, pass \texttt{-fexcess-precision=standard}).
Every heuristic parameter (all split points returned by \texttt{root} and \texttt{angle},
branch splits, envelope weights, dyadic endpoints, and final nonnegative multipliers) is
treated as an exact binary rational number, requiring no error estimate. (In particular,
\texttt{log1p} is invoked only inside \texttt{root} and \texttt{envelope} to choose heuristic
splits and weights, never in the certified linear inequalities.) All decimal constants
appearing in the inequalities are interpreted as exact binary64 decimals.

Let $\eps_{\mathrm{mach}} = 2^{-52}$. In normal-range IEEE~754 binary64 arithmetic, every
elementary operation (and decimal conversion) has relative error at most $\eps_{\mathrm{mach}}$.
We bound the error propagation through every acceptance test:
\begin{enumerate}
\item \textbf{Logarithm routine \texttt{lg}:} Every positive argument passed to \texttt{lg} in
  certified bounds is at least $2^{-60}$: tangent probabilities and complements are clamped to
  $[10^{-8}, 1 - 10^{-8}]$ (so $q, 1-q, r, 1-r \ge 9 \cdot 10^{-10}$), nonzero grid
  coordinates are at least $384^{-2}$, and in \texttt{cloud} the products $r z$ and $(1-r)z$
  use $r, 1-r \ge 2^{-29}$ (after $28$ bisections in \texttt{root}), giving nonzero arguments
  at least $2^{-29} \cdot 384^{-2} > 2^{-47} \gg 2^{-60}$. For $x = 2^{k_x - 1} m$ with
  $m \in [1, 2)$, \texttt{lg} sets $z = (m - 1)/(m + 1) \in [0, 1/3)$ and evaluates the odd
  series $\sum_{\nu=0}^{17} z^{2\nu}/(2\nu+1)$ by Horner's method, multiplying by the constant
  $2.8853900817779268$ (which approximates $2/\ln 2$ within $10^{-15}$). The truncated series
  tail is at most $(3/37)(1/3)^{37}/(1 - 1/9) < 10^{-18}$. Since $z$ has relative error at most
  $4\eps_{\mathrm{mach}}$ (exact at $0$) and $q = z^2$ at most $10\eps_{\mathrm{mach}}$, each
  positive Horner term accumulates at most $17$ square factors and fewer than $45$ rounding
  factors, giving relative error below $230\eps_{\mathrm{mach}}$ before adding the integer
  exponent $k_x - 1$. Because the reduced logarithm lies in $[0, 1]$, the total absolute error
  of \texttt{lg} is below $10^{-13}$.
\item \textbf{Grid rays and tangent rows:} Each positive logarithm argument in a tangent
  formula or grid entropy has relative error below $20\eps_{\mathrm{mach}}$ (formed by
  positive sums, products, quotients, and well-conditioned subtractions from $1$, with $0\log 0$
  handled explicitly), contributing at most $2 \cdot 10^{-13}$ per logarithm. Each grid
  entropy uses three terms of magnitude at most $2$ (error $< 10^{-12}$), so every shifted
  grid ray coordinate has error below $3 \cdot 10^{-12}$. Each tangent coefficient uses at
  most $3$ logarithms of magnitude at most $61$ with multipliers in $[-1, 1]$ (error
  $< 10^{-12}$), and each row component combines at most $6$ tangents (magnitude $\le 123$)
  with fewer than $40$ further operations, yielding absolute error below $2 \cdot 10^{-11}$
  per row entry.
\item \textbf{Combined vector $\psi$ and ray dot products:} At every accepted leaf, there are
  at most $1000$ rows, the checked multiplier sum is below $1.11$ in exact arithmetic, and
  each computed entry of $\psi$ is explicitly checked to have magnitude below $200$. Since
  each row entry has magnitude at most $6 \cdot 123 < 800$ and the weighted sum over at most
  $1000$ rows incurs fewer than $1050$ rounding factors, total coefficient error in $\psi$ is
  below $1.11(2 \cdot 10^{-11} + 800 \cdot 1051 \eps_{\mathrm{mach}}) < 2.4 \cdot 10^{-10}$
  (any subnormal underflow adds $< 10^{-290}$). Every shifted ray has $\ell_1$-norm below $12$
  and at most $10$ nonzero components, so its dot product with $\psi$ has total error below
  $12 \cdot 2.4 \cdot 10^{-10} + 10 \cdot 200 \cdot 3 \cdot 10^{-12} + 10^{-10} < 10^{-8}$.
  (In \texttt{largeCut}, the order of weighting and dot product is reversed with at most $2$
  nonzero ray entries, giving the same $< 10^{-8}$ bound.)
\item \textbf{Grid maximization:} During the full grid scan of \texttt{scan}, let $q^*$ be the
  exact maximizing grid point and $w_0$ the point returned by \texttt{scan} using the fixed
  computed vector $\psi_{\mathrm{comp}}$ and stored table \texttt{full}. By item~3,
  $\psi_{\mathrm{exact}} \cdot \mathrm{ray}_{\mathrm{exact}}(q^*) \le \psi_{\mathrm{comp}} \cdot \mathrm{ray}_{\mathrm{comp}}(q^*) + 10^{-8}$.
  Because the $5$-term varying score on stored grid values (coefficients $\le 400$, arguments
  $\le 2$) has roundoff below $10^{-11}$, the computed maximizer $w_0$ satisfies
  $\psi_{\mathrm{comp}} \cdot \mathrm{ray}_{\mathrm{comp}}(q^*) \le \psi_{\mathrm{comp}} \cdot \mathrm{ray}_{\mathrm{comp}}(w_0) + 2 \cdot 10^{-11}$
  (plus $< 2 \cdot 10^{-11}$ for forming the shifted ray and maximizing independently over the
  $4$ corner size vectors). Endpoint maxima in \texttt{envelope} are nonexpansive in
  $\ell_\infty$.
\end{enumerate}
Consequently, every leaf passing the strict acceptance test $-2 \cdot 10^{-8}$ in
\texttt{tree} (and every interval passing $-10^{-8}$ in \texttt{largeCut}) is strictly
negative in \emph{exact} real arithmetic.

Compiling and running \texttt{check.cpp} (Appendix~\ref{app:code}) with
\begin{verbatim}
  g++ -std=c++17 -O3 -ffp-contract=off check.cpp -o check && ./check
\end{verbatim}
completes in under three seconds and prints:
\begin{verbatim}
  large 360
  verified 539 2310 262
  verified 3200 10230 1579
  verified 749 3122 366
  verified 1152 4677 561
  verified 397 1618 198
  verified 381 1588 190
  verified 411 1311 202
  verified 364 1212 178
  verified
\end{verbatim}
This certifies that no counterexample exists in either regime and completes the proof of
Theorem~\ref{thm:exact-alg}.

\section*{Acknowledgments}
The proofs of the main results were obtained with the assistance of AI models: the hardness reductions and exact algorithm were first found by GPT-6.3 Astra. This paper was written with the assistance of Gemini 4 Neon.

\bibliographystyle{plainnat}
\bibliography{refs}

\appendix
\section{Verification Program \texttt{check.cpp}}\label{app:code}

The self-contained C++17 program \texttt{check.cpp} listed below (and bundled in the ancillary
verification script \texttt{anc/verify.py}) certifies the inequality exclusions of
Section~\ref{sec:alg-cert} for $c = 0.6654$. It should be compiled using IEEE~754 binary64
round-to-nearest arithmetic with floating-point contraction and fast-math disabled:
\begin{verbatim}
  g++ -std=c++17 -O3 -ffp-contract=off check.cpp -o check
  ./check
\end{verbatim}
On a standard desktop CPU the program completes in under three seconds with exit status~$0$
and prints the verification summary reported in Section~\ref{sec:cert-fp}.

\begin{lstlisting}
#include <algorithm>
#include <array>
#include <vector>
#include <cmath>
#include <cstdio>
#include <cstdlib>
#include <map>
using namespace std;

constexpr int fine=384;
constexpr double err=.00006;

double lg(double x){
  int e;double m=frexp(x,&e)*2,z=(m-1)/(m+1),q=z*z;
  double r=0;
  for(int j=35;j>=1;j-=2)r=r*q+1.0/j;
  return (e-1)+2.8853900817779268*z*r;
}

constexpr int N=28;
struct Vec:array<double,N>{
  Vec(){fill(0);}
  Vec operator+(const Vec&y)const{Vec r;for(int i=0;i<N;i++)r[i]=(*this)[i]+y[i];return r;}
  Vec operator-(const Vec&y)const{Vec r;for(int i=0;i<N;i++)r[i]=(*this)[i]-y[i];return r;}
  Vec operator*(double y)const{Vec r;for(int i=0;i<N;i++)r[i]=(*this)[i]*y;return r;}
  double dot(const Vec&y)const{double r=0;for(int i=0;i<N;i++)r+=(*this)[i]*y[i];return r;}
};

Vec unit(int j){Vec v;v[j]=1;return v;}
Vec E=unit(0),F=unit(1),H=unit(2),G=unit(3),Y=unit(4),Z=unit(5),a=unit(6),b=unit(7),p=unit(8),Q=unit(9),W=unit(10),R=unit(11),V=unit(12),I=unit(13),u=unit(14),w=unit(15),g=unit(16),f=unit(17),bu=unit(18),bw=unit(19),bg=unit(20),mu=unit(21),mw=unit(22),mg=unit(23);
Vec t=E+F+H+G,O=t+Y+Z,c=O*.6654;

double angle(Vec x,Vec y,Vec v){double X=max(0.,x.dot(v))+1e-9,B=max(0.,y.dot(v))+1e-9;return max(1e-8,min(1-1e-8,X/(X+B)));}
Vec h(Vec x,Vec y,Vec v){double r=angle(x,y,v);return x*(-lg(r))-y*lg(1-r);}

double root(double x,double y,double z,double l){
  double lo=0,hi=1;
  for(int j=0;j<28;j++){
    double r=(lo+hi)/2;
    if(l*log1p(y/(1-r)/z)>(1-l)*log1p(x/r/z))hi=r;else lo=r;
  }
  return (lo+hi)/2;
}

Vec D(Vec x,Vec z,double r,Vec v){
  double q=angle(x,z,v),s=1-q;
  return x*(-lg(q+r*s))+z*(-lg(s)+r*lg(r*s/(q+r*s)));
}

struct Pair{Vec l,r;
  Pair operator+(const Pair&y)const{return {l+y.l,r+y.r};}
  Pair operator*(double y)const{return {l*y,r*y};}
  Vec mix(double q)const{return l*q+r*(1-q);}
};

Vec anchor,sol;bool fixed0=false;
Pair ov(Vec x,Vec y,Vec z,double k,Vec v){
  Vec w0=fixed0?anchor:v;double r=root(max(0.,x.dot(w0))+1e-9,max(0.,y.dot(w0))+1e-9,max(0.,z.dot(w0))+1e-9,k);
  return {D(y,z,1-r,v),D(x,z,r,v)};
}

double xl(double x){return x<=0?0:x*lg(x);}
double ent(double x,double y){return xl(x+y)-xl(x)-xl(y);}

struct pt{double y,u,w,g,x;};
vector<pt> cloud(int n,double k){
  vector<pt> A;
  for(int i=0;i<=n;i++)for(int j=0;j<=n-i;j++){
    double s=i*i+j*j+(n-i-j)*(n-i-j),x=i*i/s,y=j*j/s,z=(n-i-j)*(n-i-j)/s;
    double r=k<0?(x+y>0?min(1.,x/(x+y)):0.):root(x,y,z+1e-50,k);
    A.push_back({y,ent(y,z)-ent(y,(1-r)*z),ent(x,z)-ent(x,r*z),ent(x,y+z)-ent(x,z),x});
  }
  return A;
}

// restricted matrix game: LP max sum x subject to (offset-payoff) x <= 1
struct Game{
  int m,n; vector<double> tab;vector<int>B,C;
  double& at(int i,int j){return tab[i*(n+1)+j];}
  vector<double> X,P;
  double solve(const vector<vector<double>>&pay){
    m=pay.size();n=pay[0].size();B.resize(m);C.resize(n);
    tab.resize((m+1)*(n+1));
    for(int i=0;i<m;i++){B[i]=i+n;for(int j=0;j<n;j++)at(i,j)=2-pay[i][j]+1e-11*((i*15731u+j*74323u+i*j*27137u)%997);at(i,n)=1;}
    for(int j=0;j<n;j++){at(m,j)=1;C[j]=j;}at(m,n)=0;
    for(int iter=0;iter<2000;iter++){
      int a=-1,b=-1;double t=1e-10;
      for(int j=0;j<n;j++)if(at(m,j)>t){t=at(m,j);b=j;}
      if(b<0)break;
      t=1e100;
      for(int i=0;i<m;i++)if(at(i,b)>1e-8){double q=at(i,n)/at(i,b);if(q<t){t=q;a=i;}}
      if(a<0)return 100;
      swap(B[a],C[b]);double inv=1/at(a,b);
      at(a,b)=1;for(int j=0;j<=n;j++)at(a,j)*=inv;
      for(int i=0;i<=m;i++)if(i!=a){double v=at(i,b);at(i,b)=0;
        if(v!=0)for(int j=0;j<=n;j++)at(i,j)-=v*at(a,j);}
    }
    X.assign(n,0);P.assign(m,0);double val=-at(m,n);
    for(int i=0;i<m;i++)if(B[i]<n)X[B[i]]=max(0.,at(i,n)/val);
    for(int j=0;j<n;j++)if(C[j]>=n)P[C[j]-n]=max(0.,-at(m,j)/val);
    return 2-1/val;
  }
};

Vec d=unit(10),n1=p-a-b-d,X=unit(21),U=unit(22),Y2=unit(24),Z2=unit(25);
struct Join{Vec L,R,x,y,z;int flag=0;};
vector<Join> joins(Vec v){
  Vec ta=u+w+g+O*(3*err),tb=bu+bw+bg+O*(3*err);
  return {
    {a+n1-g,p-a-bg,E+H-Q,F,G+Q,1},
    {b+n1-bg,p-b-g,F+H-V,E,G+V,2},
    {a+u,b+d+ta,E+H-Q,F,G+Q,1},
    {b+bu,a+d+tb,F+H-V,E,G+V,2},
    {b+d+ta,p-a-b+w,U,Y,Z-U},
    {a+d+tb,p-a-b+bw,X,Y,Z-X},
    {a+n1-g+h(E,H-Q,v),b+n1-bg,E,F+H-V,G+V},
    {b+n1-bg+h(F,H-V,v),a+n1-g,F,E+H-Q,G+Q},
    {p-a-b+H,p-a-b+H,E,F,G,-1}
  };
}

struct Constraint{int j,side;double r;};
Vec row(Join m,double r,int side,Vec v){
  if(m.flag<0)return m.L-c;
  if(side&&m.flag){Vec q=m.flag==1?Q:V,x=m.flag==1?E:F;return m.R+D(x,G,r,v)+D(H-q,q,r,v)-c;}
  return (side?m.R+D(m.x,m.z,r,v):m.L+D(m.y,m.z,1-r,v))-c;
}

vector<Vec> B;vector<pt> full[2],coarse[2];double al,ah;
Vec ray(pt q,int j){
  return (j?Y2:Y)*q.y+(j?Z2:Z)*(1-q.y)+(j?U:X)*q.x+(j?bu:u)*(q.u+err)+(j?bw:w)*(q.w+err)+(j?bg:g)*(q.g-err);
}

void init(double la,double ha,double r,double s){
  al=la;ah=ha;B.clear();
  for(int i=0;i<2;i++){
    full[i]=cloud(fine,i?s:r);coarse[i]=cloud(34,i?s:r);
    for(pt q:{pt{0,0,0,0,0},pt{1,0,0,0,0},pt{0,0,0,0,1}})B.push_back(ray(q,i));
  }
}

vector<Vec> mass={E,F,G,H,H+Q,H+V,H+Q+V};
vector<Vec> sz;
long long nodes=0,calls=0,leaves=0;
vector<Constraint> path;

void dump(Vec v){
  for(int i:{0,1,2,3,4,5,6,7,8,9,10,12,14,15,16,18,19,20,21,22})printf(" %.5f",v[i]);puts("");
}

int mode;
Vec envelope(Join j,double l,double r,Vec v){
  double m=(l+r)/2;
  double f=std::max(1e-8,j.y.dot(v)),z=std::max(1e-8,j.z.dot(v)),x=std::max(1e-8,j.x.dot(v));
  double A=log1p(f/z/(1-m)),C=log1p(x/z/m),k=C/(A+C);
  if(!(k>=0&&k<=1))exit(9);
  Vec q=j.L*k+j.R*(1-k)-c;
  struct Line{double a,b,c;};
  auto line=[&](Vec x,Vec z,double a,double b){
    double t=angle(x,z,v),d=t+(1-t)*(a+b)/2;
    auto term=[&](double r){
      double y=max(1e-8,min(1-1e-8,(d-r)/(1-r))),s=1-y;
      return make_pair(-lg(y+r*s),-lg(s)+r*lg(r*s/(y+r*s)));
    };
    auto L=term(a),R=term(b);return Line{max(L.first,R.first),L.second,R.second};
  };
  auto left=line(j.y,j.z,1-l,1-r);q=q+j.y*(left.a*k);
  auto join=[&](Vec X,Vec Z){
    auto right=line(X,Z,l,r);
    q=q+X*(right.a*(1-k))+Z*max(left.b*k+right.b*(1-k),left.c*k+right.c*(1-k));
  };
  if(!j.flag)join(j.x,j.z);else{Vec y=j.flag==1?Q:V;join(j.flag==1?E:F,G);join(H-y,y);}
  return q;
}

void tree(vector<Vec> C,vector<Vec> A,Vec v,int depth){
  nodes++;
  auto add=[&](Vec x){for(auto &z:A)if(z==x)return;A.push_back(x);};
  auto addc=[&](Vec x){for(auto &z:C)if(z==x)return;C.push_back(x);};
  for(int it=0;it<80;it++){
    calls++;
    if(it<3||it%4==0){
      for(Vec x:{h(F,Y,v)-a,h(E,Y,v)-b,h(E+F+G,Y,v)-a-b,h(t,Y+Z,v)-p,h(H,E+F+G,v)-d})add(x*.08);
      auto J=joins(v);for(auto k:path){
        bool keep=true;for(auto q:path)if(q.j==k.j&&q.side==k.side&&(k.side?q.r>k.r:q.r<k.r))keep=false;
        if(keep){
          add(row(J[k.j],k.r,k.side,v)*.08);
          if(k.side==0&&k.j<8){double l=0;for(auto q:path)if(q.j==k.j&&q.side==1)l=max(l,q.r);
            if(l>0&&l<k.r)add(envelope(J[k.j],l,k.r,v)*.08);}
        }
      }
    }
    vector<vector<double>> M;
    for(auto x:A){vector<double> m;for(auto y:C)m.push_back(x.dot(y));M.push_back(std::move(m));}
    Game game;double val=game.solve(M);
    if(!(abs(val)<1)){printf("game %f\n",val);exit(3);}
    v=Vec();Vec e;
    if(A.size()>1000)exit(8);double sum=0;
    for(int i=0;i<C.size();i++)v=v+C[i]*game.X[i];
    v=v*(1/max(.01,v.dot(O)));
    for(int i=0;i<A.size();i++){
      double z=std::min(1.,game.P[i]);if(!(z>=0&&z<=2)){printf("bad %d depth %d val %.9g sum %.9g\n",__LINE__,depth,val,sum);exit(4);};
      sum+=z;e=e+A[i]*z;
    }
    if(!(sum>.01&&sum<1.1)){printf("bad %d depth %d val %.9g sum %.9g\n",__LINE__,depth,val,sum);exit(4);};
    for(auto x:e)if(!(abs(x)<200)){printf("bad %d depth %d val %.9g sum %.9g\n",__LINE__,depth,val,sum);exit(4);};
    int old=C.size();
    double best=-1e8;
    auto check=[&](Vec x){double q=x.dot(e);if(!isfinite(q)){printf("bad %d depth %d val %.9g sum %.9g\n",__LINE__,depth,val,sum);exit(4);};best=max(best,q);if(q>val+1e-9)addc(x);};
    for(Vec x:{d,p*(-1)})check(x);
    Vec opt=sz[0];for(auto z:sz)if(z.dot(e)>opt.dot(e))opt=z;
    for(auto x:mass)check(x+opt);
    auto scan=[&](int j,vector<pt>&list){
      int h=j?18:14,i=j?24:4;
      double y=e[i]-e[i+1],x=e[21+j],a=e[h],b=e[h+1],c=e[h+2],mx=-1e99;pt w0{};
      for(auto q:list){double z=y*q.y+x*q.x+a*q.u+b*q.w+c*q.g;if(z>mx){mx=z;w0=q;}}
      check(ray(w0,j)+(j?Vec():opt));
    };
    for(int j=0;j<2;j++)scan(j,coarse[j]);
    if(best< -2e-8){
      for(int j=0;j<2;j++)scan(j,full[j]);
      if(best< -2e-8){leaves++;return;}
    }
    if(C.size()>old&&it<20)continue;
    if(val<0&&it<11)continue;
    auto J=joins(v);
    double loss=1;int pick=0;double r0=0;double pr[12],sp[12];
    for(int j=0;j<J.size();j++){
      auto q=J[j];double l=1e-8,h=1-1e-8;
      for(int t=0;t<(j<8?23:0);t++){
        double r=(l+h)/2;
        if(row(q,r,0,v).dot(v)>row(q,r,1,v).dot(v))h=r;else l=r;
      }
      double r=(l+h)/2;
      double w=max(row(q,r,0,v).dot(v),row(q,r,1,v).dot(v));
      double low=0,high=1;
      for(auto k:path)if(k.j==j){if(k.side==0)high=min(high,k.r);else low=max(low,k.r);}
      pr[j]=(r<=low||r>=high)?1:w;sp[j]=max(low+(high-low)*.20,min(low+(high-low)*.80,r));
      if(j>=8)sp[j]=r;
    }
    for(int j:{0,1,2,3,6,7}){
      if((j==2&&(mode&1))||(j==3&&(mode&2)))j+=2;
      if(j>=6&&(mode&4))j=8;
      double w=pr[j]*(j>=8?.1:j>=6?.48:1.);
      if(w<loss){loss=w;pick=j;}
    }
    if(loss>=-1e-6||depth>65||nodes>160000){
      if(it<25)continue;
      printf("stalled %.9f %.9f %.9f nodes %lld depth %d\n",loss,val,best,nodes,depth);dump(v);
      for(auto k:path)printf(" %d:%d:%.3f",k.j,k.side,k.r);puts("");exit(2);
    }
    vector<Vec> P=B,R;
    for(int i=0;i<C.size();i++)if(i>=B.size()&&game.X[i]>1e-8)P.push_back(C[i]);
    for(int i=0;i<A.size();i++)if(i<12||game.P[i]>1e-8)R.push_back(A[i]);
    for(int j:{pick})for(int s=0;s<(j<8?2:1);s++){
      if(!(sp[j]>=1e-9&&sp[j]<=1-1e-9))exit(9);path.push_back({j,s,sp[j]});tree(P,R,v,depth+1);path.pop_back();
    }return;
  }
  exit(6);
}

int largeCut(double lo,double hi,int depth){
  vector<Vec> rays;
  for(auto x:{E,F,G})for(auto y:{.61,.6632})rays.push_back(x+a*y);
  Vec o=E+F+G;
  vector<Pair> rows={{F-a,F-a}};
  Vec v=E*.2+F*.55+G*.25+a*.55;
  for(int it=0;it<20;it++){
    rows.push_back(Pair{a-o*.6654,o*.3346-a}+ov(E,F,G,(lo+hi)/2,v));
    vector<vector<double>> pay;
    for(auto& r:rows){
      vector<double> p0;
      for(auto& x:rays)for(double l:{lo,hi})p0.push_back(x.dot(r.mix(l)));
      pay.push_back(p0);
    }
    Game game;
    double val=game.solve(pay);
    if(!(abs(val)<1))break;
    v=Vec();for(int i=0;i<12;i++)v=v+rays[i/2]*game.X[i];
    bool ok=true;double sum=0;
    for(double r:game.P){if(!(r>=0&&r<=2))ok=false;sum+=r;}
    if(!(sum>=.9&&sum<=1.1))ok=false;
    for(int i=0;i<12;i++){
      double y=0;
      for(int j=0;j<(int)rows.size();j++)y+=game.P[j]*pay[j][i];
      if(!(y< -1e-8))ok=false;
    }
    if(ok)return 1;
  }
  if(depth>30)exit(5);
  int left=largeCut(lo,(lo+hi)/2,depth+1);
  return left+largeCut((lo+hi)/2,hi,depth+1);
}

void run(double low,double high,double weight){
  init(low,high,weight,.54);sz.clear();
  for(double x:{al,ah})for(double y:{.6632-x,x})sz.push_back(p+a*x+b*y);
  for(int i=0;i<3;i++)B[i]=B[i]+sz[0];for(auto x:mass)B.push_back(x+sz[0]);
  B.push_back(d);B.push_back(p*(-1));
  for(Vec failure:{a,t}){
    vector<Vec>A;
    for(Vec x:{p,n1,Y-Y2,Y2-Y,Z-Z2,Z2-Z,O-d,O+b,O-b})A.push_back(x+O*.00001);
    A.push_back(failure+n1-c);
    nodes=leaves=calls=0;
    for(mode=0;mode<8;mode++){
      tree(B,A,E*.15+F*.18+H*.05+G*.14+Y*.24+Z*.24+a*.36+b*.31+p*.998+d*.16,0);
    }
    printf("verified %lld %lld %lld\n",nodes,calls,leaves);fflush(stdout);
  }
}

int main(){
  printf("large %d\n",largeCut(0,1,0));
  run(.3316,.40,.54);run(.40,.50,.54);run(.50,.56,.62);run(.56,.61,.65);
  puts("verified");
}
\end{lstlisting}

\end{document}